\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{9143a5ce379929e063e0b5b658fcfd8cad6425a743216f8d222cf44a39c5208b}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\nset}[1]{[#1]}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\ind}[1]{[\,#1\,]}
\newcommand{\cj}[1]{\overline{#1}}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\hc}{^{*}}
\newcommand{\Id}{I}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\supp}{supp}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ipR}[2]{\langle #1,#2\rangle_{\R}}
\newcommand{\lap}[1]{L_{#1}}
\newcommand{\dg}[2]{d_{#1}(#2)}
\newcommand{\Pij}[1]{P_{#1}}
\newcommand{\Pg}[1]{P_{#1}}
\newcommand{\swe}{E}
\newcommand{\swr}[1]{E^{#1}}
\newcommand{\corr}[1]{C_{#1}}
\newcommand{\Hint}[2]{H_{#1}(#2)}
\newcommand{\Hq}[2]{H^{(#1)}_{#2}}
\newcommand{\Ie}[3]{I_{#1}(#2,#3)}
\newcommand{\Qe}[2]{Q_{#1}(#2)}
\newcommand{\tpv}[1]{\psi_{#1}}
\newcommand{\ha}[1]{u^{(#1)}}
\newcommand{\hs}[1]{c^{(#1)}}

\newcommand{\dir}[1]{\mathcal E_{#1}}
\newcommand{\dform}[1]{\mathcal B_{#1}}
\newcommand{\elim}[2]{#1/#2}
\newcommand{\rstl}[2]{#1|_{\overline{#2}}}
\newcommand{\rstp}[2]{#1|_{#2}}
\newcommand{\frob}[1]{\lVert #1\rVert_{\mathrm F}^2}
\newcommand{\frobn}[1]{\lVert #1\rVert_{\mathrm F}}

\newcommand{\adj}[1]{#1^{\ast}}

\newcommand{\Apair}[3]{A(#1;#2,#3)}
\newcommand{\wpair}[2]{\omega(#1,#2)}

\DeclareMathOperator{\mrg}{merge}
\newcommand{\Rd}[2]{R_{#1,#2}}
\newcommand{\Fd}[2]{F_{#1}(#2)}
\newcommand{\Kmul}{K}

\newcommand{\frm}[2]{M(#1,#2)}
\DeclareMathOperator{\Frac}{Fr}
\DeclareMathOperator{\RE}{RE}
\newcommand{\nmean}[1]{m_{#1}}

\title{Comparison of interchange processes on weighted graphs and linear-size quantum cut sparsifiers in fixed local dimension}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Interchange comparison and linear-size quantum cut sparsifiers in fixed dimension}

\hypersetup{
  pdftitle={Comparison of interchange processes on weighted graphs and linear-size quantum cut sparsifiers in fixed local dimension},
  pdfauthor={Yifeng Li},
  pdfsubject={Let v and w be weighted graphs on n vertices, given by symmetric nonnegative real matrices with zero diagonal, whose graph Laplacians satisfy L\_v <= L\_w; for every finite-dimensional unitary representation rho of the symmetric group on n points, the sum over i < j of v\_ij (I - rho(tau\_ij)) is at most 146 times the sum over i < j of w\_ij (I - rho(tau\_ij)) in the Loewner order, where tau\_ij is the transposition of i and j, and 146 cannot be replaced by a number smaller than 2; for all n >= 2 and P >= 2, every such w and every 0 < epsilon < 1 there is a single reweighting w' supported in the support of w with O(P\textasciicircum 2 n / epsilon\textasciicircum 2) nonzero entries above the diagonal such that (1 - epsilon) H\_w <= H\_w' <= (1 + epsilon) H\_w for the quantum cut Hamiltonians H\_u = sum over i < j of u\_ij (I - P\_ij) on (C\textasciicircum p)\textasciicircum(tensor n) in every local dimension 2 <= p <= P; for every alpha > 0 there are an integer m >= 3, an explicit vector psi on 2m qubits and a vector c with zero sum such that the swap energies d\_xy = Re <psi, (I - P\_xy) psi> satisfy sum c\_x c\_y d\_xy\textasciicircum alpha > 0},
  pdfkeywords={interchange process, octopus inequality, comparison of Dirichlet forms, representations of the symmetric group, spectral sparsification, quantum cut sparsifiers, conditionally negative definite kernels, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
Let $v$ and $w$ be weighted graphs on $n$ vertices, given by symmetric nonnegative real matrices
with zero diagonal, whose graph Laplacians satisfy $\lap v\preceq\lap w$. We prove that
$\sum_{i<j}v_{ij}(\Id-\rho(\tau_{ij}))\preceq146\sum_{i<j}w_{ij}(\Id-\rho(\tau_{ij}))$ for every
finite-dimensional unitary representation $\rho$ of the symmetric group on $n$ points, where
$\tau_{ij}$ is the transposition of $i$ and $j$. This answers Question~10 of Hermon and Salez on
the interchange and exclusion processes up to a universal factor, and the factor $146$ cannot be
replaced by a number smaller than $2$. We also prove that for all $n\ge2$ and $P\ge2$, every such
$w$ and every $0<\varepsilon<1$ there is a single reweighting $w'$ supported in the support of $w$,
with $O(P^2n/\varepsilon^2)$ nonzero entries above the diagonal, such that
$(1-\varepsilon)H_w\preceq H_{w'}\preceq(1+\varepsilon)H_w$ for the quantum cut Hamiltonians
$H_u=\sum_{i<j}u_{ij}(\Id-\Pij{ij})$ on $(\C^p)^{\otimes n}$ simultaneously in every local
dimension $2\le p\le P$, where $\Pij{ij}$ exchanges the tensor factors $i$ and $j$. For qubits
this answers the question of Basu, Brakensiek, Kothari and Putterman whether quantum cut
sparsifiers with $O_\varepsilon(n)$ terms exist. Finally, for every $\alpha>0$ we give an integer
$m\ge3$, an explicit vector $\psi\in(\C^2)^{\otimes2m}$, supported on the basis vectors with
exactly two entries $1$, and a vector $c$ with $\sum_xc_x=0$ such that the swap energies
$d_{xy}=\Re\ip{\psi}{(\Id-\Pij{xy})\psi}$ satisfy $\sum_{x,y}c_xc_yd_{xy}^{\alpha}>0$; thus for no
$\alpha>0$ is the matrix $(d_{xy}^{\alpha})$ conditionally negative definite for every vector
$\psi$. The results are formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

\subsection{Interchange processes, comparison and sparsification}\label{sec:intro-context}

Let $w$ be a weight on $\nset n$, that is, a symmetric real matrix with zero diagonal and
nonnegative entries (\cref{def:weight}). The interchange process with rates $w$ places $n$
labelled particles on the vertices and exchanges the particles at $i$ and $j$ at rate $w_{ij}$. Up to
sign, its generator, and that of every process obtained from it by forgetting labels, such as the
exclusion process, is an operator of the form
\[
\Hint\rho w=\sum_{i<j}w_{ij}\bigl(\Id-\rho(\tau_{ij})\bigr),
\]
where $\rho$ is a unitary representation of the symmetric group $\Sym(\nset n)$ and $\tau_{ij}$ is
the transposition of $i$ and $j$ (\cref{def:interchange}). For the representation of
$\Sym(\nset n)$ on $\C^n$ by the permutation matrices $\pi(g)$ with entries
$\pi(g)_{ij}=\ind{i=g(j)}$, this operator is the Laplacian $\lap w$ of the random walk of a single
particle.
% Lean: permRepresentation, interchangeOperator_permRepresentation, coe_permRepresentation_swap_apply, sum_lt_swap_indicator_self, sum_lt_swap_indicator_ne (P0039/Comparison.lean)
Caputo, Liggett and
Richthammer proved Aldous' conjecture that the spectral gap of the interchange process equals that
of the random walk \cite[Theorem~1.1, p.~4]{CaputoLiggettRichthammer2010}; the main step of their
proof is the octopus inequality \cite[Theorem~2.3, (2.4), p.~9]{CaputoLiggettRichthammer2010}.

Aldous' conjecture concerns the spectral gap; the comparison of whole Dirichlet forms is a
further question. Hermon and Salez proved that for two zero-range processes with the same rates,
the same number of particles and the same stationary law, a comparison of Dirichlet forms holds
with a constant $\kappa$ if and only if it holds for a single particle, with the same best constant
\cite[Theorem~2, (2.1), p.~3, (2.2)--(2.3), p.~4]{HermonSalez2019}. Their Question~10 asks whether
an analogue holds for the exclusion and interchange processes, relating their Dirichlet forms to
those of a single particle \cite[Question~10, p.~7]{HermonSalez2019}. \Cref{thm:A} gives such a
relation with a universal multiplicative loss: with $\lap w$ the Laplacian of the single-particle
walk, $\lap v\preceq\lap w$ implies $\Hint\rho v\preceq146\,\Hint\rho w$ for every
finite-dimensional unitary representation $\rho$; this universal-constant form is our formulation
of the question.

The comparison with the complete graph has been studied in particular. Alon and Kozma compared the
interchange process on an arbitrary weighted graph with that on the complete graph, with the factor
$c\,\delta\,(\min_iw_i)^2/(d_{\mathrm{mix}}\,w_{\mathrm{tot}})$, which involves the mixing time
$d_{\mathrm{mix}}$ of the lazy random walk, the weighted degrees $w_i$ and a further
graph-dependent factor $\delta$ \cite[Theorem~1, (3), p.~3]{AlonKozma2020}. Hermon and Salez
conjectured that every finite connected graph $G$ satisfies $\chi^{\mathrm{ip}}_G\lesssim\card{V_G}\,
t^{\mathrm{rw}}_{\mathrm{rel}}(G)$, where $\chi^{\mathrm{ip}}_G$ is the least constant with which the
interchange Dirichlet form of the complete graph is bounded by that of $G$ and
$t^{\mathrm{rw}}_{\mathrm{rel}}(G)$ is the relaxation time of the random walk
\cite[(12), p.~4, and Conjecture~2, (23), p.~7]{HermonSalez2021}. The most direct predecessor of
\cref{thm:A} is Zhu's Theorem~1.1 \cite[p.~3]{Zhu2026RandomWalks}, the case in which $w$ is
connected and $v$ is the complete graph with weights $\gamma/n$, $\gamma$ the spectral gap of
$\lap w$, with the better constant $89$; \cref{cor:cut-comparison}(b) gives this comparison with
$146$ in place of $89$ for every $\gamma\ge0$ satisfying the Poincar\'e inequality
$\gamma\operatorname{Var}\le\dir w$, and part~(c) gives it for the infimum $\operatorname{gap}(w)$
of the quotients $\dir w(f)/\operatorname{Var}(f)$. Part~(d) of \cref{cor:cut-comparison} gives the
bound $146n/\gamma$ for the comparison with the complete graph for every $\gamma>0$ satisfying that
Poincar\'e inequality. For $p=2$, Zhu proved that in
every exclusion sector the Dirichlet form of the weight $(\gamma/n)J_n$, where $J_n$ is the complete graph
with unit weights and $\gamma$ the spectral gap of the single-particle walk on $w$, is at most $4\log6$ times that of $w$
\cite[Theorem~1.2, (1.5), p.~3]{Zhu2026Exclusion}. For an irreducible symmetric stochastic matrix
$P$ and every $t\ge0$, Hermon, Kozma and Salez proved that the Dirichlet form of the interchange
process with rates $e^{t(P-\Id)}$ is at most $t$ times that with rates $P$, and the same for the
exclusion process \cite[Proposition~3, (44), Section~2.3]{HermonKozmaSalez2026}; a Lean proof of
this inequality, for symmetric nonnegative rates and real orthogonal representations, is the
theorem \texttt{heatKernel\_representationLaplacian\_le} of \cite{FormalPapers2026}. For $v$
supported on one pair $\{x,y\}$ with $v_{xy}$ the effective conductance between $x$ and $y$, the
comparison with constant $1$, stated for the interchange process, is Chen's moving particle lemma
\cite[Lemma~8, (3.4), p.~7]{Chen2017}.

Zhu showed that his constant $89$ cannot be replaced by a number smaller than $3/2$, from the
complete bipartite graph $K_{m,m}$, for which the comparison constant with the complete graph is
$3$ \cite[p.~3, and Proposition~5.1, p.~12]{Zhu2026RandomWalks}. \Cref{prop:constant-two} gives an explicit
four-qubit witness that the constant of \cref{thm:A} is at least $2$. The least constant is
question~(1) of \cref{sec:open}.

The proof of \cref{thm:A} follows the method of Zhu \cite{Zhu2026RandomWalks}. Zhu's proof uses the
network reduction as an operator inequality for every unitary representation
\cite[Lemma~2.3(a), p.~7]{Zhu2026RandomWalks}, the embedding into $(\C^n)^{\otimes n}$ with square
roots of partial traces \cite[Section~3, Lemma~3.1, pp.~8--9]{Zhu2026RandomWalks} and a degree
argument for the nearest vertex \cite[Lemmas~4.1 and~4.2, p.~10]{Zhu2026RandomWalks}, where the
number $64$ of the proof of \cref{thm:tensor-comparison} already appears. The step of this paper
for an arbitrary pair $\lap v\preceq\lap w$ is \cref{lem:restriction}, which passes the comparison
to the restriction of $v$ below the reduction of $w$ on every set, with the averaging over the edge
weights of $v$ in the proof of \cref{thm:tensor-comparison}. A Lean formalisation of the octopus
inequality and of the theorem of Caputo, Liggett and Richthammer is in the file
\path{OctopusInequality.lean} of \cite{FormalPapers2026}.

Spectral sparsification asks for a weight $w'$ with few nonzero entries such that
$(1-\varepsilon)\lap w\preceq\lap{w'}\preceq(1+\varepsilon)\lap w$. Batson, Spielman and
Srivastava proved that for every $d>1$ every undirected weighted graph on $n$ vertices contains a
weighted subgraph with at most $\lceil d(n-1)\rceil$ edges whose Laplacian lies between $\lap w$ and
$\frac{d+1+2\sqrt d}{d+1-2\sqrt d}\lap w$ \cite[Theorem~1.1, p.~2]{BatsonSpielmanSrivastava2012}.
Vaughn gave a randomised algorithm that with high probability finds a reweighted subgraph with
$O(n/\varepsilon^2)$ edges and error $\varepsilon$ in nearly linear time
\cite[Theorem~1, p.~1]{Vaughn2026}, through a randomised partial colouring of sums of positive
semidefinite matrices that sends an absolute-constant fraction of the coordinates to $-1$ with
operator-norm error $e^3\rho$ for every tolerance $64\sqrt{d/p}\le\rho\le1$, where $d$ is the rank
and $p$ the number of matrices \cite[Theorem~2, p.~4]{Vaughn2026}. For the quantum cut Hamiltonian
\[
\Hq pw=\sum_{i<j}w_{ij}\bigl(\Id-\Pij{ij}\bigr)\quad\text{on }(\C^p)^{\otimes n},
\]
where $\Pij{ij}$ exchanges the tensor factors $i$ and $j$ (\cref{def:states,def:interchange}), the
case $p=2$ being the Heisenberg ferromagnet, Basu, Brakensiek and Putterman asked for the
sparsifiability of the quantum cut interaction \cite[Question~10.2, p.~63]{BasuBrakensiekPutterman2026}.
Basu, Brakensiek, Kothari and Putterman proved that for $p=2$ every weighted graph on $n$ vertices
and every $\varepsilon\in(0,1)$ admit a reweighted subgraph $w'$ with
$(1-\varepsilon)\Hq2w\preceq\Hq2{w'}\preceq(1+\varepsilon)\Hq2w$ and
$O(n\log^{11}(n)/\varepsilon^2)$ edges \cite[Theorem~8.10, p.~30]{BasuBrakensiekKothariPutterman2026};
they also prove this bound for unweighted graphs with polynomially many edges
\cite[Theorem~7.4, p.~23]{BasuBrakensiekKothariPutterman2026}, and for such graphs their
Theorem~7.6 gives a randomised algorithm running in nearly linear time in the number of edges that
with probability at least $1-1/n^6$ finds such a reweighted subgraph with
$O(n\log^{29}(n)/\varepsilon^2)$ edges \cite[Theorem~7.6, p.~24]{BasuBrakensiekKothariPutterman2026}.
Citing the linear-size sparsifiers of ordinary graphs, they asked whether quantum cut sparsifiers
of size $O_\varepsilon(n)$ exist \cite[Section~9, p.~32]{BasuBrakensiekKothariPutterman2026}. In
batch \href{https://github.com/clareLab/math/tree/d0a0baeea52e81928449c007ed4e09b0bdb64034e392fe3366543f36067af6e8/batches/B0088}{\texttt{B0088}} of \cite{clarelab2026math}, at commit \texttt{d0a0baee}, the result
\texttt{R0201} gives, for every $n\ge2$, every nonnegative $w$ and every $\varepsilon\in(0,1)$, a
$w'$ with support inside that of $w$ and at most $2^{76}n\ln n/\varepsilon^2$ nonzero entries above
the diagonal such that $(1-\varepsilon)\Hq dw\preceq\Hq d{w'}\preceq(1+\varepsilon)\Hq dw$ for
every local dimension $d$ at once.

\Cref{thm:B} answers the question of Basu, Brakensiek, Kothari and Putterman for qubits: for every
$n\in\N$ with $n\ge2$, every weight $w$ on $\nset n$ and every $\varepsilon\in\R$ with
$0<\varepsilon<1$, \cref{thm:B} with $P=p=2$ gives a weight $w'$ on $\nset n$ with $w'_{ij}=0$
whenever $w_{ij}=0$, with $\supp(w')\le4\cdot126187200^2n/\varepsilon^2$, and with
$\Hq2{w'}-(1-\varepsilon)\Hq2w\succeq0$ and $(1+\varepsilon)\Hq2w-\Hq2{w'}\succeq0$.
% Lean: cor_qubit, cor_fixed_dimension (P0039/Sparsifier.lean), thm_sparsifier (P0039/Theorems.lean)

The bound is explicit in $\varepsilon$ and holds for arbitrary nonnegative weights, and
\cref{thm:B} gives the linear bound $126187200^2P^2n/\varepsilon^2$ for every fixed range
$2\le p\le P$ of local dimensions with one reweighting. Their Theorem~8.10 is the direct predecessor, and their sparsifiers are reweighted
subgraphs as well. \Cref{thm:B} is an existence statement, while their Theorem~7.6 is an
algorithm. The bound of \cref{thm:B} grows with $P^2$, so it does not give $O(n/\varepsilon^2)$
terms for all local dimensions at once with an absolute constant, the bound of Batson, Spielman and
Srivastava for ordinary graphs; this is question~(2) of \cref{sec:open}. The bound of
\texttt{R0201} does not depend on the local dimension; for local dimensions up to a fixed $P$,
\cref{thm:B} removes its logarithmic factor. Section~9 of
\cite[p.~33]{BasuBrakensiekKothariPutterman2026} also names as directions the classification of the
sparsifiability of all $2$-local Hamiltonians and hypergraph generalisations of the octopus
inequality.

Our sparsification argument follows the matrix partial-colouring approach of Reis and Rothvoss
\cite[Corollary~17 and the proof of Theorem~3]{ReisRothvoss2020} and the deterministic discrepancy
walk of Lau, Wang and Zhou \cite[Theorem~1.1, Sections~3--4]{LauWangZhou2024}.
\Cref{thm:partial-colouring} is a deterministic rank-one version in which more than three quarters
of the coordinates are frozen. The step of this paper is \cref{prop:signed}, which transfers the
construction from the Laplacian of an ordinary graph to the swap energies.

\Cref{thm:C} excludes an exact Hilbert-space representation of a natural family of powered swap
energies: by \cref{cor:no-embedding}(ii), for every $\alpha>0$ there is $m\ge3$ such that for no map
$\varphi$ of $V_m$ into a real inner product space are the squared distances
$\nrm{\varphi(x)-\varphi(y)}^2$ equal to the powers $\swe_{xy}(\tpv{\ha m})^{\alpha}$ of the swap
energies of the two-particle state $\tpv{\ha m}$ of \cref{thm:C}. This concerns a route to
\cref{thm:A,thm:B}. The order $\lap v\preceq\lap w$ gives $\dir v\le\dir w$
(\cref{sec:reduction-laplacian}), and by \cref{lem:restriction}(i) with the empty list it gives
$\sum_{x,y}v_{xy}\frob{F_x-F_y}\le\sum_{x,y}w_{xy}\frob{F_x-F_y}$ for every map $x\mapsto F_x$ into
complex matrices, that is, the comparison with constant $1$ for such squared distances in place of
the swap energies. Schoenberg states the criterion that a separable metric space embeds
isometrically in Hilbert space exactly when the squares of its distances form a conditionally
negative definite matrix \cite[\S3, (5)--(6), p.~526]{Schoenberg1938}, and every power with exponent
in $(0,1)$ of the metric of a Hilbert space embeds again \cite[Corollary~1, p.~527]{Schoenberg1938}.
The proof of \cref{thm:A} uses the square roots of reduced density matrices, which control
squared distances from above by swap energies and from below by squared differences of square
roots of energies to an auxiliary vertex (\cref{lem:upper,lem:lower}).

\subsection{Main results}\label{sec:intro-results}

The first theorem compares the interchange operators of two arbitrary weights whose Laplacians are
ordered, in every finite-dimensional unitary representation, with a universal constant.

\begin{theorem}\label{thm:A}
Let $n\in\N$ and let $v$ and $w$ be weights on $\nset n$ with $\lap w-\lap v\succeq0$. Then for
every finite set $\iota$ and every group homomorphism $\rho\colon\Sym(\nset n)\to U(\iota)$,
\[
146\,\Hint\rho w-\Hint\rho v\succeq0 .
\]
\end{theorem}
% Lean: Statements.InterchangeComparison (B0118/Statements/Main.lean), interchange_comparison (B0118/Comparison/InterchangeComparison.lean), R0281 (B0118/Verify.lean), thm_comparison (P0039/Theorems.lean)

\Cref{thm:A} is proved at the end of \cref{sec:comparison}. In the tensor representation it gives
$\Hq pv\preceq146\,\Hq pw$ for every $p$ (\cref{cor:cut-comparison}(a)), and with the complete
graph in the role of $v$ it gives comparisons through a Poincar\'e inequality for $w$
(\cref{cor:cut-comparison}(b)--(d)). For $n\le1$ there is no pair $i<j$, both operators vanish
and \cref{thm:A} holds trivially.
% Lean: cor_comparison_small_n (P0039/Comparison.lean)
The constant cannot be taken smaller than $2$, already for four qubits.

\begin{proposition}\label{prop:constant-two}
Let $v$ and $w$ be the real $\nset4\times\nset4$ matrices with $v_{01}=v_{10}=v_{23}=v_{32}=1$ and
all other entries $0$, and with $w_{ij}=1$ if exactly one of $i,j$ lies in $\{0,1\}$ and
$w_{ij}=0$ otherwise. Let $c=(1,1,-1,-1)\in\R^{\nset4}$. Let $s\colon\nset2\times\nset2\to\R$ have
$s(0,1)=1$, $s(1,0)=-1$ and $s(0,0)=s(1,1)=0$, and let $\psi\colon\nset2^{\nset4}\to\C$ be the
state $\psi(e)=s(e_0,e_1)\,s(e_2,e_3)$.
\begin{enumerate}[label=(\roman*)]
\item $v$ and $w$ are weights, $\lap w-\lap v=cc\T$, $\Ie2v\psi=16$, $\Ie2w\psi=8$; in particular
$\Ie2v\psi=2\,\Ie2w\psi$ and $\Ie2w\psi>0$.
\item Let $C\in\R$. If $C\,\Hint\rho{w'}-\Hint\rho{v'}\succeq0$ for every $n\in\N$, all weights
$v',w'$ on $\nset n$ with $\lap{w'}-\lap{v'}\succeq0$, every finite set $\iota$ and every group
homomorphism $\rho\colon\Sym(\nset n)\to U(\iota)$, then $C\ge2$.
\end{enumerate}
\end{proposition}
% Lean: cor_ratio_two, cor_constant_ge_two, cliqueWeight, bipartiteWeight, cutVector, singletAmp, pairAmp, pairState, isWeight_cliqueWeight, isWeight_bipartiteWeight, laplacian_bipartite_sub_clique, posSemidef_laplacian_bipartite_sub_clique, swapEnergy_ofReal, sum_four, swapEnergy_pairState_01, swapEnergy_pairState_23, swapEnergy_pairState_02, swapEnergy_pairState_03, swapEnergy_pairState_12, swapEnergy_pairState_13, interchangeEnergy_clique_pairState, interchangeEnergy_bipartite_pairState (P0039/Examples.lean), tensorRepresentation, interchangeOperator_tensorRepresentation (P0039/Comparison.lean), quadraticForm_quantumCutHamiltonian, smul_quantumCutHamiltonian_sub (B0118/Sparsification/Hamiltonian.lean), interchangeEnergy_smul_sub (B0118/Comparison/Averaging.lean)

The proof of \cref{prop:constant-two} is given in \cref{sec:comparison}, after that of
\cref{cor:cut-comparison}. The pair $v,w$ of \cref{prop:constant-two} has $\lap w-\lap v$ of rank
one, and for such pairs the constant $2$ suffices: if $v$ and $w$ are weights on $\nset n$ and
$\lap w-\lap v=cc\T$ for some $c\in\R^{\nset n}$, then $2\,\Hint\rho w-\Hint\rho v\succeq0$ for
every finite set $\iota$ and every group homomorphism $\rho\colon\Sym(\nset n)\to U(\iota)$.
% Lean: cor_rank_one_two, sum_weighted_octopus, positiveSide, negativeSide, positiveSide_nonneg, negativeSide_nonneg, positiveSide_mul_negativeSide, positiveSide_sub_negativeSide, cor_octopus (P0039/Comparison.lean)
Indeed $\sum_ic_i=0$ and $v_{ij}=w_{ij}+c_ic_j$ for $i\ne j$, so $v-w$ adds the weights $c_ic_j$
inside the sets where $c$ is positive and where it is negative and removes at most $w_{ij}$ between
them; \cref{cor:octopus-loewner} with centre $k$ and multiplier $\abs{c_k}$, summed over the
vertices $k$ of the opposite sign, bounds each of the two cliques by the removed part.

The second theorem gives quantum cut sparsifiers whose number of terms is linear in $n$, with one
reweighting that serves every local dimension up to a bound $P$.

\begin{theorem}\label{thm:B}
Let $n,P\in\N$ with $n\ge2$ and $P\ge2$, let $w$ be a weight on $\nset n$ and let
$\varepsilon\in\R$ with $0<\varepsilon<1$. There is a weight $w'$ on $\nset n$ such that
$w'_{ij}=0$ for all $i,j$ with $w_{ij}=0$,
\[
\supp(w')\le\frac{126187200^2P^2n}{\varepsilon^2},
\]
and for every $p\in\N$ with $2\le p\le P$,
\[
\Hq p{w'}-(1-\varepsilon)\Hq pw\succeq0\qquad\text{and}\qquad(1+\varepsilon)\Hq pw-\Hq p{w'}\succeq0 .
\]
\end{theorem}
% Lean: Statements.LinearSizeSparsifier (B0118/Statements/Main.lean), linear_size_sparsifier (B0118/Sparsification/Iteration.lean), R0282 (B0118/Verify.lean), thm_sparsifier (P0039/Theorems.lean)

\Cref{thm:B} is proved at the end of \cref{sec:sparsification}. For small $n$ it holds with
$w'=w$: if $n,P\in\N$, $w$ is a weight on $\nset n$, $\varepsilon>0$ and
$n-1\le2\cdot126187200^2P^2/\varepsilon^2$, then $w'=w$ satisfies the conclusion of \cref{thm:B},
since $2\supp(w)\le n^2-n$.
% Lean: cor_small_support, two_mul_supportSize_le (P0039/Sparsifier.lean)

The third theorem concerns the swap energies $\swe_{xy}(\psi)$ of a single state, which for
$V=\nset n$ equal $\Re\ip\psi{(\Id-\Pij{xy})\psi}$ (\cref{def:swap-energy}). A real symmetric
matrix $(d_{xy})$ is conditionally negative definite if $\sum_{x,y}c_xc_yd_{xy}\le0$ whenever
$\sum_xc_x=0$. The theorem gives, for every exponent $\alpha>0$, an explicit two-particle state
whose matrix of powers $\swe_{xy}(\psi)^{\alpha}$ violates this inequality. The vertex set is
$V_m=\nset2\times\nset m$, with elements $x=(s,b)$, and the state is the two-particle vector of
\cref{def:two-particle}, which puts the amplitude $u(x,y)$ of a symmetric $u$ on the configuration
$\mathbf 1_{x,y}$ with ones exactly at $x\ne y$ (\cref{lem:two-particle}).

\begin{theorem}\label{thm:C}
Let $\alpha\in\R$ with $\alpha>0$.
\begin{enumerate}[label=(\roman*)]
\item There is $m\in\N$ with $m\ge3$ and $(m-1)^{-\alpha}<\min(\alpha,1)$.
\item Let $m\in\N$ with $m\ge3$. Let $u\colon V_m\times V_m\to\R$ have $u((s,b),(r,e))=0$ if $s=r$ and
$b=e$, $u((s,b),(r,e))=1/(m-1)$ if $s=r$ and $b\ne e$, $u((s,b),(r,e))=1$ if $s\ne r$ and $b=e$, and
$u((s,b),(r,e))=0$ if $s\ne r$ and $b\ne e$; let $c_{(s,b)}=1$ if $s=0$ and $c_{(s,b)}=-1$ if
$s=1$; and let
\[
S=\sum_{x\in V_m}\sum_{y\in V_m}c_xc_y\,\swe_{xy}(\tpv u)^{\alpha},
\]
the swap energies being those in local dimension $2$. Then $\sum_{x\in V_m}c_x=0$,
\[
S=2^{\alpha+1}m\Bigl((m-1)\Bigl(1-\Bigl(1-\frac1{m-1}\Bigr)^{\alpha}\Bigr)-(m-1)^{-\alpha}\Bigr),
\]
and if $(m-1)^{-\alpha}<\min(\alpha,1)$, then $S>0$.
\end{enumerate}
\end{theorem}
% Lean: Statements.SwapEnergyPowerNotConditionallyNegativeDefinite (B0118/Statements/Main.lean), swapEnergy_power_not_conditionally_negative_definite, halfAmplitude_symm, halfAmplitude_self, halfAmplitude_apply, sum_sq_ite_same, sum_sq_ite_ne, swapEnergy_halfAmplitude, sum_sum_ite_eq, ite_rpow, halfSign_mul, sum_halfSign, sum_rpow_swapEnergy, min_le_mul_one_sub_rpow, exists_large_index (B0118/SwapEnergy/ConditionallyNegativeDefinite.lean), swapEnergy_self (B0118/SwapEnergy/Basic.lean), R0283 (B0118/Verify.lean), thm_not_cnd (P0039/Theorems.lean)

\Cref{thm:C} is proved at the end of \cref{sec:cnd}; there $u$ and $c$ are the half amplitude
$\ha m$ and the half sign $\hs m$ of \cref{def:two-particle}. Together with (i), part (ii) shows
that for every $\alpha>0$ there is a state $\psi$ for which $(\swe_{xy}(\psi)^{\alpha})_{x,y}$ is not
conditionally negative definite; for $\alpha=1$ every $m\ge3$ serves, and then
$S=4m(1-1/(m-1))$ (\cref{cor:no-embedding}). The state $\tpv u$ is not normalised; dividing it by
its norm divides $S$ by a positive power of that norm, so the sign does not change
(\cref{cor:normalised}).

\subsection{Outline of the proof}\label{sec:intro-outline}

The proof of \cref{thm:A} has three steps. First, the swap energies are the quadratic-form values
of the individual swap terms, $\swe_{ij}(\psi)=\ip\psi{(\Id-\Pij{ij})\psi}$, and the interchange
energy is the quadratic form $\ip\psi{\Hq pu\psi}$ of the quantum cut Hamiltonian
(\cref{lem:hamiltonian}); the square roots of the swap energies satisfy a quasi-triangle
inequality (\cref{lem:quasi-triangle}). Every unitary representation of $\Sym(\nset n)$ reduces to
the tensor power $(\C^n)^{\otimes n}$ (\cref{prop:tensor-to-rep}), so that \cref{thm:A} becomes an
inequality between the ordered energies $\Qe v\psi$ and $\Qe w\psi$ of states $\psi$.

Second, the octopus inequality (\cref{thm:octopus}), proved for every orthogonal representation by
expanding the defect into quartic terms whose symmetrisations are nonnegative through eight
identities in the group rings of $\Sym(\nset2)$, $\Sym(\nset3)$, $\Sym(\nset4)$ and
$\Sym(\nset5)$, shows that eliminating a vertex
does not increase the ordered energy (\cref{prop:kron}). For every list $l$ of vertices,
\cref{lem:restriction} bounds the energy of the restriction of $v$ off $l$ by that of the reduction
of $w$ onto the complement of $l$, for real and for matrix-valued maps.

Third, the inequality $\frob{\sqrt{XX\hc}-\sqrt{YY\hc}}\le2\frob{X-Y}$ (\cref{lem:sqrt-bound})
controls the squared distances of the square roots $\Fd Sx$ of reduced density matrices from above
by swap energies and from below by squared differences of square roots of energies to an auxiliary
vertex (\cref{lem:upper,lem:lower}). The proof of \cref{thm:tensor-comparison} chooses for every
vertex a nearest neighbour in the swap energies, splits each $\swe_{xy}$ by the quasi-triangle
inequality, bounds the nearest-neighbour part by degrees and the remainder, after averaging over
all sets of auxiliary vertices with the edge weights of $v$, by the embedding and the network
reduction; this gives the constant $146=18+2\cdot64$ and proves \cref{thm:A}.

The proof of \cref{thm:B} rests on the vertex bound
$\sum_{i,j}u_iu_j\swe_{ij}\le p\sum_iu_i^2\swe_{ik}$ for $\sum_iu_i=0$ and $p\ge2$
(\cref{prop:vertex}), the only place where the local dimension enters. Let $h$ be a symmetric
signed perturbation of $w$ with $\abs{h_{ij}}\le w_{ij}$, nonzero only on a symmetric relation $A$
whose pairs $(i,j)$ satisfy $w_{ij}\le w_{ik}$ for every $k$ in a set $N_i$ of $K>0$ vertices, and
assume $\abs{\dir h(f)}\le\delta\,\dir{\rstp wA}(f)$ for every $f$, with $\delta\ge0$, $\eta>0$ and
$4(\delta^2+1/K)\le\eta^2$. Then for every $p\ge2$, \cref{prop:signed} bounds
$\abs{\sum_{i,j}h_{ij}\swe_{ij}(\psi)}$ by $(2920p+1)\,\eta\,\Qe w\psi$: the matrix
$\lap{w+\eta^{-1}h}$ factors as $RR\T$, the weight $v$ with $v_{ii}=0$ and $v_{ij}=2R_{ij}^2$ for
$i\ne j$ satisfies $\dir v\le40\,\dir w$ and is compared with $40w$ by
\cref{thm:tensor-comparison}, and the vertex bound turns the factorisation into a bound on the
energies. A deterministic spectral partial colouring of rank-one frames by a barrier walk
(\cref{thm:partial-colouring}) yields such perturbations; each step removes a fixed fraction of
the support, and the iteration has errors that form a geometric series. Finally, \cref{thm:C}
follows from the computation of all swap energies of two-particle states in \cref{sec:cnd}.

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0118}{\texttt{B0118}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where \cref{thm:A,thm:B,thm:C} are the results
\texttt{R0281}, \texttt{R0282} and \texttt{R0283}, and in the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0039/lean}{\texttt{papers/P0039/lean}} of
\cite{li2026math}. \Cref{app:lean} lists the declarations of every
numbered statement.

\section{Notation and definitions}\label{sec:defs}

This section fixes the conventions of the paper and defines the objects that several sections use:
weights and Laplacians, states, swap operators and swap energies, the interchange operator of a
representation, the quantum cut Hamiltonian, Dirichlet energies and vertex elimination. Objects
that are used in a single section are defined there.

\subsection{Conventions}\label{sec:conventions}

The natural numbers $\N$ contain $0$. For $n\in\N$ we write $\nset n=\{0,1,\dots,n-1\}$, ordered as
a subset of $\N$; so $i<j$ for $i,j\in\nset n$ is the order of natural numbers. The cardinality of a
finite set $A$ is $\card A$. For a statement $\Phi$ the Iverson bracket $\ind\Phi$ is $1$ if
$\Phi$ holds and $0$ otherwise.

Division is total: $t/0=0$ for every real or complex $t$, $0^{-1}=0$ and $0^{-1/2}=0$. The inverse $M^{-1}$ of a
square matrix $M$ is the matrix inverse if $\det M\ne0$ and the zero matrix otherwise. For a real
number $d\ge0$ and $\alpha\in\R$, $d^{\alpha}$ is the real power: $d^{\alpha}=\exp(\alpha\log d)$
if $d>0$, $0^{\alpha}=0$ if $\alpha\ne0$, and $0^0=1$. In expressions such as $m-1$ with $m\in\N$
the subtraction is that of real numbers after $m$ is read as a real number.

For a finite set $V$, $\Sym(V)$ is the group of permutations of $V$, with product
$(gh)(x)=g(h(x))$. For $i,j\in V$, $\tau_{ij}\in\Sym(V)$ is the transposition of $i$ and $j$,
with $\tau_{ii}=1$; thus $\tau_{ij}=\tau_{ji}$ and $\tau_{ij}^2=1$.

For finite sets $a,b$, a matrix $M\in\C^{a\times b}$ is a function $a\times b\to\C$, with entries
$M_{xy}$. Its transpose is $M\T$ and its conjugate transpose is $M\hc$, $(M\hc)_{yx}=\cj{M_{xy}}$.
The identity matrix is $\Id$. For $\xi,\chi\in\C^{a}$ we put
$\ip\xi\chi=\sum_{x\in a}\cj{\xi_x}\chi_x$ and $\nrm\xi^2=\ip\xi\xi$. A square matrix $M$ is
\emph{Hermitian} if $M\hc=M$; it is \emph{positive semidefinite}, written $M\succeq0$, if it is
Hermitian and $\sum_{x,y\in a}\cj{\xi_x}M_{xy}\xi_y$ is a nonnegative real number for every
$\xi\in\C^{a}$; and $M\preceq N$, the \emph{Loewner order}, means $N-M\succeq0$. A real matrix is
read as a complex matrix with real entries; for a real square matrix $M$, $M\succeq0$ means that $M$
is symmetric and $x\T Mx\ge0$ for every real vector $x$. A complex number $t$ acts on matrices by
entrywise multiplication, and a real number is read as a complex number. The \emph{unitary group}
$U(a)$ is the group of matrices $U\in\C^{a\times a}$ with $U\hc U=UU\hc=\Id$, under
matrix multiplication. For a positive semidefinite matrix $M$, $\sqrt M$ is its unique positive
semidefinite square root, and $\tr M$ is the trace of a square matrix $M$.

\subsection{Weights and Laplacians}\label{sec:weights}

\begin{definition}\label{def:weight}
Let $n\in\N$. A \emph{weight} on $\nset n$ is a real matrix $w\in\R^{\nset n\times\nset n}$ with
$w\T=w$, $w_{ii}=0$ for every $i$ and $w_{ij}\ge0$ for all $i,j$. For every real matrix
$w\in\R^{\nset n\times\nset n}$, the \emph{Laplacian} of $w$ is the real matrix
\[
\lap w=\diag\Bigl(\sum_{j\in\nset n}w_{ij}\Bigr)_{i\in\nset n}-w,
\]
and the \emph{degree} of $k\in\nset n$ is $\dg wk=\sum_{a\in\nset n}w_{ka}$. The \emph{support
size} of $w$ is the natural number
\[
\supp(w)=\card{\{(i,j)\in\nset n\times\nset n : i<j,\ w_{ij}\ne0\}}.
\]
\end{definition}
% Lean: IsWeight, laplacian, supportSize (B0118/Statements/Main.lean)

\subsection{States, swap operators and swap energies}\label{sec:states}

\begin{definition}\label{def:states}
Let $V$ be a finite set and $p\in\N$. A \emph{configuration} is a map $c\colon V\to\nset p$, and
$\nset p^V$ is the finite set of configurations. A \emph{state} is any function
$\psi\colon\nset p^V\to\C$, that is, a vector of $\C^{\nset p^V}=(\C^p)^{\otimes V}$; states are
not required to be normalised. Configurations carry the right action $c\mapsto c\circ g$ of
$g\in\Sym(V)$; for each $g$ this map is a bijection of $\nset p^V$ with inverse $c\mapsto c\circ g^{-1}$. For $i,j\in V$ the
\emph{swap operator} $\Pij{ij}\in\C^{\nset p^V\times\nset p^V}$ has entries
$(\Pij{ij})_{c,c'}=\ind{c'=c\circ\tau_{ij}}$; for $V=\nset n$ it acts by
$(\Pij{ij}\psi)(c)=\psi(c\circ\tau_{ij})$ (\cref{lem:hamiltonian}), exchanging the tensor factors
$i$ and $j$.
\end{definition}
% Lean: precompose (B0118/SwapEnergy/Basic.lean), swapOperator (B0118/Statements/Main.lean)

\begin{definition}\label{def:swap-energy}
Let $V$ be a finite set, $p\in\N$ and $\psi\colon\nset p^V\to\C$ a state. The \emph{correlation} of
$\psi$ at $g\in\Sym(V)$ is
\[
\corr\psi(g)=\sum_{c\in\nset p^V}\cj{\psi(c)}\,\psi(c\circ g)\in\C.
\]
For $i,j\in V$ the \emph{swap energy} of $\psi$ at $i,j$ is the real number
\[
\swe_{ij}(\psi)=\Re\sum_{c\in\nset p^V}\cj{\psi(c)}\bigl(\psi(c)-\psi(c\circ\tau_{ij})\bigr).
\]
For $V=\nset n$ it equals $\Re\ip{\psi}{(\Id-\Pij{ij})\psi}$ (\cref{lem:hamiltonian}). We write
$\swe_{ij}$ for $\swe_{ij}(\psi)$ when $\psi$ is fixed.
\end{definition}
% Lean: correlation (B0118/SwapEnergy/Basic.lean), swapEnergy (B0118/Statements/Main.lean)

\begin{definition}\label{def:interchange}
Let $n\in\N$, let $\iota$ be a finite set and let $\rho\colon\Sym(\nset n)\to U(\iota)$ be a group
homomorphism. For a real matrix $u\in\R^{\nset n\times\nset n}$ the \emph{interchange operator}
of $u$ in $\rho$ is the matrix
\[
\Hint\rho u=\sum_{\substack{i,j\in\nset n\\ i<j}}u_{ij}\bigl(\Id-\rho(\tau_{ij})\bigr)\in\C^{\iota\times\iota}.
\]
For $p\in\N$ the \emph{quantum cut Hamiltonian} of $u$ in local dimension $p$ is the matrix
\[
\Hq pu=\sum_{\substack{i,j\in\nset n\\ i<j}}u_{ij}\bigl(\Id-\Pij{ij}\bigr)\in\C^{\nset p^{\nset n}\times\nset p^{\nset n}},
\]
with $\Pij{ij}$ the swap operator of \cref{def:states} for $V=\nset n$. For a state
$\psi\colon\nset p^{\nset n}\to\C$ the \emph{interchange energy} and the \emph{ordered energy} of
$u$ at $\psi$ are the real numbers
\[
\Ie pu\psi=\sum_{\substack{i,j\in\nset n\\ i<j}}u_{ij}\swe_{ij}(\psi),\qquad
\Qe u\psi=\sum_{i,j\in\nset n}u_{ij}\swe_{ij}(\psi).
\]
\end{definition}
% Lean: interchangeOperator, quantumCutHamiltonian (B0118/Statements/Main.lean), interchangeEnergy (B0118/Representation/RegularRepresentation.lean), sum_mul_swapEnergy_le (B0118/Comparison/TensorComparison.lean)

\subsection{Dirichlet energies and vertex elimination}\label{sec:dirichlet}

\begin{definition}\label{def:dirichlet}
Let $n\in\N$ and let $w\in\R^{\nset n\times\nset n}$ be a real matrix. For $f,g\colon\nset n\to\R$
the \emph{Dirichlet energy} and the \emph{Dirichlet form} of $w$ are
\[
\dir w(f)=\frac12\sum_{i,j\in\nset n}w_{ij}(f_i-f_j)^2,\qquad
\dform w(f,g)=\frac12\sum_{i,j\in\nset n}w_{ij}(f_i-f_j)(g_i-g_j).
\]
\end{definition}
% Lean: dirichletEnergy (B0118/Laplacian/Reduction.lean), dirichletForm (B0118/Sparsification/BilinearBound.lean)

\begin{definition}\label{def:elimination}
Let $n\in\N$ and $w\in\R^{\nset n\times\nset n}$.
\begin{enumerate}[label=(\alph*)]
\item For $k\in\nset n$ the \emph{elimination} of $k$ from $w$ is the matrix
$\elim wk\in\R^{\nset n\times\nset n}$ with
\[
(\elim wk)_{ij}=
\begin{cases}
0&\text{if }i=k\text{ or }j=k\text{ or }i=j,\\
w_{ij}+w_{ik}w_{kj}/\dg wk&\text{otherwise},
\end{cases}
\]
with $\dg wk=\sum_{a\in\nset n}w_{ka}$ and $t/0=0$.
\item For a finite list $l=(k_1,\dots,k_r)$ of elements of $\nset n$, repetitions allowed, the
elimination of $l$ from $w$ is defined by recursion on the list: $\elim w{()}=w$ and
$\elim w{(k_1,\dots,k_r)}=\elim{(\elim w{k_1})}{(k_2,\dots,k_r)}$.
\item For such a list $l$, the \emph{restriction} $\rstl wl\in\R^{\nset n\times\nset n}$ of $w$
off $l$ is $(\rstl wl)_{ij}=w_{ij}$ if neither $i$ nor $j$ occurs in $l$, and
$(\rstl wl)_{ij}=0$ otherwise.
\item For a relation $A\subseteq\nset n\times\nset n$, the \emph{restriction} of $w$ to $A$ is the
matrix $\rstp wA$ with $(\rstp wA)_{ij}=w_{ij}$ if $(i,j)\in A$ and $(\rstp wA)_{ij}=0$ otherwise.
We write $A(i,j)$ for $(i,j)\in A$, and call $A$ symmetric if $A(i,j)$ implies $A(j,i)$.
\end{enumerate}
\end{definition}
% Lean: vertexElimination, eliminateList, restrictWeight (B0118/Laplacian/Reduction.lean), restrictPairs (B0118/Sparsification/CommutatorBound.lean)

\section{Swap energies}\label{sec:swap}

This section collects the identities and inequalities for swap energies that the later sections
use: the calculus of correlations, Gram sums and difference vectors, the quasi-triangle inequality,
and the quadratic forms of the quantum cut Hamiltonian. Throughout, $V$ is a finite set, $p\in\N$
and $\psi\colon\nset p^V\to\C$ is a state in the sense of \cref{def:states}.

Since $c\mapsto c\circ g$ is a bijection of $\nset p^V$ (\cref{def:states}),
$\sum_{c\in\nset p^V}F(c\circ g)=\sum_{c\in\nset p^V}F(c)$ for every $g\in\Sym(V)$ and every map
$F$ from $\nset p^V$ to a commutative additive monoid. Applied to
$F(c)=\cj{\psi(c)}\,\psi(c\circ(g^{-1}h))$, and since $(c\circ g)\circ(g^{-1}h)=c\circ h$, it gives
$\sum_c\cj{\psi(c\circ g)}\,\psi(c\circ h)=\corr\psi(g^{-1}h)$ for all $g,h\in\Sym(V)$; with $h=1$,
taking complex conjugates termwise, $\corr\psi(g^{-1})=\cj{\corr\psi(g)}$, so
$\Re\corr\psi(g^{-1})=\Re\corr\psi(g)$. Multiplying out the definition,
$\swe_{ij}(\psi)=\Re\corr\psi(1)-\Re\corr\psi(\tau_{ij})$; since $\tau_{ii}=1$ and
$\tau_{ij}=\tau_{ji}$, $\swe_{ii}(\psi)=0$ and $\swe_{ij}(\psi)=\swe_{ji}(\psi)$.

For finite sets $\iota,\kappa$, real numbers $u_i$ and vectors $z_i\in\C^{\kappa}$ ($i\in\iota$), the
\emph{Gram identity} is
\[
\Re\sum_{x\in\kappa}\cj{\Bigl(\sum_{i\in\iota}u_iz_i(x)\Bigr)}\sum_{j\in\iota}u_jz_j(x)
=\sum_{i\in\iota}\sum_{j\in\iota}u_iu_j\,\Re\sum_{x\in\kappa}\cj{z_i(x)}\,z_j(x)\ge0 ;
\]
the equality is the expansion of the product, the $u_i$ being real, and the left side is
$\sum_x\abs{a_x}^2$ with $a_x=\sum_iu_iz_i(x)$.

For $g\in\Sym(V)$ the \emph{difference vector} of $\psi$ at $g$ is $\Delta_g\in\C^{\nset p^V}$,
$\Delta_g(c)=\psi(c)-\psi(c\circ g)$. Summing $\abs{a-b}^2=2\Re\bigl(\cj a(a-b)\bigr)+\abs b^2-\abs a^2$
over $a=\psi(c)$, $b=\psi(c\circ\tau_{ij})$, and using that the sums of $\abs{\psi(c\circ\tau_{ij})}^2$
and of $\abs{\psi(c)}^2$ agree, gives
\[
\sum_{c\in\nset p^V}\abs{\psi(c)-\psi(c\circ\tau_{ij})}^2=\nrm{\Delta_{\tau_{ij}}}^2=2\swe_{ij}(\psi);
\]
hence $\swe_{ij}(\psi)\ge0$ and $\nrm{\Delta_{\tau_{ij}}}=\sqrt2\,\sqrt{\swe_{ij}(\psi)}$. For
$a,b\in\Sym(V)$ the sum $\Delta_a(c)+\Delta_b(c\circ a)+\Delta_a(c\circ(ab))$ telescopes to
$\psi(c)-\psi(c\circ(aba))=\Delta_{aba}(c)$; since $c\mapsto\varphi(c\circ g)$ has the norm of
$\varphi$ for every $\varphi$ and $g$, the triangle inequality gives
$\nrm{\Delta_{aba}}\le2\nrm{\Delta_a}+\nrm{\Delta_b}$.
% Lean: precompose, sum_comp_perm, sum_star_comp_mul_comp, correlation_inv, re_correlation_inv, swapEnergy_eq, swapEnergy_self, swapEnergy_comm, re_star_mul_self_nonneg, star_sum_mul_sum, gram_expansion, gram_nonneg (B0118/SwapEnergy/Basic.lean), differenceVector, norm_toLp_comp, normSq_sub_eq, norm_differenceVector_sq, swapEnergy_nonneg, norm_differenceVector, differenceVector_mul_mul, norm_differenceVector_mul_mul_le (B0118/SwapEnergy/TriangleInequality.lean), sum_norm_sub_sq (B0118/SwapEnergy/PartialTrace.lean)

The quasi-triangle inequality compares the swap energies of the three pairs formed by three
points. It is used in the comparison theorem of \cref{sec:comparison} to pass from a pair $x,y$ to a
pair $x,z$ with a nearby third point $z$.

\begin{lemma}\label{lem:quasi-triangle}
Let $V$ be a finite set, $p\in\N$, $\psi\colon\nset p^V\to\C$ and $x,y,z\in V$ with $x\ne y$ and
$y\ne z$. Then
\[
\sqrt{\swe_{xy}(\psi)}\le2\sqrt{\swe_{xz}(\psi)}+\sqrt{\swe_{yz}(\psi)}
\qquad\text{and}\qquad
\swe_{xy}(\psi)\le18\,\swe_{xz}(\psi)+2\Bigl(\sqrt{\swe_{yz}(\psi)}-\sqrt{\swe_{xz}(\psi)}\Bigr)^2.
\]
\end{lemma}
% Lean: sqrt_swapEnergy_le, swapEnergy_le_of_triangle (B0118/SwapEnergy/TriangleInequality.lean)

\begin{proof}
Since $y\ne z$ and $y\ne x$, conjugating $\tau_{yz}$ by $\tau_{zx}$ gives
$\tau_{zx}\tau_{yz}\tau_{zx}=\tau_{\tau_{zx}(y)\,\tau_{zx}(z)}=\tau_{yx}=\tau_{xy}$. The bound
for difference vectors with $a=\tau_{zx}$ and $b=\tau_{yz}$ gives
$\nrm{\Delta_{\tau_{xy}}}\le2\nrm{\Delta_{\tau_{zx}}}+\nrm{\Delta_{\tau_{yz}}}$. Since
$\nrm{\Delta_{\tau_{ij}}}=\sqrt2\,\sqrt{\swe_{ij}}$ and $\swe_{zx}=\swe_{xz}$, this reads $\sqrt2\sqrt{\swe_{xy}}\le2\sqrt2\sqrt{\swe_{xz}}+\sqrt2\sqrt{\swe_{yz}}$, and division by
$\sqrt2>0$ gives the first inequality.

For the second put $r=\sqrt{\swe_{xy}}$, $a=\sqrt{\swe_{xz}}$ and $b=\sqrt{\swe_{yz}}$. The
energies are nonnegative, so $r^2=\swe_{xy}$ and $a^2=\swe_{xz}$. The
first inequality is $0\le r\le 3a+(b-a)$, hence
$r^2\le(3a+(b-a))^2=9a^2+6a(b-a)+(b-a)^2$, and $6a(b-a)\le9a^2+(b-a)^2$ because
$(3a-(b-a))^2\ge0$. Together $\swe_{xy}=r^2\le18a^2+2(b-a)^2$.
\end{proof}

For $V=\nset n$ the swap energies are the values of the quadratic forms of $\Id-\Pij{ij}$, and the
interchange energy is the quadratic form of the quantum cut Hamiltonian. The next lemma records this together with the linear identities between Hamiltonians and energies
that the comparison theorem and the sparsification use.

\begin{lemma}\label{lem:hamiltonian}
Let $n,p\in\N$, and let $\Pij{ij}$ and $\Hq pu$ be the swap operators and quantum cut Hamiltonians
on $\C^{\nset p^{\nset n}}$.
\begin{enumerate}[label=(\roman*)]
\item For all $i,j\in\nset n$, $\psi\colon\nset p^{\nset n}\to\C$ and
$c\in\nset p^{\nset n}$, $(\Pij{ij}\psi)(c)=\psi(c\circ\tau_{ij})$; and $\Pij{ij}\hc=\Pij{ij}$.
\item For all $i,j\in\nset n$ and $\psi\colon\nset p^{\nset n}\to\C$,
$\ip\psi{(\Id-\Pij{ij})\psi}=\swe_{ij}(\psi)$, read as a complex number.
\item For every real matrix $u\in\R^{\nset n\times\nset n}$ and every $\psi$,
$\ip\psi{\Hq pu\psi}=\Ie pu\psi$, read as a complex number; $\Hq pu$ is Hermitian; and if
$\Ie pu\psi\ge0$ for every $\psi\colon\nset p^{\nset n}\to\C$, then $\Hq pu\succeq0$.
\item For every $a\in\R$ and all real matrices $v,w\in\R^{\nset n\times\nset n}$,
$\Hq pv-a\Hq pw=\Hq p{v-aw}$ and $a\Hq pw-\Hq pv=\Hq p{aw-v}$.
\item For every $a\in\R$, all real matrices $v,w\in\R^{\nset n\times\nset n}$ and every $\psi$,
$\Ie p{aw-v}\psi=a\Ie pw\psi-\Ie pv\psi$ and $\Ie p{v-aw}\psi=\Ie pv\psi-a\Ie pw\psi$.
\item If $u\in\R^{\nset n\times\nset n}$ is symmetric, then $\Qe u\psi=2\Ie pu\psi$ for every
$\psi$.
\item If $w$ is a weight on $\nset n$, then $\Qe w\psi\ge0$ for every $\psi$.
\end{enumerate}
\end{lemma}
% Lean: swapOperator_mulVec, swapOperator_conjTranspose, quadraticForm_one_sub_swapOperator, quadraticForm_quantumCutHamiltonian, isHermitian_quantumCutHamiltonian, posSemidef_quantumCutHamiltonian, quantumCutHamiltonian_sub_smul, smul_quantumCutHamiltonian_sub (B0118/Sparsification/Hamiltonian.lean), interchangeEnergy_smul_sub, sum_sum_eq_two_mul_interchangeEnergy (B0118/Comparison/Averaging.lean), interchangeEnergy_sub_smul, sum_mul_swapEnergy_nonneg (B0118/Sparsification/Iteration.lean)

\begin{proof}
(i) $(\Pij{ij}\psi)(c)=\sum_{c'}\ind{c'=c\circ\tau_{ij}}\psi(c')=\psi(c\circ\tau_{ij})$. The entries
of $\Pij{ij}$ are real and $(\Pij{ij})_{c',c}=\ind{c=c'\circ\tau_{ij}}=\ind{c'=c\circ\tau_{ij}}$,
since $\tau_{ij}^2=1$.

(ii) By (i), $\ip\psi{(\Id-\Pij{ij})\psi}=\sum_c\cj{\psi(c)}(\psi(c)-\psi(c\circ\tau_{ij}))
=\sum_c\abs{\psi(c)}^2-\corr\psi(\tau_{ij})$, whose real part is $\swe_{ij}(\psi)$. Since
$\tau_{ij}^{-1}=\tau_{ij}$ and $\corr\psi(g^{-1})=\cj{\corr\psi(g)}$, $\corr\psi(\tau_{ij})$ is real,
so the imaginary part is $0$.

(iii) By linearity and (ii), $\ip\psi{\Hq pu\psi}=\sum_{i<j}u_{ij}\swe_{ij}(\psi)=\Ie pu\psi$. Each
summand $u_{ij}(\Id-\Pij{ij})$ is Hermitian by (i), so $\Hq pu$ is Hermitian, and a Hermitian matrix
with nonnegative quadratic form is positive semidefinite.

(iv) and (v) The summands over $i<j$ agree term by term, for instance
$v_{ij}(\Id-\Pij{ij})-a\,w_{ij}(\Id-\Pij{ij})=(v_{ij}-aw_{ij})(\Id-\Pij{ij})$.

(vi) For every ordered pair, $u_{ij}\swe_{ij}=\ind{i<j}\,u_{ij}\swe_{ij}+\ind{j<i}\,u_{ji}\swe_{ji}$,
by $\swe_{ii}=0$, $u_{ij}=u_{ji}$ and $\swe_{ij}=\swe_{ji}$. Summing over all $(i,j)$ gives
$\Qe u\psi=2\Ie pu\psi$.

(vii) Every summand $w_{ij}\swe_{ij}(\psi)$ is nonnegative, since $w_{ij}\ge0$ and
$\swe_{ij}(\psi)\ge0$.
\end{proof}

\section{From the tensor power to every representation}\label{sec:rep}

The comparison theorem is proved for states on the tensor power $(\C^p)^{\otimes n}$, where swap
energies are available. This section shows that local dimension $p=n$ already controls every
finite-dimensional unitary representation of $\Sym(\nset n)$: the matrix coefficients of the
representation, read on the configurations that are permutations, are states on
$\nset n^{\nset n}$, and the sum of their swap energies is $\card{\Sym(\nset n)}$ times the
quadratic form of the interchange operator. The result is used in the proof of \cref{thm:A} at the
end of \cref{sec:comparison}.

Let $\rho\colon\Sym(\nset n)\to U(\iota)$ be a group homomorphism, $\iota$ a finite set. Since
$\tau_{ij}^{-1}=\tau_{ij}$ and $\rho(\tau_{ij})$ is unitary, $\rho(\tau_{ij})\hc=\rho(\tau_{ij})$.
Hence, for every real matrix $u\in\R^{\nset n\times\nset n}$, $\Hint\rho u$ is Hermitian and
$\ip\xi{\Hint\rho u\xi}=\sum_{i<j}u_{ij}\ip\xi{(\Id-\rho(\tau_{ij}))\xi}$ for every
$\xi\in\C^{\iota}$; and, comparing the summands term by term,
$c\,\Hint\rho w-\Hint\rho v=\Hint\rho{cw-v}$ for every $c\in\R$ and all real matrices
$v,w\in\R^{\nset n\times\nset n}$.
% Lean: representationMatrix, star_representationMatrix_swap, interchangeOperator_eq, isHermitian_interchangeOperator, smul_interchangeOperator_sub, quadraticForm_interchangeOperator (B0118/Representation/RegularRepresentation.lean)

\begin{proposition}\label{prop:tensor-to-rep}
Let $n\in\N$, let $\iota$ be a finite set and let $u\in\R^{\nset n\times\nset n}$ be a real matrix
such that $\Ie nu\psi\ge0$ for every $\psi\colon\nset n^{\nset n}\to\C$. Then $\Hint\rho u\succeq0$
for every group homomorphism $\rho\colon\Sym(\nset n)\to U(\iota)$.
\end{proposition}
% Lean: posSemidef_interchangeOperator, interchangeEnergy, representationMatrix, representationMatrix_mul, star_representationMatrix_mul_self, star_representationMatrix_swap, star_mulVec_dotProduct_mulVec, interchangeOperator_eq, isHermitian_interchangeOperator, smul_interchangeOperator_sub, quadraticForm_interchangeOperator, matrixCoefficient, matrixCoefficient_perm, matrixCoefficient_of_not_bijective, sum_eq_sum_perm, sum_swapEnergy_matrixCoefficient (B0118/Representation/RegularRepresentation.lean)

\begin{proof}
Let $\xi\in\C^{\iota}$. For $k\in\iota$ the \emph{matrix coefficient} of $\rho$ at $\xi$ and $k$ is
the state $\psi_k\colon\nset n^{\nset n}\to\C$ with $\psi_k(c)=(\rho(\sigma_c)\xi)_k$ if
$c\colon\nset n\to\nset n$ is bijective, $\sigma_c$ being $c$ read as a permutation, and
$\psi_k(c)=0$ otherwise. Fix $i,j\in\nset n$ and put $\tau=\tau_{ij}$. In the sum defining
$\swe_{ij}(\psi_k)$ the terms of the maps $c$ that are not bijective vanish; the bijective maps are
the permutations, each once; and for a permutation $\sigma$ the map $\sigma\circ\tau$ is the
permutation $\sigma\tau$, so $\psi_k(\sigma\circ\tau)=(\rho(\sigma)\rho(\tau)\xi)_k$. Summing over
$k$ and using $\rho(\sigma)\hc\rho(\sigma)=\Id$,
\[
\sum_{k\in\iota}\swe_{ij}(\psi_k)
=\Re\sum_{\sigma\in\Sym(\nset n)}\ip{\rho(\sigma)\xi}{\rho(\sigma)(\Id-\rho(\tau))\xi}
=\card{\Sym(\nset n)}\cdot\Re\ip\xi{(\Id-\rho(\tau))\xi}.
\]
Let $z=\ip\xi{\Hint\rho u\xi}$; it is real, since $\Hint\rho u$ is Hermitian. Multiplying the
display by $u_{ij}$ and summing over $i<j$ gives, with $N=\card{\Sym(\nset n)}>0$,
$N\,z=\sum_{k\in\iota}\Ie nu{\psi_k}\ge0$. Hence $z\ge0$ for every $\xi$, and the Hermitian
matrix $\Hint\rho u$ is positive semidefinite.
\end{proof}

In particular, sparsification in local dimension $n$ is sparsification in every representation.

\begin{corollary}\label{cor:all-representations}
Let $n\in\N$, let $w,w'\in\R^{\nset n\times\nset n}$ be real matrices and let $\varepsilon\in\R$.
Then $\Hq n{w'}-(1-\varepsilon)\Hq nw\succeq0$ and $(1+\varepsilon)\Hq nw-\Hq n{w'}\succeq0$ if
and only if $\Hint\rho{w'}-(1-\varepsilon)\Hint\rho w\succeq0$ and
$(1+\varepsilon)\Hint\rho w-\Hint\rho{w'}\succeq0$ for every finite set $\iota$ and every group
homomorphism $\rho\colon\Sym(\nset n)\to U(\iota)$.
\end{corollary}
% Lean: cor_sparsifier_all_representations, interchangeOperator_sub_smul, posSemidef_interchangeOperator_of_tensor, tensorRepresentation, interchangeOperator_tensorRepresentation (P0039/Comparison.lean), quadraticForm_quantumCutHamiltonian, quantumCutHamiltonian_sub_smul, smul_quantumCutHamiltonian_sub (B0118/Sparsification/Hamiltonian.lean), posSemidef_interchangeOperator (B0118/Representation/RegularRepresentation.lean)

\begin{proof}
Put $u=w'-(1-\varepsilon)w$ and $u'=(1+\varepsilon)w-w'$. By the linear identities above and those
of \cref{lem:hamiltonian}, the four matrices of the statement are $\Hq nu$, $\Hq n{u'}$,
$\Hint\rho u$ and $\Hint\rho{u'}$, and $\Ie nu\psi$ is the quadratic form of $\Hq nu$ at $\psi$.
If $\Hq nu\succeq0$, then $\Ie nu\psi\ge0$ for every $\psi$, and \cref{prop:tensor-to-rep} gives
$\Hint\rho u\succeq0$; the same holds for $u'$. Conversely, the permutation matrices
$T(g)_{c,c'}=\ind{c'=c\circ g}$ on $\C^{\nset n^{\nset n}}$ form a group homomorphism $T$ with
$\Hint Tu=\Hq nu$ (proof of \cref{cor:cut-comparison}(a)).
\end{proof}

\section{The octopus inequality}\label{sec:octopus}

This section proves the octopus inequality (\cref{thm:octopus}) for every orthogonal
representation of $\Sym(\nset n)$. The inequality is reduced to the nonnegativity of quartic terms.
Quartic terms containing the centre $k$ have zero coefficient. For every remaining tuple, its
symmetrisation is represented by a self-adjoint group-ring element $Z$ satisfying $Z^2=96Z$, and
such an element has a nonnegative quadratic form in every orthogonal representation. The octopus
inequality is applied to the representation of $\Sym(\nset n)$ on the tensor power in
\cref{sec:reduction}, where it shows that the elimination of a vertex does not increase the
weighted sum of swap energies, and its operator form for unitary representations is
\cref{cor:octopus-loewner}.

Throughout, $\alpha$ is a finite set. The \emph{real inner product} of $f,g\colon\alpha\to\C$ is
$\ipR fg=\Re\sum_{x\in\alpha}\cj{f(x)}\,g(x)$. A homomorphism of monoids $\rho$ from a group $G$ to
the monoid of $\R$-linear maps $\C^{\alpha}\to\C^{\alpha}$ under composition is \emph{orthogonal}
if $\ipR{\rho(g)f}{\rho(g)f'}=\ipR f{f'}$ for all $g\in G$ and $f,f'\colon\alpha\to\C$; an
$\R$-linear map $T$ is \emph{symmetric} if $\ipR{Tf}{f'}=\ipR f{Tf'}$ for all $f,f'$. If
$G=\Sym(\beta)$ for a set $\beta$, the \emph{swap energy} of $\psi\colon\alpha\to\C$ in $\rho$ at
$i,j\in\beta$ is the real number $\swr\rho_{ij}(\psi)=\ipR\psi{\psi-\rho(\tau_{ij})\psi}$.

\begin{theorem}\label{thm:octopus}
Let $\alpha$ be a finite set, $n\in\N$, and $\rho$ an orthogonal homomorphism of monoids from
$\Sym(\nset n)$ to the $\R$-linear maps $\C^{\alpha}\to\C^{\alpha}$. Let $k\in\nset n$ and
$x\colon\nset n\to\R$ with $x_i\ge0$ for every $i$ and $x_k=0$, and let $\psi\colon\alpha\to\C$.
Then
\[
\sum_{i,j\in\nset n}x_ix_j\,\swr\rho_{ij}(\psi)\le2\Bigl(\sum_{i\in\nset n}x_i\Bigr)
\sum_{j\in\nset n}x_j\,\swr\rho_{jk}(\psi).
\]
\end{theorem}

\begin{proof}
We use the group-algebra proof of the octopus inequality due to Cesi
\cite[Theorem~4.2, (4.6)--(4.11), Lemma~4.4, Tables~1--2]{Cesi2016}: the square of the
symmetrised element is expanded into quartic terms with nonnegative coefficients. In the Lean proof
the coefficient checks are the eight identities in the group rings of $\Sym(\nset2)$, $\Sym(\nset3)$,
$\Sym(\nset4)$ and $\Sym(\nset5)$ stated in step~(c) below.

For a set $\beta$, the group ring $\Z[\Sym(\beta)]$ consists of the finite sums $\sum_ga_gg$ with
$a_g\in\Z$, with the product extending that of $\Sym(\beta)$ and the antipode
$\adj{(\sum_ga_gg)}=\sum_ga_gg^{-1}$; a homomorphism of monoids $\rho$ as above acts by
$\rho(\sum_ga_gg)=\sum_ga_g\rho(g)$, so that $\rho(YZ)=\rho(Y)\circ\rho(Z)$. If $\rho$ is orthogonal,
then $\ipR{\rho(g)f}{f'}=\ipR f{\rho(g^{-1})f'}$, hence $\ipR{\rho(Z)f}{f'}=\ipR f{\rho(\adj Z)f'}$. In
the Lean proof an element of the group ring is a list of pairs $(a,g)$, and two lists are compared through
the coefficients of their normal forms, obtained by collecting equal permutations.

(a) Pair elements. For $k,i,j\in\beta$ put
$\Apair kij=\tau_{ik}+\tau_{jk}-\tau_{ij}+\ind{i=j}\cdot1\in\Z[\Sym(\beta)]$,
$\wpair ij=1+\ind{i=j}$ and $A_\rho(k;i,j)=\rho(\Apair kij)$. Since
$\ipR\psi{\rho(\tau_{ab})\psi}=\ipR\psi\psi-\swr\rho_{ab}(\psi)$,
\[
\ipR\psi{A_\rho(k;i,j)\psi}=\wpair ij\,\ipR\psi\psi-\swr\rho_{ik}(\psi)-\swr\rho_{jk}(\psi)
+\swr\rho_{ij}(\psi).
\]
Transpositions are involutions, so $\adj{\Apair kij}=\Apair kij$, and $A_\rho(k;i,j)$ is symmetric when
$\rho$ is orthogonal.

(b) Expansion. Let $W=\sum_{i,j}x_ix_j\,A_\rho(k;i,j)$, $I=\sum_{i,j}x_ix_j\,\wpair ij$ and
$C=\sum_ix_i$. Summing (a), and factoring $\sum_{i,j}x_ix_j\swr\rho_{ik}=C\sum_jx_j\swr\rho_{jk}$,
\[
\ipR\psi{W\psi}=I\,\ipR\psi\psi-2C\sum_jx_j\swr\rho_{jk}(\psi)+\sum_{i,j}x_ix_j\swr\rho_{ij}(\psi).
\]
Expanding both arguments of $\ipR{W\psi}{W\psi}$ gives
$D:=I^2\ipR\psi\psi-\ipR{W\psi}{W\psi}=\sum_{t\in\nset n^{\nset4}}\bigl(\prod_{a\in\nset4}x_{t_a}\bigr)Q(t)$,
where $t_a=t(a)$ and the \emph{quartic term} is
\[
Q(t)=\wpair{t_0}{t_1}\,\wpair{t_2}{t_3}\,\ipR\psi\psi
-\ipR{A_\rho(k;t_0,t_1)\psi}{A_\rho(k;t_2,t_3)\psi}.
\]
Reindexing along $t\mapsto t\circ\sigma$ for $\sigma\in\Sym(\nset4)$ leaves the product unchanged,
so $24\,D=\sum_t\bigl(\prod_ax_{t_a}\bigr)\sum_{\sigma\in\Sym(\nset4)}Q(t\circ\sigma)$. The product
vanishes if $t_a=k$ for some $a$, as $x_k=0$, and is nonnegative otherwise. It remains to show
$\sum_\sigma Q(t\circ\sigma)\ge0$ for every $t$ with $t_a\ne k$ for all $a$.

(c) The eight identities. For $k\in\beta$ and $t\colon\nset4\to\beta$ let
\[
Z(k;t)=\sum_{\sigma\in\Sym(\nset4)}\Bigl(\wpair{t_{\sigma0}}{t_{\sigma1}}\,\wpair{t_{\sigma2}}{t_{\sigma3}}\cdot1
-\Apair k{t_{\sigma0}}{t_{\sigma1}}\,\Apair k{t_{\sigma2}}{t_{\sigma3}}\Bigr)\in\Z[\Sym(\beta)],
\]
with $t_{\sigma a}=t(\sigma(a))$, the sum running over the $24$ products
$\tau_{0a}\tau_{1b}\tau_{2c}$ with $a\in\nset4$, $1\le b\le3$, $2\le c\le3$, which are distinct and
are therefore all of $\Sym(\nset4)$. By (a) and the symmetry of $A_\rho(k;i,j)$,
$\ipR\psi{\rho(Z(k;t))\psi}=\sum_\sigma Q(t\circ\sigma)$ for orthogonal $\rho$. For each of the
eight pairs
\[
(m,q)\in\{(1,0000),\ (2,0001),\ (2,0011),\ (2,0111),\ (3,0012),\ (3,0112),\ (3,0122),\ (4,0123)\},
\]
where $q_0q_1q_2q_3$ is the map $q\colon\nset4\to\nset{m+1}$ with $q(a)=q_a$, the element
$Z=Z(m;q)$ of $\Z[\Sym(\nset{m+1})]$, with $k=m$ the last point, satisfies $\adj Z=Z$ and $Z^2=96Z$.
Each identity is a finite computation with integer coefficients in a group of order at most $120$.
For an orthogonal $\rho'$ from $\Sym(\nset{m+1})$ the map $T=\rho'(Z)$ is then symmetric with
$T\circ T=96T$, so $96\,\ipR f{Tf}=\ipR f{T(Tf)}=\ipR{Tf}{Tf}\ge0$ for every $f$.

(d) Reduction to the eight patterns. Let $t\colon\nset4\to\nset n$ with $t_a\ne k$ for every $a$.
Let $\sigma_0\in\Sym(\nset4)$ sort $t$, so that $s=t\circ\sigma_0$ satisfies
$s_0\le s_1\le s_2\le s_3$; reindexing along $\sigma\mapsto\sigma_0\sigma$ gives
$\sum_\sigma Q(t\circ\sigma)=\sum_\sigma Q(s\circ\sigma)$. Let $q\colon\nset4\to\N$ be the pattern of
$s$, $q_0=0$ and $q_{a+1}=q_a+\ind{s_a<s_{a+1}}$, and $m=q_3+1$; then $(m,q)$ is one of the eight
pairs of (c). Let $f\colon\nset{m+1}\to\nset n$ list the distinct values of $s$ in increasing order
followed by $k$. Then $f$ is injective, $f(m)=k$ and $f\circ q=s$. The extension by the identity
$\varphi_f\colon\Sym(\nset{m+1})\to\Sym(\nset n)$, $\varphi_f(g)(f(y))=f(g(y))$ and
$\varphi_f(g)(z)=z$ for $z$ outside the image of $f$, is a group homomorphism with
$\varphi_f(\tau_{ab})=\tau_{f(a)f(b)}$; as $f$ is injective, $f(i)=f(j)$ if and only if $i=j$, so
$\varphi_f$ maps $\Apair mij$ to $\Apair k{f(i)}{f(j)}$ and $\wpair{f(i)}{f(j)}=\wpair ij$. Hence the
quartic terms of $\rho$ at $k$ and of the orthogonal homomorphism $\rho'=\rho\circ\varphi_f$ at $m$
satisfy $Q_{\rho,k}(f\circ q\circ\sigma)=Q_{\rho',m}(q\circ\sigma)$, and by (c)
\[
\sum_\sigma Q_{\rho,k}(s\circ\sigma)=\ipR\psi{\rho'(Z(m;q))\psi}\ge0 .
\]
Therefore $D\ge0$, that is, $\ipR{W\psi}{W\psi}\le I^2\ipR\psi\psi$.

(e) Conclusion. If $C=0$, then $x_i=0$ for every $i$, since all $x_i$ are nonnegative, and both
sides of the claim vanish. Otherwise $C>0$, and since $\wpair ij\ge1$ and $x_ix_j\ge0$,
$I\ge\sum_{i,j}x_ix_j=C^2>0$. By (d),
\[
0\le\ipR{I\psi-W\psi}{I\psi-W\psi}=I^2\ipR\psi\psi-2I\ipR\psi{W\psi}+\ipR{W\psi}{W\psi}
\le2I^2\ipR\psi\psi-2I\ipR\psi{W\psi},
\]
so $\ipR\psi{W\psi}\le I\ipR\psi\psi$. Inserting the identity of (b) gives
$\sum_{i,j}x_ix_j\swr\rho_{ij}(\psi)\le2C\sum_jx_j\swr\rho_{jk}(\psi)$.
\end{proof}

For a unitary representation the inequality takes the form of an inequality between operators.

\begin{corollary}\label{cor:octopus-loewner}
Let $n\in\N$, let $\iota$ be a finite set, and let $\rho\colon\Sym(\nset n)\to U(\iota)$ be a group
homomorphism. Let $k\in\nset n$ and $x\colon\nset n\to\R$ with $x_i\ge0$ for every $i$ and
$x_k=0$, and let $X\in\R^{\nset n\times\nset n}$ be the matrix with $X_{ij}=x_ix_j$. Then
\[
\Hint\rho X\preceq\Bigl(\sum_{i\in\nset n}x_i\Bigr)\sum_{j\in\nset n}x_j\bigl(\Id-\rho(\tau_{jk})\bigr).
\]
\end{corollary}
% Lean: cor_octopus, productWeight, starWeight, interchangeOperator_starWeight, isSymm_starWeight (P0039/Comparison.lean), octopus_inequality (B0118/Octopus/OctopusInequality.lean), tensorPowerRepresentation, isOrthogonal_tensorPowerRepresentation, swapEnergyRep_tensorPowerRepresentation (B0118/Comparison/InterchangeComparison.lean), smul_interchangeOperator_sub, posSemidef_interchangeOperator (B0118/Representation/RegularRepresentation.lean), interchangeEnergy_smul_sub, sum_sum_eq_two_mul_interchangeEnergy (B0118/Comparison/Averaging.lean)

\begin{proof}
Let $s\in\R^{\nset n\times\nset n}$ be the symmetric matrix with
$s_{ij}=\ind{i=k}\,x_j+\ind{j=k}\,x_i$, and write $M_{ij}=\Id-\rho(\tau_{ij})$, so that
$M_{ij}=M_{ji}$ and $M_{kk}=0$. In $\Hint\rho s=\sum_{i<j}s_{ij}M_{ij}$ only the pairs containing
$k$ contribute, and $\Hint\rho s=\sum_jx_jM_{jk}$. With $C=\sum_ix_i$, the linear identity of
\cref{sec:rep} gives $C\sum_jx_jM_{jk}-\Hint\rho X=\Hint\rho{Cs-X}$. By \cref{prop:tensor-to-rep}
it suffices to show $\Ie n{Cs-X}\psi\ge0$ for every state $\psi\colon\nset n^{\nset n}\to\C$, and
$\Ie n{Cs-X}\psi=C\Ie ns\psi-\Ie nX\psi$ by \cref{lem:hamiltonian}(v).

By \cref{prop:kron}(a) with $p=n$, the map $g\mapsto\Pg g$ is an orthogonal homomorphism of
monoids from $\Sym(\nset n)$ to the $\R$-linear maps of $\C^{\nset n^{\nset n}}$ whose swap
energies are the $\swe_{ij}(\psi)$. By \cref{thm:octopus} for it,
$\sum_{i,j}x_ix_j\swe_{ij}(\psi)\le2C\sum_jx_j\swe_{jk}(\psi)$. Since $X$ and $s$ are symmetric,
\cref{lem:hamiltonian}(vi) gives $\sum_{i,j}x_ix_j\swe_{ij}(\psi)=2\Ie nX\psi$ and
$2\Ie ns\psi=\sum_{i,j}s_{ij}\swe_{ij}(\psi)=\sum_jx_j\swe_{kj}(\psi)+\sum_ix_i\swe_{ik}(\psi)
=2\sum_jx_j\swe_{jk}(\psi)$, as $\swe_{kj}=\swe_{jk}$ (\cref{sec:swap}). Together,
$\Ie nX\psi\le C\sum_jx_j\swe_{jk}(\psi)=C\Ie ns\psi$.
\end{proof}

In the tensor power the corollary gives a triangle inequality for square roots of swap energies,
which improves the first inequality of \cref{lem:quasi-triangle} when $x\ne z$.

\begin{corollary}\label{cor:sqrt-triangle}
Let $n,p\in\N$, $\psi\colon\nset p^{\nset n}\to\C$ and $x,y,z\in\nset n$ with $x\ne z$ and $y\ne z$.
Then:
\begin{enumerate}[label=(\roman*)]
\item $\frac{ab}{a+b}\,\swe_{xy}(\psi)\le a\,\swe_{xz}(\psi)+b\,\swe_{yz}(\psi)$ for all $a,b\in\R$
with $a>0$ and $b>0$;
\item $\sqrt{\swe_{xy}(\psi)}\le\sqrt{\swe_{xz}(\psi)}+\sqrt{\swe_{yz}(\psi)}$;
\item $\sqrt{\swe_{xy}(\psi)}\le2\sqrt{\swe_{xz}(\psi)}
+\bigl\lvert\sqrt{\swe_{xz}(\psi)}-\sqrt{\swe_{yz}(\psi)}\bigr\rvert$.
\end{enumerate}
\end{corollary}
% Lean: cor_sqrt_triangle, octopus_swapEnergy, pairVector, sum_pairVector, sum_pairVector_mul, le_of_forall_le_one_add_mul, cor_octopus, tensorRepresentation, interchangeOperator_tensorRepresentation (P0039/Comparison.lean), quadraticForm_one_sub_swapOperator (B0118/Sparsification/Hamiltonian.lean), swapEnergy_self (B0118/SwapEnergy/Basic.lean), swapEnergy_nonneg (B0118/SwapEnergy/TriangleInequality.lean)

\begin{proof}
Write $\swe_{ij}=\swe_{ij}(\psi)$; these are nonnegative. (i) If $x=y$, then $\swe_{xy}=0$. Otherwise
apply \cref{cor:octopus-loewner} with $k=z$, the vector $a\mathbf 1_x+b\mathbf 1_y$ and the
permutation matrices $T$ of the proof of \cref{cor:cut-comparison}(a): only the pair $\{x,y\}$
contributes to $\Hint TX$, so $ab(\Id-\Pij{xy})\preceq(a+b)\bigl(a(\Id-\Pij{xz})+b(\Id-\Pij{yz})\bigr)$,
and the quadratic forms at $\psi$ (\cref{lem:hamiltonian}(ii)) give (i) after division by $a+b$.

(ii) If $\swe_{xz}$ and $\swe_{yz}$ are positive, take $a=\sqrt{\swe_{yz}}$ and
$b=\sqrt{\swe_{xz}}$ in (i): then $\frac{ab}{a+b}\swe_{xy}\le ab(a+b)$, so
$\swe_{xy}\le(a+b)^2$. If $\swe_{yz}=0$, then (i) with $a=1$ gives
$\swe_{xy}\le(1+1/b)\swe_{xz}$ for every $b>0$, hence $\swe_{xy}\le\swe_{xz}$; the case
$\swe_{xz}=0$ is symmetric.

(iii) follows from (ii), since $\sqrt{\swe_{yz}}\le\sqrt{\swe_{xz}}
+\bigl\lvert\sqrt{\swe_{xz}}-\sqrt{\swe_{yz}}\bigr\rvert$.
\end{proof}

\section{Network reduction}\label{sec:reduction}

This section compares Dirichlet energies of weights with their Laplacians, introduces the
elimination of vertices from a weight (the star--mesh transformation, or Kron reduction), and
proves that eliminating a vertex does not increase the weighted sum of swap energies of any state
(\cref{prop:kron}). In \cref{sec:comparison} these facts let us compare, on a fixed set
$S\subseteq\nset n$ of auxiliary vertices, the restriction of $v$ off $S$ with the elimination of
$S$ from $w$ (\cref{lem:restriction}), and then return from the eliminated weight to $w$ itself.

\subsection{Laplacians and Dirichlet energies}\label{sec:reduction-laplacian}

We use the following standard identities. Let $n\in\N$. For a symmetric
$w\in\R^{\nset n\times\nset n}$ and every $f\colon\nset n\to\R$, $f\T\lap wf=\dir w(f)$: since
$(\lap w)_{ii}=\dg wi-w_{ii}$ and $(\lap w)_{ij}=-w_{ij}$ for $i\ne j$,
$f\T\lap wf=\sum_{i,j}w_{ij}f_i^2-\sum_{i,j}f_iw_{ij}f_j$, and expanding
$\sum_{i,j}w_{ij}(f_i-f_j)^2$ and using $w_{ji}=w_{ij}$ gives twice this. For a symmetric $b$ the
Laplacian $\lap b$ is symmetric, being the difference of a diagonal matrix and $b$. Consequently,
for symmetric $v,w,b\in\R^{\nset n\times\nset n}$: if $\lap w-\lap v\succeq0$, then
$\dir v(g)\le\dir w(g)$ for every $g\colon\nset n\to\R$; conversely, if $\dir v(g)\le\dir w(g)$ for
every $g$, then $\lap w-\lap v\succeq0$; and if $\dir b(g)\ge0$ for every $g$, then $\lap b\succeq0$.
Finally, if $v$ and $w$ are weights with $\lap w-\lap v\succeq0$, then $\dg vx\le\dg wx$ for every
$x\in\nset n$, because the diagonal entry $(\lap w-\lap v)_{xx}=\dg wx-\dg vx$ of a positive
semidefinite matrix is nonnegative (weights have zero diagonal).
% Lean: dotProduct_laplacian_mulVec (B0118/Laplacian/Reduction.lean), dirichletEnergy_le_of_posSemidef, degree_le_of_posSemidef (B0118/Laplacian/VectorComparison.lean), laplacian_isSymm, posSemidef_laplacian_sub, posSemidef_laplacian (B0118/Sparsification/PartialColouringBound.lean)

\subsection{Elimination of vertices}\label{sec:reduction-elimination}

For $f\colon\nset n\to\R$, $k\in\nset n$ and $t\in\R$ we write $f[k\mapsto t]$ for the function
that equals $t$ at $k$ and $f(i)$ at every $i\ne k$. For finite sets $a,b$ and
$M\in\C^{a\times b}$, the \emph{squared Frobenius norm} of $M$ is the real number
$\frob M=\sum_{x\in a}\sum_{y\in b}\abs{M_{xy}}^2$, and $\frobn M$ is its nonnegative square root.

\begin{lemma}\label{lem:restriction}
Let $n\in\N$. In (a)--(f), let $w\in\R^{\nset n\times\nset n}$ and $k\in\nset n$.
\begin{enumerate}[label=(\alph*)]
\item If $w$ is a weight, then $\elim wk$ is a weight.
\item If $w$ is symmetric, then for every $f\colon\nset n\to\R$
\[
\sum_{i,j\in\nset n}w_{ik}w_{kj}(f_i-f_j)^2
=2\,\dg wk\sum_{j\in\nset n}w_{kj}f_j^2-2\Bigl(\sum_{j\in\nset n}w_{kj}f_j\Bigr)^2 .
\]
\item If $w$ is a weight, then for every $f\colon\nset n\to\R$
\[
\dir{\elim wk}(f)=\dir w\bigl(f[k\mapsto\mu]\bigr),\qquad
\mu=\Bigl(\sum_{j\in\nset n}w_{kj}f_j\Bigr)\Big/\dg wk ,
\]
and $\dir{\elim wk}(f)\le\dir w(f[k\mapsto t])$ for every $t\in\R$.
\item If $w$ is a weight, then $\elim wl$ is a weight for every finite list $l$ of elements of
$\nset n$.
\item If $w$ is a weight, then for every finite list $l$ of elements of $\nset n$ and every
$f\colon\nset n\to\R$ there is $g\colon\nset n\to\R$ with $g_i=f_i$ for every $i$ that does not
occur in $l$ and $\dir{\elim wl}(f)=\dir w(g)$; moreover $\dir{\elim wl}(f)\le\dir w(g)$ for
every $g\colon\nset n\to\R$ with $g_i=f_i$ for every $i$ that does not occur in $l$.
\item Let $i\in\nset n$. If $w_{ij}=0$ for every $j$, then $(\elim wk)_{ij}=0$ for every $j$, and
$(\elim wl)_{ij}=0$ for every finite list $l$ and every $j$. If $i$ occurs in a finite list $l$,
then $(\elim wl)_{ij}=0$ for every $j$. If $w$ is a weight, $l$ is a finite list and $i$ or $j$
occurs in $l$, then $(\elim wl)_{ij}=0$.
\item Let $v$ and $w$ be weights on $\nset n$ with $\dir v(g)\le\dir w(g)$ for every
$g\colon\nset n\to\R$, and let $l$ be a finite list of elements of $\nset n$. Then
$\dir{\rstl vl}(f)\le\dir{\elim wl}(f)$ for every $f\colon\nset n\to\R$.
\item Let $u\in\R^{\nset n\times\nset n}$, let $E$ and $\kappa$ be finite sets and
$F\colon\nset n\to\C^{E\times\kappa}$, $i\mapsto F_i$. Then
\[
\sum_{i,j\in\nset n}u_{ij}\frob{F_i-F_j}
=2\sum_{e\in E}\sum_{f\in\kappa}\Bigl(\dir u\bigl(i\mapsto\Re (F_i)_{ef}\bigr)
+\dir u\bigl(i\mapsto\Im (F_i)_{ef}\bigr)\Bigr).
\]
\item Let $v$ and $w$ be weights on $\nset n$ with $\lap w-\lap v\succeq0$, let $l$ be a finite list
of elements of $\nset n$, let $E$ and $\kappa$ be finite sets and
$F\colon\nset n\to\C^{E\times\kappa}$. Then
\[
\sum_{i,j\in\nset n}(\rstl vl)_{ij}\frob{F_i-F_j}\le\sum_{i,j\in\nset n}(\elim wl)_{ij}\frob{F_i-F_j}.
\]
\item Let $v$ and $w$ be weights on $\nset n$ with $\lap w-\lap v\succeq0$ and let $l$ be a finite
list of elements of $\nset n$. Then $\lap{\elim wl}-\lap{\elim vl}\succeq0$.
\end{enumerate}
\end{lemma}
% Lean: isWeight_vertexElimination, sum_mul_mul_sub_sq, dirichletEnergy_vertexElimination, isWeight_eliminateList, exists_extension_eliminateList, dirichletEnergy_restrictWeight_le_eliminateList (B0118/Laplacian/Reduction.lean), cor_vertexElimination_le, dirichletEnergy_update, cor_eliminateList_min, dirichletEnergy_eliminateList_le, cor_eliminateList_mono (P0039/Comparison.lean), vertexElimination_row_zero, eliminateList_row_zero, eliminateList_row_eq_zero_of_mem, eliminateList_eq_zero_of_mem (B0118/Laplacian/KronReduction.lean), frobeniusSq (B0118/Matrix/OperatorLipschitz.lean), sum_mul_frobeniusSq_eq, sum_restrictWeight_frobeniusSq_le (B0118/Laplacian/VectorComparison.lean)

\begin{proof}
(a) Write $d=\dg wk\ge0$. By definition the entries of $\elim wk$ with $i=k$, $j=k$ or $i=j$ are
zero; in particular the diagonal is zero, and these entries are symmetric and nonnegative. For the
other entries, $(\elim wk)_{ji}=w_{ji}+w_{jk}w_{ki}/d=(\elim wk)_{ij}$ by the symmetry of
$w$, and this entry is nonnegative since $w_{ij},w_{ik},w_{kj},d\ge0$.

(b) Using $w_{ik}=w_{ki}$ and $(f_i-f_j)^2=f_i^2+f_j^2-2f_if_j$, each of the three resulting double
sums is a product of two single sums, which gives the right-hand side.

(c) Put $d=\dg wk$, $S=\sum_jw_{kj}f_j$, $Q=\sum_jw_{kj}f_j^2$, and for $t\in\R$ let
$g=f[k\mapsto t]$. Distinguishing whether $i$ and $j$ equal $k$, and using $w_{kk}=0$,
\[
w_{ij}(g_i-g_j)^2=\ind{i\ne k\text{ and }j\ne k}\,w_{ij}(f_i-f_j)^2+\ind{i=k}\,w_{kj}(t-f_j)^2
+\ind{j=k}\,w_{ik}(f_i-t)^2,
\]
and by the definition of $\elim wk$,
$(\elim wk)_{ij}(f_i-f_j)^2=\ind{i\ne k\text{ and }j\ne k}\,w_{ij}(f_i-f_j)^2+w_{ik}w_{kj}(f_i-f_j)^2/d$.
Let $A=\sum_{i,j}\ind{i\ne k\text{ and }j\ne k}w_{ij}(f_i-f_j)^2$. Summing, and using (b) for the
second identity,
\[
2\dir w(g)=A+2(dt^2-2tS+Q),\qquad 2\dir{\elim wk}(f)=A+(2dQ-2S^2)/d .
\]
If $d=0$, then $w_{ka}=0$ for every $a$, because the $w_{ka}$ are nonnegative with sum $0$; so
$S=Q=0$ and $t=\mu=0$. Thus both displayed doubled energies equal $A$, and both energies equal
$A/2$. If $d>0$, then $2(dt^2-2tS+Q)-(2dQ-2S^2)/d=2(dt-S)^2/d\ge0$, with equality for
$t=\mu=S/d$.

(d) By induction on $l$, since $\elim w{(k,l')}=\elim{(\elim wk)}{l'}$ and (a).

(e) By induction on $l$, for all weights $w$ at once. For the empty list take $g=f$. For a list
$(k,l')$, the induction hypothesis for the weight $\elim wk$ gives $g'$ with $g'_i=f_i$ for $i$
not in $l'$ and $\dir{\elim w{(k,l')}}(f)=\dir{\elim wk}(g')$. By (c),
$g=g'[k\mapsto\mu']$ with $\mu'=(\sum_jw_{kj}g'_j)/\dg wk$ satisfies
$\dir{\elim wk}(g')=\dir w(g)$, and $g_i=f_i$ for every $i$ not in $(k,l')$. For the lower
bound let $g$ agree with $f$ off $(k,l')$ and put $h=g[k\mapsto f_k]$, which agrees with $f$ off
$l'$; the induction hypothesis for $\elim wk$ and (c) with $t=g_k$ give
$\dir{\elim w{(k,l')}}(f)\le\dir{\elim wk}(h)\le\dir w(g)$.

(f) If row $i$ of $w$ is zero, then every entry of row $i$ of $\elim wk$ is $0$ or
$w_{ij}+w_{ik}w_{kj}/\dg wk=0$; by induction on $l$, row $i$ of $\elim wl$ is zero. If $i$ occurs
in $l=(k,l')$, either $i=k$, and row $k$ of $\elim wk$ is zero by definition, so the first
statement applies to $\elim{(\elim wk)}{l'}$; or $i$ occurs in $l'$, and the induction hypothesis
applies to $\elim wk$. If $w$ is a weight and $j$ occurs in $l$, then
$(\elim wl)_{ij}=(\elim wl)_{ji}=0$ by the symmetry of the weight $\elim wl$ from (d).

(g) Take $g$ from (e). The entry $(\rstl vl)_{ij}$ vanishes unless neither $i$ nor $j$ occurs in
$l$, and then $g_i=f_i$, $g_j=f_j$; since moreover $0\le(\rstl vl)_{ij}\le v_{ij}$,
\[
\dir{\rstl vl}(f)=\dir{\rstl vl}(g)\le\dir v(g)\le\dir w(g)=\dir{\elim wl}(f).
\]

(h) For complex numbers, $\abs{a-b}^2=(\Re a-\Re b)^2+(\Im a-\Im b)^2$. Applying this to every
entry of $F_i-F_j$ and exchanging the order of the finite sums, the left-hand side becomes, for
each $(e,f)$, the double sum $\sum_{i,j}u_{ij}\bigl((\Re(F_i)_{ef}-\Re(F_j)_{ef})^2
+(\Im(F_i)_{ef}-\Im(F_j)_{ef})^2\bigr)$, which is twice the bracket on the right by the definition
of $\dir u$.

(i) By \cref{sec:reduction-laplacian}, $\dir v\le\dir w$ pointwise. Apply (h) to both sides with
$u=\rstl vl$ and $u=\elim wl$, and compare the terms for each $(e,f)$ by (g), applied to the real
functions $i\mapsto\Re(F_i)_{ef}$ and $i\mapsto\Im(F_i)_{ef}$.

(j) Let $f\colon\nset n\to\R$ and take $g$ from (e) for $w$. By \cref{sec:reduction-laplacian} and
the lower bound of (e) for $v$,
$\dir{\elim vl}(f)\le\dir v(g)\le\dir w(g)=\dir{\elim wl}(f)$. Both eliminated weights are
symmetric by (d), so \cref{sec:reduction-laplacian} turns this into the Loewner order.
\end{proof}

\subsection{Kron reduction and swap energies}\label{sec:reduction-kron}

The reduction of a network by eliminating a vertex is that of
\cite[Section~2.1]{CaputoLiggettRichthammer2010}, and its energy identity is
\cite[Lemma~2.2]{CaputoLiggettRichthammer2010}; Chen showed that the
interchange energy does not increase under it \cite[(3.5), p.~7]{Chen2017}. For $n,p\in\N$ and
$g\in\Sym(\nset n)$ let $\Pg g$ be the $\R$-linear map of $\C^{\nset p^{\nset n}}$ given by
$(\Pg g\psi)(c)=\psi(c\circ g)$.

\begin{proposition}\label{prop:kron}
\begin{enumerate}[label=(\alph*)]
\item For all $n,p\in\N$, the map $g\mapsto\Pg g$ is a homomorphism of monoids from $\Sym(\nset n)$
to the $\R$-linear maps of $\C^{\nset p^{\nset n}}$; it is orthogonal; and
$\swr{P}_{ij}(\psi)=\swe_{ij}(\psi)$ for every state $\psi\colon\nset p^{\nset n}\to\C$ and all
$i,j\in\nset n$, where $\swr P_{ij}$ is the swap energy in the representation $g\mapsto\Pg g$
(\cref{sec:octopus}).
\item Let $p\in\N$. For every $n\in\N$, every state $\psi\colon\nset p^{\nset n}\to\C$, every
weight $w$ on $\nset n$ and every $k\in\nset n$,
\[
\sum_{i,j\in\nset n}(\elim wk)_{ij}\,\swe_{ij}(\psi)\le\sum_{i,j\in\nset n}w_{ij}\,\swe_{ij}(\psi).
\]
\item Let $p,n\in\N$, let $\psi\colon\nset p^{\nset n}\to\C$ be a state and $l$ a finite list of
elements of $\nset n$. For every weight $w$ on $\nset n$,
\[
\sum_{i,j\in\nset n}(\elim wl)_{ij}\,\swe_{ij}(\psi)\le\sum_{i,j\in\nset n}w_{ij}\,\swe_{ij}(\psi).
\]
\item Let $n\in\N$, let $w$ be a weight on $\nset n$, let $l$ be a finite list of elements of
$\nset n$, let $\iota$ be a finite set and $\rho\colon\Sym(\nset n)\to U(\iota)$ a group
homomorphism. Then $\Hint\rho{\elim wl}\preceq\Hint\rho w$.
\end{enumerate}
\end{proposition}
% Lean: tensorPowerRepresentation, isOrthogonal_tensorPowerRepresentation, swapEnergyRep_tensorPowerRepresentation, kronReductionInequality (B0118/Comparison/InterchangeComparison.lean), KronReductionInequality, sum_eliminateList_le (B0118/Laplacian/KronReduction.lean), cor_kron_reduction (P0039/Comparison.lean), smul_interchangeOperator_sub, posSemidef_interchangeOperator (B0118/Representation/RegularRepresentation.lean), interchangeEnergy_smul_sub, sum_sum_eq_two_mul_interchangeEnergy (B0118/Comparison/Averaging.lean), isWeight_eliminateList (B0118/Laplacian/Reduction.lean)

\begin{proof}
(a) $\Pg1$ is the identity, and
$(\Pg g(\Pg h\psi))(c)=\psi(c\circ g\circ h)=(\Pg{gh}\psi)(c)$. Orthogonality holds because
$c\mapsto c\circ g$ is a bijection of $\nset p^{\nset n}$ (\cref{sec:swap}). The identity of swap
energies holds by definition:
$\ipR\psi{\psi-\Pg{\tau_{ij}}\psi}=\Re\sum_c\cj{\psi(c)}(\psi(c)-\psi(c\circ\tau_{ij}))$.

(b) Write $\swe_{ij}=\swe_{ij}(\psi)$ and $d=\dg wk$. Checking the cases $i=j=k$, $i=k\ne j$,
$j=k\ne i$, $i=j\ne k$ and $i,j,k$ distinct, with $w_{kk}=w_{ii}=0$, $\swe_{ii}=0$,
$\swe_{kj}=\swe_{jk}$ (\cref{sec:swap}) and $(\elim wk)_{ij}=w_{ij}+w_{ik}w_{kj}/d$ in the last
case, one finds for all $i,j$
\[
w_{ij}\swe_{ij}-(\elim wk)_{ij}\swe_{ij}=\ind{i=k}\,w_{kj}\swe_{jk}+\ind{j=k}\,w_{ki}\swe_{ik}
-\frac{w_{ki}w_{kj}\swe_{ij}}d ,
\]
and summing over $i,j$,
\[
\sum_{i,j}w_{ij}\swe_{ij}-\sum_{i,j}(\elim wk)_{ij}\swe_{ij}
=2\sum_jw_{kj}\swe_{jk}-\frac1d\sum_{i,j}w_{ki}w_{kj}\swe_{ij} .
\]
Here $D=\sum_jw_{kj}\swe_{jk}\ge0$, since $w_{kj}\ge0$ and $\swe_{jk}\ge0$ (\cref{sec:swap}). If
$d=0$ the quotient is $0$. If $d>0$, apply \cref{thm:octopus} to the orthogonal representation of
(a), the vertex $k$ and the vector $x_j=w_{kj}$, which is nonnegative with $x_k=0$ and
$\sum_ix_i=d$; by (a) its swap energies are the $\swe_{ij}$, so
$\sum_{i,j}w_{ki}w_{kj}\swe_{ij}\le2d\sum_jw_{kj}\swe_{jk}$, and the quotient is at most $2D$.

(c) By induction on $l$, for all weights $w$ at once: for $l=(k,l')$,
$\elim wl=\elim{(\elim wk)}{l'}$ with $\elim wk$ a weight (\cref{lem:restriction}(a)), and the
induction hypothesis and (b) give
$\sum(\elim wl)_{ij}\swe_{ij}\le\sum(\elim wk)_{ij}\swe_{ij}\le\sum w_{ij}\swe_{ij}$.

(d) Termwise from the definition, $\Hint\rho w-\Hint\rho{\elim wl}=\Hint\rho{1\cdot w-\elim wl}$, and
by \cref{prop:tensor-to-rep} this matrix is positive semidefinite as soon as
$\Ie n{1\cdot w-\elim wl}\psi\ge0$ for every state $\psi\colon\nset n^{\nset n}\to\C$. By
\cref{lem:hamiltonian}(v), (vi), and since $\elim wl$ is a weight (\cref{lem:restriction}(d)),
$2\Ie n{1\cdot w-\elim wl}\psi=\Qe w\psi-\Qe{\elim wl}\psi$, which is nonnegative by (c) with
$p=n$.
\end{proof}

\section{Two inequalities for matrices}\label{sec:matrix}

We recall the Hilbert--Schmidt inequality $\nrm{\abs X-\abs Y}_2\le\sqrt2\,\nrm{X-Y}_2$ of Araki and
Yamagami \cite{ArakiYamagami1981}, where $\abs X=(X\hc X)^{1/2}$ and $\nrm\cdot_2$ is
the Hilbert--Schmidt norm, and give a short finite-dimensional proof of its rectangular form,
\cref{lem:sqrt-bound}. It rests on the fact that a function with Lipschitz constant $1$ on $\R$
acts on Hermitian matrices with Lipschitz constant $1$ for the Frobenius norm
(\cref{lem:lipschitz}). In \cref{sec:embedding}, \cref{lem:sqrt-bound} is applied to reduced
matrices of a state.

For a finite set $a$, a Hermitian matrix $H\in\C^{a\times a}$ and $f\colon\R\to\R$, $f(H)$ denotes
the continuous functional calculus of $H$ applied to $f$; the spectrum of $H$ is finite, so every
$f$ is continuous on it.

\begin{lemma}\label{lem:lipschitz}
Let $a$ be a finite set, let $H,K\in\C^{a\times a}$ be Hermitian and let $f\colon\R\to\R$ satisfy
$\abs{f(s)-f(t)}\le\abs{s-t}$ for all $s,t\in\R$. Then $\frob{f(H)-f(K)}\le\frob{H-K}$.
\end{lemma}
% Lean: frobeniusSq_cfc_sub_le, re_star_mul_self_eq, frobeniusSq_eq_re_trace, frobeniusSq_nonneg, frobeniusSq_conjTranspose, frobeniusSq_unitary_mul, cfc_eq_unitary_mul, eq_unitary_mul, frobeniusSq_spectral_sub (B0118/Matrix/OperatorLipschitz.lean)

\begin{proof}
Since $\frob M=\Re\tr(M\hc M)$ and the trace is invariant under conjugation, $\frob{U\hc MV}=\frob M$
for unitary $U,V$. Choose spectral decompositions $H=U\diag(\lambda)U\hc$ and
$K=V\diag(\mu)V\hc$ with $U,V$ unitary and $\lambda,\mu\colon a\to\R$; then
$f(H)=U\diag(f(\lambda))U\hc$ and $f(K)=V\diag(f(\mu))V\hc$. For $d,e\colon a\to\R$ the matrix
$U\hc(U\diag(d)U\hc-V\diag(e)V\hc)V=\diag(d)(U\hc V)-(U\hc V)\diag(e)$ has $(i,j)$ entry
$(d_i-e_j)(U\hc V)_{ij}$, so
\[
\frob{f(H)-f(K)}=\sum_{i,j}(f(\lambda_i)-f(\mu_j))^2\abs{(U\hc V)_{ij}}^2,\qquad
\frob{H-K}=\sum_{i,j}(\lambda_i-\mu_j)^2\abs{(U\hc V)_{ij}}^2 .
\]
The two sums compare termwise, since $(f(\lambda_i)-f(\mu_j))^2\le(\lambda_i-\mu_j)^2$.
\end{proof}

\begin{lemma}\label{lem:sqrt-bound}
Let $a,b$ be finite sets. For $X,Y\in\C^{a\times b}$,
$\frob{\sqrt{XX\hc}-\sqrt{YY\hc}}\le2\frob{X-Y}$.
\end{lemma}
% Lean: frobeniusSq_sqrt_sub_le, frobeniusSq_fromBlocks, frobeniusSq_zero, fromBlocks_sub_fromBlocks, posSemidef_fromBlocks_zero, cfc_abs_dilation, frobeniusSq_nonneg, frobeniusSq_conjTranspose (B0118/Matrix/OperatorLipschitz.lean)

\begin{proof}
For $X\in\C^{a\times b}$ let $H_X=\begin{psmallmatrix}0&X\\X\hc&0\end{psmallmatrix}$ be the
Hermitian dilation, indexed by the disjoint union $a\sqcup b$. Then
$H_X^2=\begin{psmallmatrix}XX\hc&0\\0&X\hc X\end{psmallmatrix}$, and both $\abs{H_X}$ (the functional
calculus of $t\mapsto\abs t$) and
$G=\begin{psmallmatrix}\sqrt{XX\hc}&0\\0&\sqrt{X\hc X}\end{psmallmatrix}$ are positive semidefinite
square roots of $H_X^2$; by uniqueness of such square roots, $\abs{H_X}=G$. Since
$\bigl\lvert\abs s-\abs t\bigr\rvert\le\abs{s-t}$, \cref{lem:lipschitz} gives
$\frob{\abs{H_X}-\abs{H_Y}}\le\frob{H_X-H_Y}$. The squared Frobenius norm of a block matrix is the
sum of those of its blocks, so the left-hand side is
$\frob{\sqrt{XX\hc}-\sqrt{YY\hc}}+\frob{\sqrt{X\hc X}-\sqrt{Y\hc Y}}$ and the right-hand side is
$\frob{X-Y}+\frob{(X-Y)\hc}=2\frob{X-Y}$. Dropping the nonnegative second term on the left gives
the claim.
\end{proof}

\section{Square roots of reduced density matrices}\label{sec:embedding}

This section attaches to a state $\psi$, a set $S$ of vertices and a vertex $x\notin S$ the
positive semidefinite matrix $\Fd Sx$ of \cref{def:reduced}, and shows that the squared Frobenius
distances $\frob{\Fd Sx-\Fd Sy}$ are bounded above by a multiple of the swap energy $\swe_{xy}$
(\cref{lem:upper}) and below by a multiple of $(\sqrt{\swe_{xz}}-\sqrt{\swe_{yz}})^2$ for every
$z\in S$ (\cref{lem:lower}). The upper bound lets the Dirichlet-form comparison of \cref{lem:restriction}
be applied to the map $x\mapsto\Fd Sx$ in \cref{sec:comparison}, and the lower bound controls the
defect of the quasi-triangle inequality there.

\begin{definition}\label{def:reduced}
Let $V$ be a finite set, $p\in\N$, $\psi\colon\nset p^V\to\C$ a state, $S\subseteq V$ and $x\in V$.
Let $\mathcal R=\nset p^V\times\nset p$, with elements $e=(e_1,e_2)$.
\begin{enumerate}[label=(\alph*)]
\item For $e\in\mathcal R$ and $c\in\nset p^V$ the \emph{merged configuration}
$\mrg(S,x,e,c)\in\nset p^V$ is
\[
\mrg(S,x,e,c)(z)=
\begin{cases}
e_1(z)&\text{if }z\in S,\\
e_2&\text{if }z\notin S\text{ and }z=x,\\
c(z)&\text{otherwise}.
\end{cases}
\]
\item The \emph{merge multiplicity} is the natural number $\Kmul=\card{\nset p^V}\cdot p$.
\item The \emph{reduced matrix} $\Rd Sx\in\C^{\mathcal R\times\nset p^V}$ of $\psi$ has entries
$(\Rd Sx)_{e,c}=\psi(\mrg(S,x,e,c))$, and the \emph{square root of the reduced density} is the
matrix
\[
\Fd Sx=\sqrt{\Rd Sx\,\Rd Sx\hc}\in\C^{\mathcal R\times\mathcal R}.
\]
\end{enumerate}
The state $\psi$ is fixed whenever $\Rd Sx$ and $\Fd Sx$ are used.
\end{definition}
% Lean: merge, mergeMultiplicity, reducedMatrix, sqrtReducedDensity (B0118/SwapEnergy/PartialTrace.lean)

For $x\notin S$ the entry $(\Rd Sx)_{e,c}$ depends only on the values of $e_1$ on $S$, on $e_2$,
and on the values of $c$ off $S\cup\{x\}$; the remaining coordinates of $e$ and $c$ only repeat
rows and columns. Accordingly, for $x\notin S$ the squared Frobenius norm of the reduced matrix is
\[
\sum_{e\in\mathcal R}\sum_{c\in\nset p^V}\abs{(\Rd Sx)_{e,c}}^2=\Kmul\sum_{d\in\nset p^V}\abs{\psi(d)}^2 .
\]
% Lean: cor_reducedMatrix_frobenius (P0039/SwapEnergy.lean)
Throughout this section, $V$, $p$, $\psi$ and $\mathcal R$ are as in
\cref{def:reduced}.

\begin{lemma}\label{lem:upper}
Let $S\subseteq V$ and $x,y\in V$ with $x\notin S$, $y\notin S$ and $x\ne y$. For a finite set
$E$ and $M\in\C^{E\times\nset p^V}$ let $M^{(xy)}\in\C^{E\times\nset p^V}$, the
\emph{column swap}, have entries $M^{(xy)}_{e,c}=M_{e,c\circ\tau_{xy}}$. Then
\begin{enumerate}[label=(\alph*)]
\item $\frob{\Rd Sx-\Rd Sy^{(xy)}}=2\Kmul\,\swe_{xy}(\psi)$, and
\item $\frob{\Fd Sx-\Fd Sy}\le4\Kmul\,\swe_{xy}(\psi)$.
\end{enumerate}
\end{lemma}
% Lean: columnSwap, frobeniusSq_reducedMatrix_sub, frobeniusSq_sqrtReducedDensity_sub_le, mergeEquiv, sum_merge, merge_comp_swap (B0118/SwapEnergy/PartialTrace.lean)

\begin{proof}
We use two facts on merged configurations. First, for $x\notin S$ the map
$((e_1,e_2),c)\mapsto(\mrg(S,x,e,c),(s,c(x)))$ from $\mathcal R\times\nset p^V$ to
$\nset p^V\times\mathcal R$, where $s$ equals $c$ on $S$ and $e_1$ off $S$, is a bijection: its
inverse sends $(d,(s',b))$ to $((e_1,d(x)),c)$ with $e_1=d$ on $S$, $e_1=s'$ off $S$, and $c=s'$
on $S$, $c(x)=b$, $c=d$ elsewhere, as one checks at each vertex, separating $v\in S$, $v=x$ and the
rest. Reindexing along it, for every commutative additive monoid $M$ and every
$G\colon\nset p^V\to M$,
\[
\sum_{e\in\mathcal R}\sum_{c\in\nset p^V}G\bigl(\mrg(S,x,e,c)\bigr)=\Kmul\cdot\sum_{d\in\nset p^V}G(d),
\]
since $\card{\mathcal R}=\Kmul$. Second, for $x,y\notin S$ with $x\ne y$,
$\mrg(S,x,e,c)\circ\tau_{xy}=\mrg(S,y,e,c\circ\tau_{xy})$: at $x$ both sides are $c(y)$, at $y$
both are $e_2$, on $S$ both are $e_1$, and elsewhere both are $c$.

(a) By the second fact the $(e,c)$ entry of $\Rd Sy^{(xy)}$ is $\psi(\mrg(S,x,e,c)\circ\tau_{xy})$.
So the left-hand side is $\sum_e\sum_cG(\mrg(S,x,e,c))$ with
$G(d)=\abs{\psi(d)-\psi(d\circ\tau_{xy})}^2$, which by the first fact is
$\Kmul\sum_d\abs{\psi(d)-\psi(d\circ\tau_{xy})}^2=2\Kmul\swe_{xy}(\psi)$ (\cref{sec:swap}).

(b) Put $Y=\Rd Sy^{(xy)}$. Reindexing the sum over $c$ along the bijection $c\mapsto c\circ\tau_{xy}$
(\cref{sec:swap}) gives $YY\hc=\Rd Sy\Rd Sy\hc$, hence $\Fd Sy=\sqrt{YY\hc}$, and
\cref{lem:sqrt-bound} with $X=\Rd Sx$ and (a) give
$\frob{\Fd Sx-\Fd Sy}\le2\frob{\Rd Sx-Y}=4\Kmul\swe_{xy}(\psi)$.
\end{proof}

\begin{lemma}\label{lem:lower}
For $z\in V$ and $e=(e_1,e_2)\in\mathcal R$ let $\sigma_z(e)=(e_1[z\mapsto e_2],e_1(z))$, where
$e_1[z\mapsto e_2]$ equals $e_2$ at $z$ and $e_1$ elsewhere. For $M\in\C^{\mathcal R\times\mathcal R}$
the \emph{slot difference} $D_zM\in\C^{\mathcal R\times\mathcal R}$ has entries
$(D_zM)_{e,f}=\bigl(M_{e,f}-M_{\sigma_z(e),f}\bigr)/2$.
\begin{enumerate}[label=(\alph*)]
\item For $S\subseteq V$ and $x\in V$, $\Fd Sx\Fd Sx\hc=\Rd Sx\Rd Sx\hc$.
\item If $S\subseteq V$, $x\notin S$ and $z\in S$, then
$\frob{D_z\Fd Sx}=(\Kmul/2)\,\swe_{zx}(\psi)$.
\item If $S\subseteq V$, $x,y,z\in V$, $x\notin S$, $y\notin S$ and $z\in S$, then
\[
\frac\Kmul2\Bigl(\sqrt{\swe_{xz}(\psi)}-\sqrt{\swe_{yz}(\psi)}\Bigr)^2\le\frob{\Fd Sx-\Fd Sy}.
\]
\end{enumerate}
\end{lemma}
% Lean: sqrtReducedDensity_mul_conjTranspose, frobeniusSq_slotDifference_sqrtReducedDensity, sq_sqrt_swapEnergy_sub_le, sum_norm_row_sub_sq, sum_norm_row_sub_sq_eq, swapSlotEquiv, slotDifference, slotDifference_sub, norm_half_sub_sq_le, frobeniusSq_slotDifference_le, flatten, norm_flatten, sqrt_frobeniusSq_sub_sq_le, swapSlot, swapSlot_swapSlot, merge_swapSlot, mergeEquiv, sum_merge (B0118/SwapEnergy/PartialTrace.lean)

\begin{proof}
(a) $\Fd Sx$ is the positive semidefinite square root of $\Rd Sx\Rd Sx\hc$, in particular
Hermitian, so $\Fd Sx\Fd Sx\hc=\Fd Sx^2=\Rd Sx\Rd Sx\hc$.

(b) For a matrix $M$ with rows indexed by $\mathcal R$ and rows $e,e'$,
$\sum_f\abs{M_{ef}-M_{e'f}}^2=\Re\bigl((MM\hc)_{ee}-(MM\hc)_{ee'}-(MM\hc)_{e'e}+(MM\hc)_{e'e'}\bigr)$,
which depends on $M$ only through $MM\hc$. By (a) we may therefore replace $\Fd Sx$ by $\Rd Sx$:
\[
\sum_f\abs{(\Fd Sx)_{e,f}-(\Fd Sx)_{\sigma_z(e),f}}^2
=\sum_c\abs{\psi(\mrg(S,x,e,c))-\psi(\mrg(S,x,\sigma_z(e),c))}^2 .
\]
For $x\notin S$ and $z\in S$, $\mrg(S,x,\sigma_z(e),c)=\mrg(S,x,e,c)\circ\tau_{zx}$, as one checks
at $z$ (both sides $e_2$), at $x$ (both $e_1(z)$), on $S\setminus\{z\}$ (both $e_1$) and elsewhere
(both $c$). Summing over $e$ and applying the counting identity of the proof of \cref{lem:upper}
with $G(d)=\abs{\psi(d)-\psi(d\circ\tau_{zx})}^2$, the factor $1/4$ of $D_z$ gives
$\frob{D_z\Fd Sx}=\frac14\Kmul\cdot2\swe_{zx}(\psi)$ (\cref{sec:swap}).

(c) The map $\sigma_z$ is an involution of $\mathcal R$, and $D_z$ is linear. From
$\abs{(a-b)/2}^2\le(\abs a^2+\abs b^2)/2$ for $a,b\in\C$ and reindexing along $\sigma_z$,
$\frob{D_zM}\le\frob M$ for every $M$. By (b) applied to $x$ and to $y$, with
$\swe_{zx}=\swe_{xz}$ and $\swe_{zy}=\swe_{yz}$ (\cref{sec:swap}), and by the reverse triangle
inequality for $\frobn\cdot$, the Euclidean norm of a matrix read as a vector,
\[
\frac\Kmul2\bigl(\sqrt{\swe_{xz}}-\sqrt{\swe_{yz}}\bigr)^2
=\bigl(\frobn{D_z\Fd Sx}-\frobn{D_z\Fd Sy}\bigr)^2
\le\frob{D_z(\Fd Sx-\Fd Sy)}\le\frob{\Fd Sx-\Fd Sy}. \qedhere
\]
\end{proof}

\section{The comparison theorem}\label{sec:comparison}

This section proves \cref{thm:A}. By \cref{prop:tensor-to-rep} it suffices to compare the ordered
energies $\Qe v\psi$ and $\Qe w\psi$ for states $\psi$ in the tensor power
$(\C^n)^{\otimes n}$, and \cref{thm:tensor-comparison} does this in every local dimension $p\ge1$.
Its proof chooses for every vertex $x$ a nearest neighbour $z(x)$ in the swap energies, splits
$\swe_{xy}$ by the quasi-triangle inequality into a multiple of $\swe_{xz(x)}$ and a defect,
bounds the first part by the degrees and the second, after averaging over all sets $S$ of
auxiliary vertices with the edge weights of $v$, by the embedding of \cref{sec:embedding} and the
network reduction of \cref{sec:reduction}. Throughout, $\Kmul=\card{\nset p^{\nset n}}\cdot p$ is
the merge multiplicity for $V=\nset n$, and for $S\subseteq\nset n$ the matrices $\Fd Sx$ are those
of the state $\psi$ under consideration. A set $S\subseteq\nset n$ is read as a list of its
elements, each listed once in a fixed order, when it appears in $\rstl vS$ or $\elim wS$; thus
$(\rstl vS)_{xy}=v_{xy}$ if $x\notin S$ and $y\notin S$, and $(\rstl vS)_{xy}=0$ otherwise.

\subsection{The comparison in the tensor power}\label{sec:comparison-tensor}

\begin{theorem}\label{thm:tensor-comparison}
Let $p,n\in\N$ with $p\ge1$, let $v$ and $w$ be weights on $\nset n$ with $\lap w-\lap v\succeq0$
and let $\psi\colon\nset p^{\nset n}\to\C$ be a state. Then
\[
\sum_{x,y\in\nset n}v_{xy}\swe_{xy}(\psi)\le146\sum_{x,y\in\nset n}w_{xy}\swe_{xy}(\psi).
\]
\end{theorem}
% Lean: sum_mul_swapEnergy_le, sum_restrictWeight_frobeniusSq_le_sum, sum_mul_sum_filter_eq (B0118/Comparison/TensorComparison.lean), kronReductionInequality (B0118/Comparison/InterchangeComparison.lean), pow_mul_sq_le_sum, exists_nearest (B0118/Comparison/Averaging.lean), frobeniusSq_nonneg (B0118/Matrix/OperatorLipschitz.lean)

\begin{proof}
Write $\swe_{xy}=\swe_{xy}(\psi)$ and $\Qe w\psi=\sum_{x,y}w_{xy}\swe_{xy}$. All $\swe_{xy}$ are
nonnegative (\cref{sec:swap}), so $\Qe w\psi\ge0$. If $n<2$, then every $v_{xy}$ is a diagonal entry
and vanishes, and the left-hand side is $0$.

Let $n\ge2$. For each $x$ the set $\nset n\setminus\{x\}$ is nonempty, and we choose $z(x)$ in it
with $\swe_{xz(x)}\le\swe_{xy}$ for every $y\ne x$. Since $p\ge1$, $\Kmul>0$. Put
$D_{xy}=\bigl(\sqrt{\swe_{xz(x)}}-\sqrt{\swe_{yz(x)}}\bigr)^2$ if $x\ne y$ and $y\ne z(x)$, and
$D_{xy}=0$ otherwise.

Step 1: $\swe_{xy}\le18\swe_{xz(x)}+2D_{xy}$ for all $x,y$. If $x=y$, then $\swe_{xx}=0$; if
$y=z(x)$, the right-hand side is at least $\swe_{xy}$. Otherwise this is \cref{lem:quasi-triangle}
for the vertices $x,y,z(x)$.

Step 2: for all $x,y$,
\[
2^n\cdot\frac\Kmul2D_{xy}\le8\sum_{\substack{S\subseteq\nset n\\ x\notin S,\ y\notin S}}\frob{\Fd Sx-\Fd Sy}.
\]
If $D_{xy}=0$ the right-hand side is nonnegative. Otherwise $x\ne y$, $y\ne z$ and $x\ne z$ for
$z=z(x)$; let $R=\nset n\setminus\{x,y,z\}$, so that $2^n\le8\cdot2^{\card R}$. For each $T\subseteq R$
the set $T\cup\{z\}$ contains $z$ and neither $x$ nor $y$, so by \cref{lem:lower}(c)
$(\Kmul/2)D_{xy}\le\frob{\Fd{T\cup\{z\}}x-\Fd{T\cup\{z\}}y}$. The sets $T\cup\{z\}$ are distinct for
distinct $T$, and the remaining terms of the sum on the right are nonnegative; summing over the
$2^{\card R}$ sets $T$ gives the claim.

Step 3 (averaging with the edge weights of $v$): $\sum_{x,y}v_{xy}D_{xy}\le64\,\Qe w\psi$. Multiply
Step 2 by $v_{xy}\ge0$ and sum over $x,y$. Exchanging the sums over $(x,y)$ and over $S$, the
weight $v_{xy}$ together with the condition $x,y\notin S$ is the entry $(\rstl vS)_{xy}$, so
\[
2^n\frac\Kmul2\sum_{x,y}v_{xy}D_{xy}\le8\sum_{S\subseteq\nset n}\sum_{x,y}(\rstl vS)_{xy}\frob{\Fd Sx-\Fd Sy}.
\]
For each $S$, \cref{lem:restriction}(i) with $F_x=\Fd Sx$, then \cref{lem:upper}(b) and
\cref{prop:kron}(c) give
\[
\sum_{x,y}(\rstl vS)_{xy}\frob{\Fd Sx-\Fd Sy}\le\sum_{x,y}(\elim wS)_{xy}\frob{\Fd Sx-\Fd Sy}
\le4\Kmul\sum_{x,y}(\elim wS)_{xy}\swe_{xy}\le4\Kmul\,\Qe w\psi;
\]
in the middle step, the terms with $x\in S$ or $y\in S$ vanish by \cref{lem:restriction}(f), those
with $x=y$ vanish since $\elim wS$ is a weight (\cref{lem:restriction}(d)), and the others are
bounded by \cref{lem:upper}(b) and $(\elim wS)_{xy}\ge0$. Summing over the $2^n$ sets $S$ and
dividing by $2^n\Kmul/2>0$ gives Step 3.

Step 4: $\sum_{x,y}v_{xy}\swe_{xz(x)}\le\Qe w\psi$. Indeed,
\[
\sum_{x,y}v_{xy}\swe_{xz(x)}=\sum_x\dg vx\swe_{xz(x)}\le\sum_x\dg wx\swe_{xz(x)}
=\sum_{x,y}w_{xy}\swe_{xz(x)}\le\sum_{x,y}w_{xy}\swe_{xy},
\]
where the first inequality is $\dg vx\le\dg wx$ (\cref{sec:reduction-laplacian}) with
$\swe_{xz(x)}\ge0$, and the last compares termwise: $w_{xx}=0$, and $\swe_{xz(x)}\le\swe_{xy}$ for
$y\ne x$.

Step 5. Multiplying Step 1 by $v_{xy}\ge0$, summing, and applying Steps 4 and 3,
\[
\sum_{x,y}v_{xy}\swe_{xy}\le18\sum_{x,y}v_{xy}\swe_{xz(x)}+2\sum_{x,y}v_{xy}D_{xy}
\le18\,\Qe w\psi+2\cdot64\,\Qe w\psi=146\,\Qe w\psi. \qedhere
\]
\end{proof}

\begin{proof}[Proof of \cref{thm:A}]
Let $n\in\N$, let $v,w$ be weights on $\nset n$ with $\lap w-\lap v\succeq0$, let $\iota$ be a
finite set and $\rho\colon\Sym(\nset n)\to U(\iota)$ a group homomorphism.
As in the proof of \cref{prop:kron}(d), with $146w-v$ in place of $1\cdot w-\elim wl$ (the scalar
$146$ read as a complex number), it suffices by \cref{prop:tensor-to-rep} and
\cref{lem:hamiltonian}(v), (vi) that $\Qe v\psi\le146\,\Qe w\psi$ for every state
$\psi\colon\nset n^{\nset n}\to\C$. For $n=0$ there are no pairs $i<j$ and both interchange
energies are $0$; for $n\ge1$ this is \cref{thm:tensor-comparison} with $p=n$.
\end{proof}

\subsection{Consequences}\label{sec:comparison-consequences}

For the quantum cut Hamiltonians the comparison holds in every local dimension, and with the
complete graph in the role of $v$ it gives comparisons through a Poincar\'e inequality for $w$.

\begin{corollary}\label{cor:cut-comparison}
Let $n\in\N$ and let $w$ be a weight on $\nset n$. For $f\colon\nset n\to\R$ let
$\operatorname{Var}(f)=\sum_{i\in\nset n}\bigl(f_i-\frac1n\sum_{j\in\nset n}f_j\bigr)^2$, with
$t/0=0$; let $J_n\in\R^{\nset n\times\nset n}$ have $(J_n)_{ij}=0$ if $i=j$ and $1$ if $i\ne j$;
and let $\operatorname{gap}(w)=\inf\{\dir w(f)/\operatorname{Var}(f) : \operatorname{Var}(f)>0\}$, the
infimum of the empty set being $0$.
\begin{enumerate}[label=(\alph*)]
\item Let $p\in\N$ and let $v$ be a weight on $\nset n$ with $\lap w-\lap v\succeq0$. Then
$\Hq pv\preceq146\,\Hq pw$.
\end{enumerate}
Let moreover $\iota$ be a finite set and $\rho\colon\Sym(\nset n)\to U(\iota)$ a group
homomorphism.
\begin{enumerate}[label=(\alph*),resume]
\item If $\gamma\in\R$, $\gamma\ge0$ and $\gamma\operatorname{Var}(f)\le\dir w(f)$ for every
$f\colon\nset n\to\R$, then $(\gamma/n)\,\Hint\rho{J_n}\preceq146\,\Hint\rho w$.
\item $(\operatorname{gap}(w)/n)\,\Hint\rho{J_n}\preceq146\,\Hint\rho w$.
\item If $\gamma\in\R$, $\gamma>0$ and $\gamma\operatorname{Var}(f)\le\dir w(f)$ for every
$f\colon\nset n\to\R$, then $\Hint\rho{J_n}\preceq(146n/\gamma)\,\Hint\rho w$.
\end{enumerate}
\end{corollary}
% Lean: cor_tensor_comparison, tensorPerm, tensorPerm_mul, tensorPerm_one, tensorRepresentation, coe_tensorRepresentation_swap, interchangeOperator_tensorRepresentation, cor_poincare_comparison, cor_spectral_gap, cor_complete_graph, completeWeight, variance, spectralGap, isWeight_completeWeight, isWeight_smul, dirichletEnergy_nonneg, dirichletEnergy_smul, variance_nonneg, dirichletEnergy_completeWeight, isHermitian_laplacian, posSemidef_laplacian_sub, interchangeOperator_zero, interchangeOperator_smul, spectralGap_nonneg, spectralGap_mul_variance_le (P0039/Comparison.lean), thm_comparison (P0039/Theorems.lean), precompose (B0118/SwapEnergy/Basic.lean), smul_interchangeOperator_sub (B0118/Representation/RegularRepresentation.lean)

\begin{proof}
(a) For $g\in\Sym(\nset n)$ let $T(g)\in\C^{\nset p^{\nset n}\times\nset p^{\nset n}}$ be the
permutation matrix with entries $T(g)_{c,c'}=\ind{c'=c\circ g}$. It is unitary, $T(1)=\Id$, and
$T(gh)=T(g)T(h)$ since $c\circ(gh)=(c\circ g)\circ h$; so $T$ is a group homomorphism
$\Sym(\nset n)\to U(\nset p^{\nset n})$ with $T(\tau_{ij})=\Pij{ij}$, and $\Hint Tu=\Hq pu$ for
every real matrix $u$. \Cref{thm:A} for $v$, $w$, $\iota=\nset p^{\nset n}$ and $T$ gives the claim.

For (b) to (d) we use: $J_n$ and $cu$ are weights for every weight $u$ and real $c\ge0$;
$\dir{cu}=c\,\dir u$ and $\Hint\rho{cu}=c\,\Hint\rho u$ for real $c$; $\dir u\ge0$ for a weight $u$;
and $\dir{J_n}(f)=n\operatorname{Var}(f)$, which is trivial for $n=0$ and for $n\ge1$ follows from
$\sum_{i,j}(f_i-f_j)^2=2n\sum_if_i^2-2S^2$ and $\operatorname{Var}(f)=\sum_if_i^2-S^2/n$, with
$S=\sum_jf_j$. A pointwise inequality of Dirichlet energies of symmetric matrices gives the
Loewner order of their Laplacians (\cref{sec:reduction-laplacian}).

(b) For $v=(\gamma/n)J_n$ we have $\dir v=\gamma\operatorname{Var}\le\dir w$ if $n\ge1$, and
$\dir v=0\le\dir w$ if $n=0$. Hence $\lap w-\lap v\succeq0$, and \cref{thm:A} gives the claim, as
$\Hint\rho v=(\gamma/n)\Hint\rho{J_n}$.

(c) The quotients in the definition of $\operatorname{gap}(w)$ are nonnegative, so $\operatorname{gap}(w)\ge0$ and
$\operatorname{gap}(w)\operatorname{Var}(f)\le\dir w(f)$ for every $f$, trivially if $\operatorname{Var}(f)=0$.
Apply (b).

(d) For the weight $w'=(n/\gamma)w$, $\dir{J_n}=n\operatorname{Var}\le(n/\gamma)\dir w=\dir{w'}$, so
$\lap{w'}-\lap{J_n}\succeq0$, and \cref{thm:A} for $J_n$ and $w'$ gives
$\Hint\rho{J_n}\preceq146\,\Hint\rho{w'}=(146n/\gamma)\Hint\rho w$.
\end{proof}

\begin{proof}[Proof of \cref{prop:constant-two}]
(i) Both matrices are symmetric with zero diagonal and entries in $\{0,1\}$. The Laplacian $\lap w$
has diagonal entries $2$ and entries $-1$ at the pairs that $w$ joins; $\lap v$ has diagonal
entries $1$ and entries $-1$ at $(0,1),(1,0),(2,3),(3,2)$. Hence $\lap w-\lap v$ has diagonal
entries $1$, entries $1$ at $(0,1),(1,0),(2,3),(3,2)$ and $-1$ at the pairs joined by $w$, which is
$cc\T$. Since $\psi$ is real, $\swe_{ij}(\psi)=\sum_e\psi(e)\bigl(\psi(e)-\psi(e\circ\tau_{ij})\bigr)$,
a sum over the $16$ configurations $e$. The state is supported on $(0,1,0,1)$, $(0,1,1,0)$,
$(1,0,0,1)$, $(1,0,1,0)$, with values $1,-1,-1,1$, so $\sum_e\psi(e)^2=4$. Exchanging the entries
$0$ and $1$, or $2$ and $3$, changes the sign of $\psi$, so $\swe_{01}(\psi)=\swe_{23}(\psi)=8$.
Exchanging the entries $0$ and $2$ fixes $(0,1,0,1)$ and $(1,0,1,0)$ and maps the two other
configurations of the support to $(1,1,0,0)$ and $(0,0,1,1)$, where $\psi$ vanishes; hence
$\swe_{02}(\psi)=4-2=2$, and in the same way $\swe_{03}(\psi)=\swe_{12}(\psi)=\swe_{13}(\psi)=2$.
So $\Ie2v\psi=\swe_{01}+\swe_{23}=16$ and $\Ie2w\psi=\swe_{02}+\swe_{03}+\swe_{12}+\swe_{13}=8$.

(ii) Apply the hypothesis to $n=4$, the weights $v,w$ of (i), whose Laplacians are ordered since
$cc\T\succeq0$, $\iota=\nset2^{\nset4}$ and the homomorphism $T$ of the proof of
\cref{cor:cut-comparison}(a), for which $\Hint Tu=\Hq2u$. By \cref{lem:hamiltonian}(iv),
$C\,\Hq2w-\Hq2v=\Hq2{Cw-v}\succeq0$, so by \cref{lem:hamiltonian}(iii), (v) and (i),
$0\le\ip\psi{\Hq2{Cw-v}\psi}=C\,\Ie2w\psi-\Ie2v\psi=8C-16$, that is, $C\ge2$.
\end{proof}

\section{The vertex bound}\label{sec:vertex}

This section proves an upper bound for the quadratic form $u\mapsto\sum_{i,j}u_iu_j\swe_{ij}$ of
the swap energies of a state on the hyperplane $\sum_iu_i=0$, by the energies at a single vertex
$k$ (\cref{prop:vertex}), and shows by a five-qubit example that the factor $p$ cannot be lowered
for $p=2$ (\cref{prop:vertex-sharp}). Applied column by column to a factorisation $\lap b=RR\T$ of
the Laplacian of a signed matrix, the bound controls the signed energy $-\sum_{i,j}b_{ij}\swe_{ij}$
(\cref{cor:factorised}); this is the form in which it enters the signed perturbations of
\cref{sec:perturbation}.

The proof writes both sides through two families of vectors. The swap differences
$X_i(c)=\psi(c)-\psi(c\circ\tau_{ik})$ have inner products that are combinations of correlations
of $\psi$. The Gram vectors $Y_i$ are obtained from $X_i$ by resetting the value of the
configuration at $i$; their off-diagonal inner products are the crossed correlations
$\sum_c\cj{X_i(c)}X_j(c\circ\tau_{ij})$, while their diagonal inner products are $p$ times those of
the $X_i$ and introduce exactly the factor $p$. The real part of twice the Gram matrix of the $X_i$
plus that of the $Y_i$ is the matrix $2(\swe_{ik}+\swe_{jk}-\swe_{ij})+\ind{i=j}\,2p\,\swe_{ik}$, and
the nonnegativity of both real Gram forms at $u$ gives the bound.

\begin{proposition}\label{prop:vertex}
Let $p\in\N$ with $p\ge2$.
\begin{enumerate}[label=(\alph*)]
\item Let $V$ be a finite set, $\psi\colon\nset p^V\to\C$ a state, $k\in V$, and $u\colon V\to\R$
with $\sum_{i\in V}u_i=0$. Then
\[
\sum_{i\in V}\sum_{j\in V}u_iu_j\,\swe_{ij}(\psi)\le p\sum_{i\in V}\swe_{ik}(\psi)\,u_i^2 .
\]
\item Let $n\in\N$, $k\in\nset n$, and $u\colon\nset n\to\R$ with $\sum_{i\in\nset n}u_i=0$. Then,
with the swap operators $\Pij{ij}$ on $\C^{\nset p^{\nset n}}$,
\[
\sum_{i\in\nset n}\sum_{j\in\nset n}u_iu_j\bigl(\Id-\Pij{ij}\bigr)\preceq\sum_{i\in\nset n}p\,u_i^2\bigl(\Id-\Pij{ik}\bigr).
\]
\end{enumerate}
\end{proposition}
% Lean: quadratic_le_vertex_weighted, swapDifference, gramVector, sum_star_sub_mul_sub, inner_swapDifference, inner_swapDifference_swap, sum_update_indicator, sum_sum_update, sum_indicator_diagonal, update_comp_swap, sum_indicator_offDiagonal, swap_mul_swap_eq_of_ne, swap_mul_swap_eq_of_ne', correlation_combination, pair_identity, diagonal_identity, gram_identity (B0118/SwapEnergy/VertexBound.lean), gram_expansion, gram_nonneg, swapEnergy_eq, swapEnergy_self, re_correlation_inv, sum_star_comp_mul_comp (B0118/SwapEnergy/Basic.lean), cor_vertex_operator, dotProduct_smul_one_sub_swapOperator, isHermitian_smul_one_sub_swapOperator, isHermitian_finsetSum (P0039/Comparison.lean), quadraticForm_one_sub_swapOperator, swapOperator_conjTranspose (B0118/Sparsification/Hamiltonian.lean)

\begin{proof}
(a) Write $C=\corr\psi$ and $\swe_{ij}=\swe_{ij}(\psi)$. For $c\in\nset p^V$, $i\in V$ and
$b\in\nset p$ let $c[i\mapsto b]$ be the configuration equal to $c$ except at $i$, where it takes
the value $b$. Let $X_i(c)=\psi(c)-\psi(c\circ\tau_{ik})$ and let
$Y_i\colon\nset p\times\nset p\times\nset p^V\to\C$ be $Y_i(a,b,c)=\ind{c(i)=a}\,X_i(c[i\mapsto b])$.

Step 1 (inner products of differences). For $a,b,g,h\in\Sym(V)$,
\[
\sum_c\cj{\bigl(\psi(c\circ a)-\psi(c\circ b)\bigr)}\bigl(\psi(c\circ g)-\psi(c\circ h)\bigr)
=C(a^{-1}g)-C(a^{-1}h)-C(b^{-1}g)+C(b^{-1}h),
\]
by expanding the product and applying $\sum_c\cj{\psi(c\circ a)}\psi(c\circ g)=C(a^{-1}g)$
(\cref{sec:swap}) to each of the four terms. With $a=1$, $b=\tau_{ik}$, $g=1$, $h=\tau_{jk}$,
and with $a=1$, $b=\tau_{ik}$, $g=\tau_{ij}$, $h=\tau_{ij}\tau_{jk}$, this gives for all
$i,j\in V$
\begin{align*}
\sum_c\cj{X_i(c)}X_j(c)&=C(1)-C(\tau_{jk})-C(\tau_{ik})+C(\tau_{ik}\tau_{jk}),\\
\sum_c\cj{X_i(c)}X_j(c\circ\tau_{ij})&=C(\tau_{ij})-C(\tau_{ij}\tau_{jk})-C(\tau_{ik}\tau_{ij})+C(\tau_{ik}\tau_{ij}\tau_{jk}).
\end{align*}

Step 2 (summing over updates). For $H\colon\nset p^V\to\C$, $i\in V$ and $a,b\in\nset p$,
$\sum_c\ind{c(i)=a}\,H(c[i\mapsto b])=\sum_c\ind{c(i)=b}\,H(c)$. Indeed, with $\sigma$ the
transposition of $a$ and $b$ in $\nset p$, the involution $c\mapsto c[i\mapsto\sigma(c(i))]$ of
$\nset p^V$ carries the summand on the left at $c$ to the summand on the right at its image: if
$c(i)=a$ the image is $c[i\mapsto b]$, and if $c(i)\ne a$ both summands vanish. Summing over $a$
and then over $b$,
\[
\sum_{b\in\nset p}\sum_cH(c[i\mapsto b])=p\sum_cH(c).
\]

Step 3 (inner products of the Gram vectors). Let $\varphi,\chi\colon\nset p^V\to\C$, $i,j\in V$,
$\hat\varphi(a,b,c)=\ind{c(i)=a}\varphi(c[i\mapsto b])$ and
$\hat\chi(a,b,c)=\ind{c(j)=a}\chi(c[j\mapsto b])$. If $i=j$, the sum over $a$ has only the term
$a=c(i)$, and Step 2 with $H=\cj\varphi\chi$ gives
$\sum_{(a,b,c)}\cj{\hat\varphi(a,b,c)}\,\hat\chi(a,b,c)=p\sum_c\cj{\varphi(c)}\chi(c)$.
Let $i\ne j$. If $c(j)=c(i)$, then $c[j\mapsto b]=c[i\mapsto b]\circ\tau_{ij}$, as both sides are
$c(i)$ at $i$, $b$ at $j$ and $c(z)$ elsewhere. For fixed $b,c$ the sum over $a$ has only the term
$a=c(i)$, which is nonzero only if $c(j)=c(i)$, and $(b,c)\mapsto c[i\mapsto b]$ is a bijection from
the pairs with $c(j)=c(i)$ onto $\nset p^V$, with inverse $c'\mapsto(c'(i),c'[i\mapsto c'(j)])$.
Hence
\[
\sum_{(a,b,c)}\cj{\hat\varphi(a,b,c)}\,\hat\chi(a,b,c)=\sum_c\cj{\varphi(c)}\,\chi(c\circ\tau_{ij})\qquad(i\ne j).
\]

Step 4 (a cancellation of correlations). For $i\ne j$ and every $k$,
\[
2\Re C(\tau_{ik}\tau_{jk})-\Re C(\tau_{ij}\tau_{jk})-\Re C(\tau_{ik}\tau_{ij})+\Re C(\tau_{ik}\tau_{ij}\tau_{jk})=\Re C(\tau_{ij}).
\]
If $i=k$, then $\tau_{ik}=1$ and $\tau_{ij}\tau_{jk}=1$, and the left side is
$2\Re C(\tau_{jk})-\Re C(1)-\Re C(\tau_{jk})+\Re C(1)$. If $j=k$, then $\tau_{jk}=1$ and
$\tau_{ik}\tau_{ij}=1$, and the left side is $2\Re C(\tau_{ik})-\Re C(\tau_{ik})-\Re C(1)+\Re C(1)$.
If $i,j,k$ are distinct, then $\tau_{ij}\tau_{jk}=\tau_{ik}\tau_{ij}$,
$\tau_{ik}\tau_{ij}\tau_{jk}=\tau_{ij}$ and $(\tau_{ik}\tau_{jk})^{-1}=\tau_{ij}\tau_{jk}$, as one
checks on the three points; since $\Re C(g^{-1})=\Re C(g)$ (\cref{sec:swap}), the first three terms
cancel.

Step 5 (the pair identity). By \cref{sec:swap}, $\swe_{ij}=\Re C(1)-\Re C(\tau_{ij})$ and
$\swe_{ii}=0$. For $i\ne j$, twice the real part of the first identity of Step 1 plus the real part
of the second, with Step 4, is $2\Re C(1)-2\Re C(\tau_{jk})-2\Re C(\tau_{ik})+2\Re C(\tau_{ij})
=2(\swe_{ik}+\swe_{jk}-\swe_{ij})$; for $j=i$, the first identity gives
$\Re\sum_c\cj{X_i(c)}X_i(c)=2\swe_{ik}$. With Step 3 for $\varphi=X_i$, $\chi=X_j$, so that
$\hat\varphi=Y_i$ and $\hat\chi=Y_j$, we obtain for all $i,j\in V$
\[
2\Re\sum_c\cj{X_i(c)}X_j(c)+\Re\sum_{x}\cj{Y_i(x)}Y_j(x)
=2(\swe_{ik}+\swe_{jk}-\swe_{ij})+\ind{i=j}\,2p\,\swe_{ik}.
\]

Step 6 (conclusion). By the Gram identity of \cref{sec:swap}, applied to the families
$(X_i)_{i\in V}$ and $(Y_i)_{i\in V}$ with the coefficients $u$, both
$\sum_{i,j}u_iu_j\Re\sum_c\cj{X_i(c)}X_j(c)$ and $\sum_{i,j}u_iu_j\Re\sum_x\cj{Y_i(x)}Y_j(x)$ are
nonnegative. Multiplying the identity of Step 5 by $u_iu_j$ and summing over $i,j$,
\[
0\le2\sum_{i,j}u_iu_j\swe_{ik}+2\sum_{i,j}u_iu_j\swe_{jk}-2\sum_{i,j}u_iu_j\swe_{ij}
+2p\sum_iu_i^2\swe_{ik},
\]
where the first two sums vanish because $\sum_iu_i=0$; dividing by $2$ gives the claim.

(b) By \cref{lem:hamiltonian}(i), (ii), $\Pij{ij}\hc=\Pij{ij}$ and
$\ip{\psi}{t(\Id-\Pij{ij})\psi}=t\,\swe_{ij}(\psi)$ for real $t$ and every state $\psi$. The
difference $\Delta$ of the right side and the left side is therefore Hermitian with
$\ip{\psi}{\Delta\psi}=\sum_ip\,u_i^2\swe_{ik}(\psi)-\sum_{i,j}u_iu_j\swe_{ij}(\psi)$, which is
nonnegative by (a) with $V=\nset n$. Hence $\Delta\succeq0$.
\end{proof}

For $p=2$ the factor $p$ of \cref{prop:vertex}(a) cannot be replaced by a smaller number, already
on five vertices.

\begin{proposition}\label{prop:vertex-sharp}
Let $s\colon\nset2\times\nset2\to\R$ have $s(0,1)=1$, $s(1,0)=-1$ and $s(0,0)=s(1,1)=0$, let
$\psi\colon\nset2^{\nset5}\to\C$ be the state $\psi(e)=s(e_0,e_1)\,s(e_2,e_3)\,\ind{e_4=0}$, and let
$u=(1,1,-1,-1,0)\in\R^{\nset5}$.
\begin{enumerate}[label=(\roman*)]
\item $\sum_iu_i=0$, $\sum_{i,j\in\nset5}u_iu_j\,\swe_{ij}(\psi)=16$ and
$\sum_{i\in\nset5}\swe_{i4}(\psi)\,u_i^2=8$.
\item Let $c\in\R$. If
$\sum_{i,j\in\nset5}u'_iu'_j\,\swe_{ij}(\psi')\le c\sum_{i\in\nset5}\swe_{i4}(\psi')\,{u'_i}^2$ for
every state $\psi'\colon\nset2^{\nset5}\to\C$ and every $u'\colon\nset5\to\R$ with
$\sum_iu'_i=0$, then $c\ge2$.
\end{enumerate}
\end{proposition}
% Lean: cor_vertex_attained, cor_vertex_factor, anchorWeight, anchorAmp, anchorState, singletAmp, swapEnergy_ofReal, fiveEquiv, sum_five, swapEnergy_anchorState_01, swapEnergy_anchorState_23, swapEnergy_anchorState_02, swapEnergy_anchorState_03, swapEnergy_anchorState_12, swapEnergy_anchorState_13, swapEnergy_anchorState_04, swapEnergy_anchorState_14, swapEnergy_anchorState_24, swapEnergy_anchorState_34 (P0039/Examples.lean), productWeight (P0039/Comparison.lean), sum_sum_eq_two_mul_interchangeEnergy (B0118/Comparison/Averaging.lean)

\begin{proof}
(i) The state is real and supported on the four configurations with $e_4=0$ and
$(e_0,e_1),(e_2,e_3)\in\{(0,1),(1,0)\}$, where it takes the values $\pm1$; so
$\sum_e\psi(e)^2=4$ and $\swe_{ij}(\psi)=4-\sum_e\psi(e)\psi(e\circ\tau_{ij})$. Exchanging the entries
$0$ and $1$, or $2$ and $3$, changes the sign of $\psi$, so $\swe_{01}=\swe_{23}=8$. As in the proof
of \cref{prop:constant-two}, $\swe_{02}=\swe_{03}=\swe_{12}=\swe_{13}=2$. For $i\le3$, exchanging the
entries $i$ and $4$ fixes the two configurations of the support with $e_i=0$ and sends the two with
$e_i=1$ to configurations with $e_4=1$, where $\psi$ vanishes; so $\swe_{i4}=2$. Hence
$\sum_{i,j}u_iu_j\swe_{ij}=4\cdot8-8\cdot2=16$, the pairs inside $\{0,1\}$ and inside $\{2,3\}$
having $u_iu_j=1$ and the eight ordered pairs between them $u_iu_j=-1$, and
$\sum_i\swe_{i4}u_i^2=4\cdot2=8$.

(ii) The hypothesis for $\psi$ and $u$ reads $16\le8c$ by (i).
\end{proof}

\begin{corollary}\label{cor:factorised}
Let $n,p\in\N$ with $p\ge2$, let $b,R\in\R^{\nset n\times\nset n}$ with $\lap b=RR\T$ and
$\sum_{i\in\nset n}R_{ik}=0$ for every $k\in\nset n$, and let $\psi\colon\nset p^{\nset n}\to\C$
be a state. Then
\[
-\sum_{i\in\nset n}\sum_{j\in\nset n}b_{ij}\,\swe_{ij}(\psi)\le p\sum_{i\in\nset n}\sum_{k\in\nset n}R_{ik}^2\,\swe_{ik}(\psi).
\]
\end{corollary}
% Lean: neg_sum_mul_swapEnergy_le, sum_laplacian_mul_swapEnergy, sum_mul_transpose_mul_swapEnergy (B0118/Sparsification/Factorization.lean), quadratic_le_vertex_weighted (B0118/SwapEnergy/VertexBound.lean)

\begin{proof}
Since $(\lap b)_{ij}=\ind{i=j}\sum_{a}b_{ia}-b_{ij}$ and $\swe_{ii}=0$ (\cref{sec:swap}),
$\sum_{i,j}(\lap b)_{ij}\swe_{ij}=-\sum_{i,j}b_{ij}\swe_{ij}$; and
$\sum_{i,j}(RR\T)_{ij}\swe_{ij}=\sum_k\sum_i\sum_jR_{ik}R_{jk}\swe_{ij}$. With $\lap b=RR\T$,
\[
-\sum_{i,j}b_{ij}\swe_{ij}=\sum_k\sum_i\sum_jR_{ik}R_{jk}\swe_{ij}
\le\sum_kp\sum_i\swe_{ik}R_{ik}^2,
\]
where for each $k$ the inequality is \cref{prop:vertex}(a) with $V=\nset n$, the vertex $k$ and
$u_i=R_{ik}$. Exchanging the sums over $k$ and $i$ gives the claim.
\end{proof}

\section{Signed perturbations of a weight}\label{sec:perturbation}

% Signed perturbations of a weight
This section, \cref{sec:colouring} and \cref{sec:sparsification} prove \cref{thm:B}. A sparsifier
is obtained from a weight $w$ by adding a
symmetric signed perturbation $h$ with $\abs{h_{ij}}\le w_{ij}$, supported on a symmetric relation
$A$ whose pairs avoid the $K$ heaviest neighbours of their end points, and small relative to the
restriction of $w$ to $A$: $\abs{\dir h(f)}\le\delta\,\dir{\rstp wA}(f)$ for every $f$, with
$\eta>0$ and $4(\delta^2+1/K)\le\eta^2$. The present section shows that such an $h$ changes every
ordered energy $\Qe w\psi$ by at most $(2920p+1)\eta\,\Qe w\psi$ (\cref{prop:signed});
\cref{sec:sparsification} constructs $h$ by the partial colouring of \cref{thm:partial-colouring},
proved in \cref{sec:colouring}, and iterates. The
route is as follows. The matrix $b=w+\eta^{-1}h$ has a positive semidefinite Laplacian, and its
square root $R=\sqrt{\lap b}$ satisfies $\sum_{i,j}R_{ij}^2(f_i-f_j)^2\le40\,\dir w(f)$; this needs
the commutator bounds of \cref{lem:commutator} and the square-root estimate of
\cref{lem:square-root}. Define the weight $v$ by $v_{ii}=0$ and $v_{ij}=2R_{ij}^2$ for $i\ne j$. It
is compared with $40w$ by \cref{thm:tensor-comparison}, and the vertex bound in the form of
\cref{cor:factorised} turns the factorisation $\lap b=RR\T$ into a bound for $-\Qe b\psi$.

Throughout the section $n\in\N$, and all matrices are real $\nset n\times\nset n$ matrices unless
said otherwise. We use \cref{def:dirichlet} for $\dir w$ and $\dform w$, and \cref{def:elimination}(d)
for $\rstp wA$. A matrix $X$ is called antisymmetric if $X_{ji}=-X_{ij}$ for all $i,j$; then
$X_{ii}=0$.

\begin{definition}\label{def:row-energy}
Let $n\in\N$ and $w,X\in\R^{\nset n\times\nset n}$. The \emph{row energy} of $X$ with respect to
$w$ is
\[
\RE_w(X)=\sum_{i,j\in\nset n}w_{ij}\sum_{k\in\nset n}(X_{ik}-X_{jk})^2.
\]
For a family $N=(N_i)_{i\in\nset n}$ of subsets of $\nset n$ and $K\in\N$, the \emph{neighbour mean}
of $X$ is $\nmean X(i)=\bigl(\sum_{k\in N_i}X_{ki}\bigr)/K$ for $i\in\nset n$, with $t/0=0$; the
family $N$ and the number $K$ are fixed whenever $\nmean X$ is used.
\end{definition}
% Lean: rowEnergy, neighbourMean (B0118/Sparsification/NeighbourAverage.lean)

\subsection{Averaging over heaviest neighbours}\label{sec:perturbation-neighbours}

The spectral hypothesis on $h$ controls, by polarisation, the pairing of $h$ with a gradient
$(f_i-f_j)(g_i-g_j)$, while the commutator bound of \cref{lem:commutator} needs the pairing of $h$
with an antisymmetric matrix $X$.
The next lemma replaces, on the pairs of a relation $A$, the entries $X_{ij}$ by a difference
$g_i-g_j$ of a function on the vertices, at a cost $(4/K)\RE_w(X)$; the remainder is then bounded
by $\abs{h_{ij}}\le w_{ij}$ alone. Excluding a chosen set of $K$ heaviest neighbours at each endpoint
is a sufficient way to obtain the domination hypotheses of the following lemma.

\Needspace{16\baselineskip}
\begin{lemma}\label{lem:neighbour-average}
Let $w$ be a weight on $\nset n$ and $X\in\R^{\nset n\times\nset n}$. In (ii) and (iii) let
$K\in\N$ with $K>0$ and let $N=(N_i)_{i\in\nset n}$ be a family of subsets of $\nset n$;
$\nmean X$ is the neighbour mean of \cref{def:row-energy} for $N$ and $K$.
\begin{enumerate}[label=(\roman*)]
\item $\RE_w(X)\ge0$.
\item If $X$ is antisymmetric and $i,j\in\nset n$ satisfy $\card{N_i}=K$ and $w_{ij}\le w_{ik}$ for
every $k\in N_i$, then
\[
w_{ij}\bigl(X_{ij}-\nmean X(i)\bigr)^2\le\frac2K\Bigl(\sum_{k\in N_i}w_{ik}(X_{ij}-X_{kj})^2
+\sum_{k\in N_i}w_{ij}(X_{ik}-X_{jk})^2\Bigr).
\]
\item If $X$ is antisymmetric and $A\subseteq\nset n\times\nset n$ is a relation such that $A(i,j)$
implies $\card{N_i}=K$ and $w_{ij}\le w_{ik}$ for every $k\in N_i$, then
\[
\sum_{\substack{i,j\in\nset n\\ A(i,j)}}w_{ij}\bigl(X_{ij}-\nmean X(i)\bigr)^2\le\frac4K\RE_w(X).
\]
\item If $X$ is antisymmetric, then $\sum_{i,j}w_{ij}X_{ij}^2\le\RE_w(X)/2$.
\item Let $u\in\R^{\nset n\times\nset n}$ be symmetric with $u_{ij}\ge0$ for all $i,j$, let
$Y\in\R^{\nset n\times\nset n}$ be antisymmetric, let $A$ be a symmetric relation on $\nset n$ and
$g\colon\nset n\to\R$. Then
\[
\sum_{\substack{i,j\in\nset n\\ A(i,j)}}u_{ij}\Bigl(Y_{ij}-\Bigl(\frac{g_i}2-\frac{g_j}2\Bigr)\Bigr)^2
\le\sum_{\substack{i,j\in\nset n\\ A(i,j)}}u_{ij}\bigl(Y_{ij}-g_i\bigr)^2.
\]
\end{enumerate}
\end{lemma}
% Lean: rowEnergy_nonneg, mul_sq_sub_neighbourMean_le, sum_ite_sq_sub_neighbourMean_le, sum_mul_sq_le_half_rowEnergy, sum_ite_sq_sub_half_le, sq_sum_le_card_mul (B0118/Sparsification/NeighbourAverage.lean)

\begin{proof}
(i) Every term $w_{ij}\sum_k(X_{ik}-X_{jk})^2$ of \cref{def:row-energy} is nonnegative.

(ii) Since $\card{N_i}=K\ne0$, $X_{ij}-\nmean X(i)=\frac1K\sum_{k\in N_i}(X_{ij}-X_{ki})$, and the
Cauchy--Schwarz inequality $(\sum_{k\in N_i}t_k)^2\le K\sum_{k\in N_i}t_k^2$ gives
$w_{ij}(X_{ij}-\nmean X(i))^2\le\frac1K\sum_{k\in N_i}w_{ij}(X_{ij}-X_{ki})^2$. For $k\in N_i$,
antisymmetry gives $X_{ij}-X_{ki}=(X_{ij}-X_{kj})+(X_{ik}-X_{jk})$, so $(y+z)^2\le2y^2+2z^2$ and
$w_{ij}\le w_{ik}$ give
$w_{ij}(X_{ij}-X_{ki})^2\le2\bigl(w_{ik}(X_{ij}-X_{kj})^2+w_{ij}(X_{ik}-X_{jk})^2\bigr)$. Summing over
$k\in N_i$ gives the claim.

(iii) Write $S^1_{ij}$ and $S^2_{ij}$ for the two nonnegative sums on the right of (ii). By (ii),
every term with $A(i,j)$ is at most $\frac2K(S^1_{ij}+S^2_{ij})$, and the other pairs contribute
$0$. Exchanging the sums over $j$ and $k$ and adding the nonnegative terms with $k\notin N_i$,
$\sum_{i,j}S^1_{ij}\le\sum_{i,k}w_{ik}\sum_j(X_{ij}-X_{kj})^2=\RE_w(X)$ and
$\sum_{i,j}S^2_{ij}\le\RE_w(X)$. Hence the left side is at most $\frac2K\cdot2\RE_w(X)$.

(iv) We compare $w_{ij}X_{ij}^2$ with $\frac12w_{ij}\sum_k(X_{ik}-X_{jk})^2$ for each pair. For
$i=j$ both vanish. For $i\ne j$ the terms $k=i$ and $k=j$ of the sum are
$(X_{ii}-X_{ji})^2+(X_{ij}-X_{jj})^2=2X_{ij}^2$, and the other terms are nonnegative.

(v) Let $A(i,j)$; then $A(j,i)$, $u_{ji}=u_{ij}$ and $Y_{ji}=-Y_{ij}$. With $y=Y_{ij}-g_i$ and
$z=Y_{ij}+g_j=-(Y_{ji}-g_j)$, $(y+z)/2=Y_{ij}-(g_i/2-g_j/2)$, and $((y+z)/2)^2\le(y^2+z^2)/2$ gives
\[
u_{ij}\Bigl(Y_{ij}-\Bigl(\frac{g_i}2-\frac{g_j}2\Bigr)\Bigr)^2\le\frac12u_{ij}(Y_{ij}-g_i)^2
+\frac12u_{ji}(Y_{ji}-g_j)^2 .
\]
Summing over the pairs of $A$, a set invariant under $(i,j)\mapsto(j,i)$, and renaming in the sum of
the second terms gives the claim.
\end{proof}

\subsection{Commutator bounds}\label{sec:perturbation-commutator}

For a matrix $u$ and $f\colon\nset n\to\R$, the matrix with entries $(f_i-f_j)u_{ij}$ is the
commutator $\diag(f)u-u\diag(f)$. The next lemma bounds its pairing with an antisymmetric matrix $X$
for $u=w$ and for a spectrally small perturbation $u=h$.

\begin{lemma}\label{lem:commutator}
Let $w$ be a weight on $\nset n$, let $X\in\R^{\nset n\times\nset n}$ be antisymmetric and
$f\colon\nset n\to\R$.
\begin{enumerate}[label=(\roman*)]
\item $\Bigl(\sum_{i,j}X_{ij}(f_i-f_j)w_{ij}\Bigr)^2\le\dir w(f)\,\RE_w(X)$.
\item Let $K\in\N$ with $K>0$, let $N=(N_i)_{i\in\nset n}$ be a family of subsets of $\nset n$,
let $A$ be a symmetric relation on $\nset n$ such that $A(i,j)$ implies $\card{N_i}=K$ and
$w_{ij}\le w_{ik}$ for every $k\in N_i$, let $h\in\R^{\nset n\times\nset n}$ with $A(i,j)$ whenever
$h_{ij}\ne0$ and $\abs{h_{ij}}\le w_{ij}$ for all $i,j$, and let $\delta\ge0$ with
$\abs{\dir h(f')}\le\delta\,\dir{\rstp wA}(f')$ for every $f'\colon\nset n\to\R$. Then
\[
\Bigl(\sum_{i,j}X_{ij}(f_i-f_j)h_{ij}\Bigr)^2\le\Bigl(36\delta^2+\frac{16}K\Bigr)\dir w(f)\,\RE_w(X).
\]
\end{enumerate}
\end{lemma}
% Lean: restrictPairs_apply, sq_sum_commutator_weight_le, sq_sum_commutator_le, dirichletEnergy_nonneg, dirichletEnergy_mono (B0118/Sparsification/CommutatorBound.lean), dirichletForm_self, dirichletEnergy_add_mul, sq_le_of_forall_two_mul_le, sq_dirichletForm_le (B0118/Sparsification/BilinearBound.lean), two_mul_mul_le_abs_mul, sq_sum_mul_le (B0118/Sparsification/NeighbourAverage.lean)

\begin{proof}
We use the Cauchy--Schwarz inequality with the weights $\abs{h_{ij}}$: for all matrices $h,u,v$,
$(\sum_{i,j}h_{ij}u_{ij}v_{ij})^2\le(\sum_{i,j}\abs{h_{ij}}u_{ij}^2)(\sum_{i,j}\abs{h_{ij}}v_{ij}^2)$.

(i) By this inequality with $h=w$, $u_{ij}=f_i-f_j$ and $v=X$, the square is at most
$\bigl(\sum_{i,j}w_{ij}(f_i-f_j)^2\bigr)\bigl(\sum_{i,j}w_{ij}X_{ij}^2\bigr)$; the first factor is
$2\dir w(f)$, and the second is at most $\RE_w(X)/2$ by \cref{lem:neighbour-average}(iv).

(ii) The matrix $\rstp wA$ has entries in $[0,w_{ij}]$, so
$0\le\dir{\rstp wA}\le\dir w$ termwise; also $\RE_w(X)\ge0$. Let $g_i=\nmean X(i)/2$,
$Y_{ij}=X_{ij}-(g_i-g_j)$ and $D=\sum_{A(i,j)}w_{ij}Y_{ij}^2$. By
\cref{lem:neighbour-average}(v) for $u=w$, $X$ and $\nmean X$, and then by
\cref{lem:neighbour-average}(iii), $D\le\frac4K\RE_w(X)$. Since
$2\dform h(f,g)=\sum_{i,j}h_{ij}(f_i-f_j)(g_i-g_j)$,
\[
\sum_{i,j}X_{ij}(f_i-f_j)h_{ij}=2\dform h(f,g)+\sum_{i,j}h_{ij}(f_i-f_j)Y_{ij}.
\]

First term (polarisation). Write $a=\rstp wA$. For $t\in\R$, expanding
$\dir u(f\pm tg)=\dir u(f)\pm2t\,\dform u(f,g)+t^2\dir u(g)$ for $u=h,a$ and subtracting the
hypothesis at $f-tg$ from that at $f+tg$ gives
$4t\,\dform h(f,g)\le2\delta(\dir a(f)+t^2\dir a(g))$ for every $t$. If $\delta\dir a(g)=0$, this
forces $\dform h(f,g)=0$; otherwise $t=\dform h(f,g)/(\delta\dir a(g))$ gives
$\dform h(f,g)^2\le\delta^2\dir a(f)\dir a(g)$. Moreover $\dir a(f)\le\dir w(f)$, and
$(g_i-g_j)^2=(X_{ij}-Y_{ij})^2\le2X_{ij}^2+2Y_{ij}^2$ together with \cref{lem:neighbour-average}(iv)
and the bound on $D$ gives $\dir a(g)\le(\frac12+\frac4K)\RE_w(X)$. Since $K\ge1$,
$4(\frac12+\frac4K)\le18$, and
$(2\dform h(f,g))^2\le18\delta^2\dir w(f)\RE_w(X)$.

Second term. By the weighted Cauchy--Schwarz inequality its square is at most
$\bigl(\sum_{i,j}\abs{h_{ij}}(f_i-f_j)^2\bigr)\bigl(\sum_{i,j}\abs{h_{ij}}Y_{ij}^2\bigr)
\le2\dir w(f)\cdot D\le\frac8K\dir w(f)\RE_w(X)$, since a pair with $h_{ij}\ne0$ lies in $A$ and has
$\abs{h_{ij}}\le w_{ij}$.

Finally $(y+z)^2\le2y^2+2z^2$ gives the factor $36\delta^2+16/K$.
\end{proof}

\subsection{The square root of a positive semidefinite matrix}\label{sec:perturbation-root}

The next lemma bounds the commutator of $\diag(f)$ with the square root of a positive semidefinite
matrix $B=U\diag(\lambda)U\T$ by its pairings with antisymmetric test matrices. In the eigenbasis
the commutator $\diag(f)B-B\diag(f)$ becomes $G\diag(\lambda)-\diag(\lambda)G$ with
$G=U\T\diag(f)U$, whose entries are $G_{ab}(\lambda_b-\lambda_a)$,
and the quadratic form $2\sum_{i,j}X_{ij}(BX)_{ij}$ of the hypothesis becomes
$\sum_{a,b}(\lambda_a+\lambda_b)Y_{ab}^2$ for $Y=U\T XU$, the form of the positive semidefinite
Sylvester operator $Y\mapsto\diag(\lambda)Y+Y\diag(\lambda)$. The test matrix is the image of the commutator
under the inverse of that operator on the coordinates with $\lambda_a+\lambda_b>0$, which explains the
denominator $\lambda_a+\lambda_b$ below; for it the pairing and the quadratic form are the same
number $T$, and the hypothesis gives $T\le c^2E$.

\begin{lemma}\label{lem:square-root}
\begin{enumerate}[label=(\roman*)]
\item For all real $a,b\ge0$, $(\sqrt b-\sqrt a)^2\le(b-a)^2/(a+b)$.
\item Let $B,U\in\R^{\nset n\times\nset n}$ and $\lambda\colon\nset n\to\R$ with $\lambda_a\ge0$
for every $a$, $U\T U=\Id$, $UU\T=\Id$ and $B=U\diag(\lambda)U\T$. Let $f\colon\nset n\to\R$ and
$c,E\in\R$ with $E\ge0$, and assume that for every $X\in\R^{\nset n\times\nset n}$ with $X\T=-X$,
\[
\Bigl(\sum_{i,j}X_{ij}(f_i-f_j)B_{ij}\Bigr)^2\le c^2E\Bigl(2\sum_{i,j}X_{ij}(BX)_{ij}\Bigr).
\]
Then
\[
\sum_{i,j}\bigl(U\diag(\sqrt\lambda)U\T\bigr)_{ij}^2(f_i-f_j)^2\le c^2E,
\]
where $\sqrt\lambda$ is the vector with entries $\sqrt{\lambda_a}$.
\end{enumerate}
\end{lemma}
% Lean: sq_sqrt_sub_sqrt_le, sum_mul_eq_trace, sum_mul_conj_eq, conj_conj, conj_mul_conj, commutator_apply, conj_commutator, sum_sq_mul_sub_sq_le_of_spectral (B0118/Sparsification/SquareRoot.lean)

\begin{proof}
(i) If $a+b=0$, both sides are $0$ (recall $t/0=0$). Otherwise
$(b-a)^2=(\sqrt b-\sqrt a)^2(\sqrt b+\sqrt a)^2$ and $(\sqrt b+\sqrt a)^2\ge a+b>0$.

(ii) For matrices $M,N$ and a vector $d$: $\sum_{i,j}M_{ij}N_{ij}=\tr(M\T N)$ is unchanged when
$M,N$ are replaced by $U\T MU,U\T NU$; $(\diag(f)M-M\diag(f))_{ij}=(f_i-f_j)M_{ij}$; and, with
$G=U\T\diag(f)U$, which is symmetric,
$U\T\bigl(\diag(f)\,U\diag(d)U\T-U\diag(d)U\T\diag(f)\bigr)U=G\diag(d)-\diag(d)G$, whose $(a,b)$
entry is $G_{ab}(d_b-d_a)$.

Let $Y_{ab}=G_{ab}(\lambda_b-\lambda_a)/(\lambda_a+\lambda_b)$ (with $t/0=0$); then $Y\T=-Y$, and
$X=UYU\T$ is antisymmetric with $U\T XU=Y$. Put
\[
T=\sum_{a,b}G_{ab}^2\frac{(\lambda_b-\lambda_a)^2}{\lambda_a+\lambda_b}\ge0 .
\]
By the identities with $d=\lambda$, $\sum_{i,j}X_{ij}(f_i-f_j)B_{ij}=\sum_{a,b}Y_{ab}G_{ab}(\lambda_b-\lambda_a)=T$.
Since $U\T(BX)U=\diag(\lambda)Y$, we have $\sum_{i,j}X_{ij}(BX)_{ij}=\sum_{a,b}\lambda_aY_{ab}^2$,
which by the symmetry $Y_{ba}^2=Y_{ab}^2$ equals $\sum_{a,b}\lambda_bY_{ab}^2$; so
$2\sum_{i,j}X_{ij}(BX)_{ij}=\sum_{a,b}(\lambda_a+\lambda_b)Y_{ab}^2=T$, where a pair with
$\lambda_a+\lambda_b=0$ contributes $0$ to both sides. The hypothesis gives $T^2\le c^2E\,T$, hence
$T\le c^2E$ (for $T=0$ because $E\ge0$).

Let $R=U\diag(\sqrt\lambda)U\T$. By the identities with $d=\sqrt\lambda$,
$\sum_{i,j}R_{ij}^2(f_i-f_j)^2=\sum_{a,b}G_{ab}^2(\sqrt{\lambda_b}-\sqrt{\lambda_a})^2$, which is at
most $T\le c^2E$ by (i).
\end{proof}

\subsection{Signed perturbations}\label{sec:perturbation-signed}

\begin{proposition}\label{prop:signed}
Let $w$ be a weight on $\nset n$ and $h\in\R^{\nset n\times\nset n}$ symmetric. Let $K\in\N$ with
$K>0$, let $N=(N_i)_{i\in\nset n}$ be a family of subsets of $\nset n$, and let $A$ be a symmetric
relation on $\nset n$ such that $A(i,j)$ implies $\card{N_i}=K$ and $w_{ij}\le w_{ik}$ for every
$k\in N_i$. Assume that $A(i,j)$ holds whenever $h_{ij}\ne0$, that $\abs{h_{ij}}\le w_{ij}$ for all
$i,j$, and let $\delta,\eta\in\R$ with $\delta\ge0$,
$\abs{\dir h(f)}\le\delta\,\dir{\rstp wA}(f)$ for every $f\colon\nset n\to\R$, $\eta>0$ and
$4(\delta^2+1/K)\le\eta^2$.
\begin{enumerate}[label=(\roman*)]
\item There is $R\in\R^{\nset n\times\nset n}$ with $\lap{w+\eta^{-1}h}=RR\T$,
$\sum_{i\in\nset n}R_{ik}=0$ for every $k$, $R_{ji}=R_{ij}$ for all $i,j$, and
\[
\sum_{i,j}R_{ij}^2(f_i-f_j)^2\le40\,\dir w(f)\qquad\text{for every }f\colon\nset n\to\R.
\]
\item Let $p\in\N$ with $p\ge2$. For every state $\psi\colon\nset p^{\nset n}\to\C$,
\[
-\sum_{i,j}h_{ij}\swe_{ij}(\psi)\le(2920p+1)\,\eta\,\Qe w\psi
\qquad\text{and}\qquad
\Bigl\lvert\sum_{i,j}h_{ij}\swe_{ij}(\psi)\Bigr\rvert\le(2920p+1)\,\eta\,\Qe w\psi .
\]
\end{enumerate}
\end{proposition}
% Lean: exists_orthogonal_spectral, sub_mul_laplacian_apply, rowEnergy_eq_sum, sum_mul_mul_eq_sum_dirichletEnergy, sum_sq_sqrt_le, neg_sum_mul_swapEnergy_le_of_partialColouring, posSemidef_laplacian, posSemidef_laplacian_sub (B0118/Sparsification/PartialColouringBound.lean), abs_sum_mul_swapEnergy_le, dirichletEnergy_neg (B0118/Sparsification/Step.lean), dirichletEnergy_add_smul, dirichletEnergy_nonneg, dirichletEnergy_mono (B0118/Sparsification/CommutatorBound.lean), dotProduct_laplacian_mulVec (B0118/Laplacian/Reduction.lean), swapEnergy_self (B0118/SwapEnergy/Basic.lean)

\begin{proof}
(i) Let $b=w+\eta^{-1}h$; it is symmetric. From $4\delta^2\le\eta^2$ and $\delta,\eta\ge0$ we get
$\delta\le\eta/2$.

Step 1 ($\dir b(g)\ge\dir w(g)/2$ for every $g$). The energy is linear in the matrix, so
$\dir b(g)=\dir w(g)+\eta^{-1}\dir h(g)$. The entries of $\rstp wA$ lie in $[0,w_{ij}]$, so
$0\le\dir{\rstp wA}(g)\le\dir w(g)$, and the hypothesis gives
$\eta^{-1}\dir h(g)\ge-\delta\,\dir w(g)/\eta\ge-\dir w(g)/2$.

Step 2 (spectral decomposition). By Step 1, $\dir b\ge0$, so $\lap b\succeq0$
(\cref{sec:reduction-laplacian}). The spectral theorem gives $U$ with $U\T U=UU\T=\Id$ and
$\lambda\ge0$ with $\lap b=U\diag(\lambda)U\T$. Let $R=U\diag(\sqrt\lambda)U\T$. Then $R\T=R$ and
$RR\T=U\diag(\lambda)U\T=\lap b$.

Step 3 (column sums). Every row sum of $\lap b$ vanishes, so $\lap b\mathbf1=0$ for the vector
$\mathbf1$ of ones, and $\lambda_a(U\T\mathbf1)_a=0$ for every $a$. Hence
$\sqrt{\lambda_a}(U\T\mathbf1)_a=0$, $R\mathbf1=0$, and by the symmetry of $R$,
$\sum_iR_{ik}=(R\mathbf1)_k=0$.

Step 4 (the bound). We apply \cref{lem:square-root}(ii) to $B=\lap b$, $U$, $\lambda$,
$c=\sqrt{40}$ and $E=\dir w(f)\ge0$; its conclusion is the claim. Let $X$ be antisymmetric, and for a
matrix $u$ write $S_u=\sum_{i,j}X_{ij}(f_i-f_j)u_{ij}$. Since $(f_i-f_j)(\lap b)_{ij}=-(f_i-f_j)b_{ij}$
for all $i,j$, $S_{\lap b}=-S_w-\eta^{-1}S_h$. By \cref{lem:commutator}, $S_w^2\le\dir w(f)\RE_w(X)$
and $S_h^2\le(36\delta^2+16/K)\dir w(f)\RE_w(X)\le9\eta^2\dir w(f)\RE_w(X)$, so
$S_{\lap b}^2\le2S_w^2+2\eta^{-2}S_h^2\le20\,\dir w(f)\RE_w(X)$. For every matrix $u$,
$\RE_u(X)=\sum_k2\,\dir u(X_{\cdot k})$, where $X_{\cdot k}$ is the column $i\mapsto X_{ik}$, and
$\sum_{i,j}X_{ij}(\lap bX)_{ij}=\sum_kX_{\cdot k}\T\lap bX_{\cdot k}=\sum_k\dir b(X_{\cdot k})$
(\cref{sec:reduction-laplacian}). With Step 1,
$\RE_w(X)\le4\sum_{i,j}X_{ij}(\lap bX)_{ij}$, and therefore
$S_{\lap b}^2\le40\,\dir w(f)\bigl(2\sum_{i,j}X_{ij}(\lap bX)_{ij}\bigr)$, which is the hypothesis
of \cref{lem:square-root}(ii).

(ii) Let $R$ and $b$ be as in (i), and write $\swe_{ij}$ for $\swe_{ij}(\psi)$. Define the weight
$v$ by $v_{ii}=0$ and $v_{ij}=2R_{ij}^2$ for $i\ne j$. For every $g$,
$\dir v(g)=\sum_{i,j}R_{ij}^2(g_i-g_j)^2\le40\,\dir w(g)=\dir{40w}(g)$ by (i), so
$\lap{40w}-\lap v\succeq0$ (\cref{sec:reduction-laplacian}), and since $p\ge1$,
\cref{thm:tensor-comparison} gives $\sum_{i,j}v_{ij}\swe_{ij}\le146\sum_{i,j}40\,w_{ij}\swe_{ij}=5840\,\Qe w\psi$. Since
$\swe_{ii}=0$ (\cref{sec:swap}), $\sum_{i,j}v_{ij}\swe_{ij}=2\sum_{i,k}R_{ik}^2\swe_{ik}$, so
$\sum_{i,k}R_{ik}^2\swe_{ik}\le2920\,\Qe w\psi$. By (i), $\lap b=RR\T$ and every column of $R$
sums to $0$, so \cref{cor:factorised} for $b$ and $R$ gives
\[
-\Qe w\psi-\eta^{-1}\sum_{i,j}h_{ij}\swe_{ij}=-\sum_{i,j}b_{ij}\swe_{ij}\le p\sum_{i,k}R_{ik}^2\swe_{ik}\le2920p\,\Qe w\psi .
\]
Multiplying by $\eta>0$ gives the first inequality. The matrix $-h$ satisfies every hypothesis that
$h$ satisfies, since $\dir{-h}=-\dir h$; the first inequality for $-h$ together with that for $h$ is
the second inequality.
\end{proof}

\section{Spectral partial colouring of rank-one frames}\label{sec:colouring}

This section proves a partial colouring theorem for rank-one frames (\cref{thm:partial-colouring}).
For $n>0$ and a frame $a\colon E\to\R^n$ with $\card E\ge48$ it gives
$x\in[-1,1]^E$ with more than three quarters of its entries equal to $\pm1$ such that the frame
operator satisfies $\abs{v\T\frm axv}\le\frac{1026\sqrt n}{\sqrt{\card E}}\,v\T v$ for every
$v\in\R^n$. The proof is a walk in the cube $[-1,1]^E$ controlled by a barrier function of the
eigenvalues of $\pm\frm ax$ (\cref{def:barrier}). \Cref{lem:resolvent} bounds the trace of the
inverse of a perturbed diagonal matrix, \cref{lem:barrier} gives the properties of the barrier,
\cref{lem:direction} chooses the direction of a step, and \cref{lem:walk-step} makes one step.
\Cref{thm:partial-colouring} is used in \cref{sec:sparsification} to colour the edges of a weighted
graph (\cref{prop:spectral-colouring}).

Throughout, vectors of $\R^{\iota}$ for a finite set $\iota$ are functions $\iota\to\R$,
$v\T w=\sum_kv_kw_k$, and $Mv$ is the product of a matrix with a vector. A real square matrix $M$
is \emph{positive definite} if it is symmetric and $v\T Mv>0$ for every $v\ne0$. A real matrix
$U\in\R^{\nset n\times\nset n}$ is \emph{orthogonal} if $U\T U=UU\T=\Id$. We write $\R^n$ for
$\R^{\nset n}$.

\begin{definition}\label{def:frame}
Let $n\in\N$, let $E$ be a finite set, $a\colon E\to\R^{n}$ with $a_e=(a_e(0),\dots,a_e(n-1))$, and
$x\colon E\to\R$. The \emph{frame operator} is the real matrix
$\frm ax\in\R^{\nset n\times\nset n}$,
\[
\frm ax_{kl}=\sum_{e\in E}x_e\,a_e(k)\,a_e(l),\qquad\text{that is,}\qquad\frm ax=\sum_{e\in E}x_ea_ea_e\T,
\]
and the \emph{fractional set} of $x$ is $\Frac(x)=\{e\in E : \abs{x_e}<1\}$. We call $a$ a
\emph{frame} if $\sum_{e\in E}(a_e\T y)^2\le y\T y$ for every $y\in\R^{n}$.
\end{definition}
% Lean: frameOperator, fractionalSet, barrierBound_step (B0118/Colouring/Walk.lean)

\subsection{A resolvent bound}\label{sec:colouring-resolvent}

\begin{lemma}\label{lem:resolvent}
Let $\iota$ be a finite set, let $z\in\R^{\iota}$ with $z_k>0$ for every $k$, and let
$B\in\R^{\iota\times\iota}$ be symmetric with
$2\,v\T Bv\le\sum_kz_kv_k^2$ for every $v\in\R^{\iota}$. Then
\[
\tr\bigl((\diag(z)-B)^{-1}\bigr)\le\sum_k\frac1{z_k}+\sum_k\frac{B_{kk}}{z_k^2}
+2\sum_k\sum_l\frac{B_{kl}^2}{z_k^2z_l}.
\]
\end{lemma}
% Lean: trace_inv_diagonal_sub_le, posDef_diagonal_sub, dotProduct_inv_mulVec_le, dotProduct_diagonal_mulVec (B0118/Colouring/TraceInverse.lean)

\begin{proof}
Write $Z=\diag(z)$, so that $v\T Zv=\sum_kz_kv_k^2$. For $v\ne0$ some $z_kv_k^2$ is positive, and
the hypothesis gives $v\T(Z-B)v\ge\frac12\sum_kz_kv_k^2>0$; so the symmetric matrix $Z-B$ is
positive definite, hence invertible. Let $Y=(Z-B)^{-1}$.

First, $u\T Yu\le2\sum_ku_k^2/z_k$ for every $u\in\R^{\iota}$. Indeed, with $v=Yu$ we have
$(Z-B)v=u$, so $u\T v=v\T(Z-B)v\ge\frac12\sum_kz_kv_k^2$. On the other hand
$(z_kv_k-2u_k)^2\ge0$ gives $u_kv_k\le z_kv_k^2/4+u_k^2/z_k$, so
$u\T v\le\frac14\sum_kz_kv_k^2+\sum_ku_k^2/z_k$. Comparing the two bounds,
$\frac14\sum_kz_kv_k^2\le\sum_ku_k^2/z_k$, and $u\T Yu=u\T v\le2\sum_ku_k^2/z_k$.

Let $G=\diag(1/z_k)$. Multiplying $(Z-B)Y=\Id$ on the left and $Y(Z-B)=\Id$ on the right by $G$
gives $Y=G+GBY$ and $Y=G+YBG$, hence $Y=G+GBG+G(BYB)G$. Since $B$ is symmetric, the diagonal entry
at $k$ is
\[
Y_{kk}=\frac1{z_k}+\frac{B_{kk}}{z_k^2}+\frac{b_k\T Yb_k}{z_k^2},
\]
where $b_k=(B_{kl})_l$ is the row $k$ of $B$, and $b_k\T Yb_k\le2\sum_lB_{kl}^2/z_l$ by the bound
just proved. Summing over $k$ gives the claim.
\end{proof}

\subsection{The barrier}\label{sec:colouring-barrier}

\begin{definition}\label{def:barrier}
Let $n\in\N$, $\eta\in\R$, $M\in\R^{\nset n\times\nset n}$ and $V\in\R$. We say that $M$
satisfies the \emph{barrier bound} $V$ at scale $\eta$, written $\mathrm{BB}_{\eta}(M,V)$, if there
are an orthogonal matrix $U\in\R^{\nset n\times\nset n}$, a vector $\lambda\in\R^n$ and a number
$u\in\R$ such that
\[
M=U\diag(\lambda)U\T,\qquad\eta\lambda_k<u\ \text{for every }k,\qquad
\sum_k\frac1{(u-\eta\lambda_k)^2}\le1,\qquad u+\sum_k\frac1{u-\eta\lambda_k}\le V.
\]
\end{definition}
% Lean: BarrierBound (B0118/Colouring/Barrier.lean)

\Needspace{12\baselineskip}
\begin{lemma}\label{lem:barrier}
Let $n\in\N$.
\begin{enumerate}[label=(\roman*)]
\item For every symmetric $M\in\R^{\nset n\times\nset n}$ there are an orthogonal matrix $U$ and
$\lambda\in\R^n$ with $M=U\diag(\lambda)U\T$.
\item If $n>0$, then $\mathrm{BB}_{\eta}(0,2\sqrt n)$ for every $\eta\in\R$.
\item If $\mathrm{BB}_{\eta}(M,V)$, then $\eta\,v\T Mv\le V\,v\T v$ for every $v\in\R^n$.
\item Let $n>0$, $c\in\R^n$ and $u\in\R$ with $c_k<u$ for every $k$. There is $u'\in\R$ with
$u\le u'$, $c_k<u'$ for every $k$, $\sum_k1/(u'-c_k)^2\le1$ and
$u'+\sum_k1/(u'-c_k)\le u+\sum_k1/(u-c_k)$.
\item Let $n>0$, let $\eta,V,u\in\R$ with $\eta>0$, let $M,D,U\in\R^{\nset n\times\nset n}$ and
$\lambda,z\in\R^n$, and assume that $U\T U=UU\T=\Id$, $M=U\diag(\lambda)U\T$,
$z_k=u-\eta\lambda_k$ and $\eta\lambda_k<u$ for every $k$, $\sum_k1/(u-\eta\lambda_k)^2\le1$,
$u+\sum_k1/(u-\eta\lambda_k)\le V$, $D$ is symmetric and $2\eta\,v\T Dv\le v\T v$ for every
$v\in\R^n$. Then, with $W=U\T DU$,
\[
\mathrm{BB}_{\eta}\Bigl(M+D,\;V+\eta\sum_k\frac{W_{kk}}{z_k^2}+2\eta^2\sum_k\sum_l\frac{W_{kl}^2}{z_k^2z_l}\Bigr).
\]
\item If $\mathrm{BB}_{\eta}(M,V)$ and $V\le V'$, then $\mathrm{BB}_{\eta}(M,V')$.
\end{enumerate}
\end{lemma}
% Lean: exists_orthogonal_diagonalization, barrierBound_zero, barrierBound_quadratic, one_div_sub_le, exists_barrier_shift, barrierBound_add, trace_inv_conj, trace_inv_diagonal, diagonal_shift, conj_diagonal_shift, conj_isSymm, dotProduct_conj_mulVec, dotProduct_orthogonal_mulVec, dotProduct_self_eq_sum (B0118/Colouring/Barrier.lean), barrierBound_mono (B0118/Colouring/Walk.lean), trace_inv_diagonal_sub_le (B0118/Colouring/TraceInverse.lean)

\begin{proof}
For an orthogonal $U$, every $X$ and every $v$ we use $v\T(UXU\T)v=(U\T v)\T X(U\T v)$,
$(U\T v)\T(U\T v)=v\T v$, $U\diag(u-\eta\lambda_k)_kU\T=u\Id-\eta\,U\diag(\lambda)U\T$, and
$\tr((UXU\T)^{-1})=\tr(X^{-1})$, also for singular $X$ by the convention of
\cref{sec:conventions}, since then $UXU\T$ is singular too.

(i) is the spectral theorem for the real symmetric matrix $M$.

(ii) Take $U=\Id$, $\lambda=0$ and $u=\sqrt n>0$: then $\sum_k1/u^2=1$ and
$u+\sum_k1/u=2\sqrt n$.

(iii) Let $U,\lambda,u$ witness the bound and $g=U\T v$. Then $v\T Mv=\sum_k\lambda_kg_k^2$ and
$v\T v=\sum_kg_k^2$. Every term $1/(u-\eta\lambda_k)$ is positive, so $\eta\lambda_k<u\le V$, and
summing $\eta\lambda_kg_k^2\le Vg_k^2$ gives the claim.

(iv) If $\sum_k1/(u-c_k)^2\le1$, take $u'=u$. Otherwise $f(t)=\sum_k1/(t-c_k)^2$ is continuous on
$[u,u+\sqrt n]$, $f(u)>1$, and $f(u+\sqrt n)\le1$ because every term there is at most $1/n$; by
the intermediate value theorem $f(u')=1$ for some $u'\in[u,u+\sqrt n]$. For $0<p\le q$,
$\frac1q-\frac1p=-\frac{q-p}{q^2}-\frac{(q-p)^2}{pq^2}\le-\frac{q-p}{q^2}$. With $p=u-c_k$,
$q=u'-c_k$ and summing over $k$,
$\sum_k\frac1{u'-c_k}-\sum_k\frac1{u-c_k}\le-(u'-u)f(u')=-(u'-u)$.

(v) From $\sum_l1/z_l^2\le1$ we get $z_k\ge1$ for every $k$. The matrix $B=\eta W$ is symmetric,
and $2v\T Bv=2\eta\,(Uv)\T D(Uv)\le v\T v\le\sum_kz_kv_k^2$; so \cref{lem:resolvent} applies to $z$
and $B$. Moreover $u\Id-\eta(M+D)=U(\diag(z)-B)U\T$. By (i), $M+D=U'\diag(\lambda')U'^{\mathsf T}$
with $U'$ orthogonal. For each $k$ let $f=U'\mathbf e_k$, where $\mathbf e_k$ is the $k$-th unit
vector, and $g=U\T f$; then $g\T g=1$ and
\[
u-\eta\lambda'_k=f\T\bigl(u\Id-\eta(M+D)\bigr)f=g\T(\diag(z)-B)g
\ge\tfrac12\textstyle\sum_jz_jg_j^2\ge\tfrac12>0 .
\]
Hence $\sum_k1/(u-\eta\lambda'_k)=\tr((u\Id-\eta(M+D))^{-1})=\tr((\diag(z)-B)^{-1})$, which
\cref{lem:resolvent} bounds by
$\sum_k1/z_k+\eta\sum_kW_{kk}/z_k^2+2\eta^2\sum_{k,l}W_{kl}^2/(z_k^2z_l)$. Part (iv) for
$c_k=\eta\lambda'_k$ and $u$ gives $u'$ with $\eta\lambda'_k<u'$,
$\sum_k1/(u'-\eta\lambda'_k)^2\le1$ and $u'+\sum_k1/(u'-\eta\lambda'_k)\le u+\sum_k1/(u-\eta\lambda'_k)$.
Since $u+\sum_k1/z_k\le V$, the triple $U',\lambda',u'$ witnesses the claimed bound.

(vi) The same $U,\lambda,u$ witness $\mathrm{BB}_{\eta}(M,V')$.
\end{proof}

\subsection{The direction of a step}\label{sec:colouring-direction}

\begin{lemma}\label{lem:direction}
Let $E$ be a finite set.
\begin{enumerate}[label=(\roman*)]
\item Let $\iota$ be a finite set, $T\subseteq E$ with $\card T\ge4$, $f_0,f_1,f_2\colon E\to\R$,
$\omega,\omega'\colon\iota\to\R$ with $\omega_i\ge0$ and $\omega'_i\ge0$ for every $i$, and
$c,c'\colon\iota\times E\to\R$, written $c_i(e)$ and $c'_i(e)$. There is $y\colon E\to\R$ with
$\sum_ey_e^2=1$, $y_e=0$ for $e\notin T$, $\sum_ey_ef_r(e)=0$ for $r=0,1,2$, and
\[
(\card T-3)\Bigl(\sum_i\omega_i\Bigl(\sum_ey_ec_i(e)\Bigr)^2+\sum_i\omega'_i\Bigl(\sum_ey_ec'_i(e)\Bigr)^2\Bigr)
\le\sum_i\omega_i\sum_{e\in T}c_i(e)^2+\sum_i\omega'_i\sum_{e\in T}c'_i(e)^2.
\]
\item Let $n\in\N$ with $n>0$, $H\subseteq E$ with $\card H\ge12$, $x\colon E\to\R$,
$b,c\colon E\to\R^n$ and $z,w\in\R^n$ with $z_k>0$, $w_k>0$ for every $k$,
$\sum_k1/z_k^2\le1$, $\sum_k1/w_k^2\le1$, and $\sum_eb_e(k)^2\le1$, $\sum_ec_e(k)^2\le1$ for every
$k$. There is $y\colon E\to\R$ with $\sum_ey_e^2=1$, $y_e=0$ for $e\notin H$, $\sum_ey_ex_e=0$,
$\sum_ey_e\sum_kb_e(k)^2/z_k^2=0$, $\sum_ey_e\sum_kc_e(k)^2/w_k^2=0$, and
\[
\sum_k\sum_l\frac{\bigl(\sum_ey_eb_e(k)b_e(l)\bigr)^2}{z_k^2z_l}
+\sum_k\sum_l\frac{\bigl(\sum_ey_ec_e(k)c_e(l)\bigr)^2}{w_k^2w_l}\le\frac{32\sqrt n}{\card H^2}.
\]
\end{enumerate}
\end{lemma}
% Lean: exists_unit_vector_quadratic_le, exists_direction, constraintMap, inner_toLp_eq_sum, sum_one_div_le_sqrt, sum_sum_sq_div_le, four_mul_card_filter_le, sum_weight_mul_sum_sq, sum_mul_le_of_mem_filter (B0118/Colouring/Direction.lean)

\begin{proof}
(i) The linear map $\R^T\to\R^3$, $y\mapsto(\sum_{t\in T}y_tf_r(t))_{r=0,1,2}$, has a kernel $K$
of dimension $D\ge\card T-3\ge1$. Let $v_1,\dots,v_D$ be an orthonormal basis of $K$ for the
inner product $\sum_{t\in T}y_ty'_t$, and let $F_j$ be the left-hand bracket of the claim for
$y=v_j$ (extended by $0$ off $T$); $F_j\ge0$. Bessel's inequality for $(v_j)$ and the vector
$(d(t))_{t\in T}$ gives $\sum_j(\sum_{t\in T}v_j(t)d(t))^2\le\sum_{t\in T}d(t)^2$; applied to
$d=c_i$ and $d=c'_i$, multiplied by $\omega_i,\omega'_i\ge0$ and summed, it shows that
$\sum_jF_j$ is at most the right-hand side. For $j$ with $F_j$ minimal,
$(\card T-3)F_j\le DF_j\le\sum_{j'}F_{j'}$, and $y=v_j$ has the required properties.

(ii) Let $R=\sum_k1/z_k$, $R'=\sum_k1/w_k$, $r_e=\sum_lb_e(l)^2/z_l$ and
$r'_e=\sum_lc_e(l)^2/w_l$. By the Cauchy--Schwarz inequality,
$R^2\le n\sum_k1/z_k^2\le n$, so $R\le\sqrt n$, and likewise $R'\le\sqrt n$. Exchanging sums and
using $\sum_eb_e(k)^2\le1$ gives $\sum_er_e\le R$, $\sum_er'_e\le R'$ and
$\sum_es_e\le\sum_k1/z_k^2\le1$ for $s_e=\sum_kb_e(k)^2/z_k^2$, and the same for $c,w$. The set
$B$ of the $e\in H$ with $4R<r_e\card H$ satisfies $4R\card B\le\sum_{e\in B}r_e\card H\le R\card H$,
so $4\card B\le\card H$ as $R>0$; the same holds for $r'$ and $R'$. Every $e\in H$ outside
$T=\{e\in H:r_e\card H\le4R\text{ and }r'_e\card H\le4R'\}$ lies in one of these two sets, so
$\card H\le2\card T$ and $\card T\ge6$.

Apply (i) to $T$ with $f_0=x$, $f_1(e)=\sum_kb_e(k)^2/z_k^2$, $f_2(e)=\sum_kc_e(k)^2/w_k^2$,
$\iota=\nset n\times\nset n$, $\omega_{(k,l)}=1/(z_k^2z_l)$, $\omega'_{(k,l)}=1/(w_k^2w_l)$,
$c_{(k,l)}(e)=b_e(k)b_e(l)$ and $c'_{(k,l)}(e)=c_e(k)c_e(l)$. It gives $y$ with the required
constraints and $(\card T-3)Q\le S+S'$, where $Q\ge0$ is the left side of the claim and
\[
S=\sum_{k,l}\frac1{z_k^2z_l}\sum_{e\in T}\bigl(b_e(k)b_e(l)\bigr)^2=\sum_{e\in T}s_er_e
\le\frac{4R}{\card H}\sum_es_e\le\frac{4\sqrt n}{\card H},
\]
and likewise $S'\le4\sqrt n/\card H$. Since $\card H\ge12$ and $\card H\le2\card T$,
$\card H/4\le\card T-3$; hence $\frac{\card H}4Q\le\frac{8\sqrt n}{\card H}$, that is,
$Q\le32\sqrt n/\card H^2$.
\end{proof}

\subsection{One step of the walk}\label{sec:colouring-step}

\begin{lemma}\label{lem:walk-step}
Let $n\in\N$ with $n>0$, $E$ a finite set, $\eta>0$, and $a\colon E\to\R^n$ a frame.
\begin{enumerate}[label=(\roman*)]
\item Let $V\in\R$ and $x\colon E\to\R$ with $\mathrm{BB}_{\eta}(\frm ax,V)$. There are
$b\colon E\to\R^n$ and $z\in\R^n$ with $z_k>0$ for every $k$, $\sum_k1/z_k^2\le1$ and
$\sum_eb_e(k)^2\le1$ for every $k$, such that for all $y\colon E\to\R$ and $s\in\R$ with
$\abs{y_e}\le1$ for every $e$, $2\eta\abs s\le1$ and $\sum_ey_e\sum_kb_e(k)^2/z_k^2=0$,
\[
\mathrm{BB}_{\eta}\Bigl(\frm a{x+sy},\;V+2\eta^2s^2\sum_k\sum_l\frac{\bigl(\sum_ey_eb_e(k)b_e(l)\bigr)^2}{z_k^2z_l}\Bigr).
\]
\item Let $\kappa,V_0\in\R$ and $x\colon E\to\R$ with $\abs{x_e}\le1$ for every $e$, with
$\mathrm{BB}_{\eta}\bigl(\frm ax,V_0+\kappa\sum_ex_e^2\bigr)$ and
$\mathrm{BB}_{\eta}\bigl(\frm a{-x},V_0+\kappa\sum_ex_e^2\bigr)$, with $\card{\Frac(x)}\ge12$ and with
$64\eta^2\sqrt n\le\kappa\card{\Frac(x)}^2$. There is $x'\colon E\to\R$ with $\abs{x'_e}\le1$ for
every $e$, $\mathrm{BB}_{\eta}\bigl(\frm a{x'},V_0+\kappa\sum_e(x'_e)^2\bigr)$,
$\mathrm{BB}_{\eta}\bigl(\frm a{-x'},V_0+\kappa\sum_e(x'_e)^2\bigr)$ and $\Frac(x')\subseteq\Frac(x)$,
such that $\card{\Frac(x')}<\card{\Frac(x)}$ or $\sum_ex_e^2+(1/(2\eta))^2\le\sum_e(x'_e)^2$.
\end{enumerate}
\end{lemma}
% Lean: barrierBound_step, frameOperator_isSymm, frameOperator_add, frameOperator_zero, dotProduct_frameOperator_mulVec, transpose_mul_frameOperator_mul_apply, sum_sq_transpose_mulVec_le (B0118/Colouring/Walk.lean), exists_walk_step, mem_fractionalSet, sum_sq_add_smul (B0118/Colouring/PartialColouring.lean)

\begin{proof}
The frame operator is symmetric and linear in $x$, $v\T\frm axv=\sum_ex_e(a_e\T v)^2$, and
$(U\T\frm axU)_{kl}=\sum_ex_e(U\T a_e)_k(U\T a_e)_l$. If $U\T U=\Id$, the column $U_{\cdot k}$ is
a unit vector and the frame condition gives $\sum_e(U\T a_e)_k^2=\sum_e(a_e\T U_{\cdot k})^2\le1$.

(i) Let $U,\lambda,u$ witness $\mathrm{BB}_{\eta}(\frm ax,V)$, and put $b_e=U\T a_e$ and
$z_k=u-\eta\lambda_k>0$; then $\sum_k1/z_k^2\le1$ by \cref{def:barrier}, and $\sum_eb_e(k)^2\le1$
by the fact above. Let $y,s$ be as in the claim and $D=\frm a{sy}$. Since
$sy_e\le\abs s$, the frame condition gives
$2\eta\,v\T Dv=2\eta\sum_esy_e(a_e\T v)^2\le2\eta\abs s\,v\T v\le v\T v$. \Cref{lem:barrier}(v)
for $M=\frm ax$ and $D$ gives the barrier bound for $\frm ax+D=\frm a{x+sy}$ with
$W_{kl}=(U\T DU)_{kl}=s\sum_ey_eb_e(k)b_e(l)$. Here
$\sum_kW_{kk}/z_k^2=s\sum_ey_e\sum_kb_e(k)^2/z_k^2=0$, and the remaining term is the claimed one.

(ii) Let $H=\Frac(x)$. Part (i) for $x$ and for $-x$, with $V=V_0+\kappa\sum_ex_e^2$, gives
$b,z$ and $c,w$, and \cref{lem:direction}(ii) for $H$, $x$, $b,c,z,w$ gives $y$ with
$\sum_ey_e^2=1$ (so $\abs{y_e}\le1$), $y_e=0$ off $H$, $\sum_ey_ex_e=0$, the linear constraints of
(i) for $(b,z)$ and $(c,w)$, and $Q_b+Q_c\le32\sqrt n/\card H^2$ for the two nonnegative double
sums $Q_b,Q_c$. Since $\sum_ey_ex_e=0$, $\sum_e(x_e+ty_e)^2=\sum_ex_e^2+t^2$ for every $t$.

Let $\tau=1/(2\eta)$. For $e$ with $y_e\ne0$, which lies in $H$, let $s_e>0$ be the number with
$x_e+s_ey_e=\pm1$, the sign being that of $y_e$. Let $t=\min(\tau,\min_es_e)$ and $x'=x+ty$. Then
$\abs{x'_e}\le1$ for every $e$, since $x'_e$ lies between $x_e$ and $x_e+s_ey_e$ when $y_e\ne0$,
and $\sum_e(x'_e)^2=\sum_ex_e^2+t^2$. As $2\eta^2Q_b\le64\eta^2\sqrt n/\card H^2\le\kappa$ and
$0\le2\eta t\le1$, part (i) for $x$ with $s=t$ gives the barrier bound
$V_0+\kappa\sum_ex_e^2+2\eta^2t^2Q_b\le V_0+\kappa\sum_e(x'_e)^2$ for $\frm a{x'}$, and
\cref{lem:barrier}(vi) gives the first barrier bound for $x'$; part (i) for $-x$ with $s=-t$ and
$Q_c$ gives the second in the same way, since $-x-ty=-x'$.

Off $H$, $x'_e=x_e$ with $\abs{x_e}\ge1$, so $\Frac(x')\subseteq H$. If $t=\tau$, the second
alternative holds. Otherwise $t=s_{e_0}$ for some $e_0$, $\abs{x'_{e_0}}=1$, and
$\card{\Frac(x')}<\card H$.
\end{proof}

\subsection{The partial colouring theorem}\label{sec:colouring-theorem}

For $r\in\R$ let $\lceil r\rceil_+$ be the least natural number $N$ with $r\le N$.

\begin{theorem}\label{thm:partial-colouring}
Let $n\in\N$ with $n>0$, let $E$ be a finite set with $\card E\ge48$, and let $a\colon E\to\R^n$
satisfy $\sum_{e\in E}(a_e\T v)^2\le v\T v$ for every $v\in\R^n$. There is $x\colon E\to\R$ with
$\abs{x_e}\le1$ for every $e\in E$, with
\[
3\card E<4\card{\{e\in E:\abs{x_e}=1\}},
\]
and with
\[
\Bigl|\sum_{e\in E}x_e(a_e\T v)^2\Bigr|\le\frac{1026\sqrt n}{\sqrt{\card E}}\,v\T v\qquad\text{for every }v\in\R^n.
\]
\end{theorem}
% Lean: cor_partial_colouring_strict, cor_partial_colouring (P0039/Sparsifier.lean), exists_partial_colouring, exists_walk_end, lt_add_ceil_mul, sum_sq_le_card (B0118/Colouring/PartialColouring.lean)

\begin{proof}
Let $m=\card E$. Let $\eta>0$ and $\kappa,V_0\in\R$ with $1024\eta^2\sqrt n\le\kappa m^2$, so that
$\kappa\ge0$, and let $\tau=1/(2\eta)$. Call $x\colon E\to\R$ admissible if $\abs{x_e}\le1$ for
every $e$ and both $\mathrm{BB}_{\eta}(\frm ax,V_0+\kappa\sum_ex_e^2)$ and
$\mathrm{BB}_{\eta}(\frm a{-x},V_0+\kappa\sum_ex_e^2)$ hold; then $\sum_ex_e^2\le m$. If $x$ is
admissible and $4\card{\Frac(x)}\ge m$, then $\card{\Frac(x)}\ge12$ and
$64\eta^2\sqrt n\le\kappa m^2/16\le\kappa\card{\Frac(x)}^2$, so \cref{lem:walk-step}(ii) gives an
admissible $x''$ with $\Frac(x'')\subseteq\Frac(x)$ that either has fewer fractional coordinates or
satisfies $\sum_e(x''_e)^2\ge\sum_ex_e^2+\tau^2$. Since the squared length of an admissible vector
lies in $[0,m]$, the second alternative can occur only finitely often between two occurrences of
the first, and the walk stops at an admissible $x'$ with $4\card{\Frac(x')}<m$.

Formally, we show by induction on $N\in\N$, and for $N+1$ by induction on $j\in\N$: every
admissible $x$ with $\card{\Frac(x)}\le N$ and $m<\sum_ex_e^2+j\tau^2$ leads to an admissible $x'$
with $4\card{\Frac(x')}<m$. For $N=0$ take $x'=x$, as $m>0$. For $N+1$ and $j=0$ the hypothesis
$m<\sum_ex_e^2\le m$ is void. For $N+1$ and $j+1$: if $4\card{\Frac(x)}<m$, take $x'=x$; otherwise
take $x''$ as above. If $\card{\Frac(x'')}\le N$, apply the hypothesis for $N$ and
$j'=\lceil m/\tau^2\rceil_++1$, for which $m<\sum_e(x''_e)^2+j'\tau^2$ since
$m\le\lceil m/\tau^2\rceil_+\tau^2$. Otherwise $x''$ does not have fewer fractional coordinates
than $x$, so $\sum_e(x''_e)^2\ge\sum_ex_e^2+\tau^2$ and $m<\sum_e(x''_e)^2+j\tau^2$; as
$\card{\Frac(x'')}\le\card{\Frac(x)}\le N+1$, the hypothesis for $N+1$ and $j$ applies to $x''$.

Now let $\eta=\sqrt m$, $\kappa=1024\sqrt n/m$ and $V_0=2\sqrt n$; then
$1024\eta^2\sqrt n=\kappa m^2$, and we reset $\tau=1/(2\eta)=1/(2\sqrt m)$. Since $\frm a0=0$,
\cref{lem:barrier}(ii) shows that $x=0$ is admissible. The statement just proved, with $N=m$ and
$j=\lceil m/\tau^2\rceil_++1$, gives an admissible $x$ with $4\card{\Frac(x)}<m$. Since
$\abs{x_e}\le1$, $E$ is the disjoint union of $\{e:\abs{x_e}=1\}$ and $\Frac(x)$, so
$4\card{\{e:\abs{x_e}=1\}}=4m-4\card{\Frac(x)}>3m$. Finally
$V_0+\kappa\sum_ex_e^2\le2\sqrt n+\kappa m=1026\sqrt n$, and \cref{lem:barrier}(vi) and (iii) for
$\frm a{\pm x}$, with $v\T\frm a{\pm x}v=\pm\sum_ex_e(a_e\T v)^2$, give
$\pm\eta\sum_ex_e(a_e\T v)^2\le1026\sqrt n\,v\T v$; dividing by $\eta=\sqrt m$ gives the second
inequality.
\end{proof}

\section{Sparsification}\label{sec:sparsification}

% Sparsification
This section constructs the perturbations to which \cref{prop:signed} applies and proves
\cref{thm:B}. \Cref{prop:spectral-colouring} obtains, from the partial colouring of
\cref{thm:partial-colouring} applied to the whitened edge vectors of $\rstp wA$, a signed
perturbation $h$ that equals $-w_e$ on at least three eighths of the $m'$ pairs $e=(i,j)$ with
$i<j$, $A(i,j)$ and $w_{ij}\ne0$, and satisfies $\abs{\dir h(f)}\le\delta\,\dir{\rstp wA}(f)$ for
every $f$, where $\delta=1026\sqrt n/\sqrt{m'}$.
\Cref{prop:step} chooses $A$ as the pairs that avoid the $K$ heaviest neighbours of both end points
and $\eta$ with $4(\delta^2+1/K)=\eta^2$, so that one step removes a fixed fraction of the support
at the cost of a factor $1\pm(2920p+1)\eta$ in every ordered energy. \Cref{prop:iteration} iterates
the step, and the errors form a geometric series. Throughout, $n\in\N$ and the notation is that of
\cref{sec:perturbation}.

\subsection{Spectral colouring of a weighted graph}\label{sec:sparsification-colouring}

\begin{proposition}\label{prop:spectral-colouring}
Let $n>0$, let $w$ be a weight on $\nset n$ and $A$ a symmetric relation on $\nset n$, let
\[
\mathrm{Pairs}(A,w)=\{(i,j)\in\nset n\times\nset n : i<j,\ A(i,j),\ w_{ij}\ne0\},
\]
and let $m'=\card{\mathrm{Pairs}(A,w)}$ satisfy $m'\ge48$. There is a symmetric
$h\in\R^{\nset n\times\nset n}$ such that
\begin{enumerate}[label=(\roman*)]
\item $h_{ij}\ne0$ implies $A(i,j)$ and $w_{ij}\ne0$;
\item $\abs{h_{ij}}\le w_{ij}$ for all $i,j$;
\item $\abs{\dir h(f)}\le\dfrac{1026\sqrt n}{\sqrt{m'}}\,\dir{\rstp wA}(f)$ for every
$f\colon\nset n\to\R$;
\item $3m'\le8\,\card{\{e\in\mathrm{Pairs}(A,w) : h_{e_1e_2}=-w_{e_1e_2}\}}$, where $e=(e_1,e_2)$.
\end{enumerate}
\end{proposition}
% Lean: pairSet, sum_sum_eq_two_mul_sum_lt, dirichletEnergy_eq_sum_lt, restrictPairs_isSymm, dirichletEnergy_restrictPairs, exists_sign_count, eq_of_laplacian_eigenvalue_eq_zero, mem_pairSet, exists_spectral_colouring (B0118/Sparsification/SpectralColouring.lean), exists_orthogonal_spectral, posSemidef_laplacian (B0118/Sparsification/PartialColouringBound.lean), dirichletEnergy_nonneg (B0118/Sparsification/CommutatorBound.lean), dotProduct_laplacian_mulVec (B0118/Laplacian/Reduction.lean), dotProduct_conj_mulVec (B0118/Colouring/Barrier.lean), dotProduct_diagonal_mulVec (B0118/Colouring/TraceInverse.lean)

\begin{proof}
Write $E=\mathrm{Pairs}(A,w)$, $w_e=w_{e_1e_2}$ for $e\in E$, and $L=\lap{\rstp wA}$. For a
symmetric matrix $u$ the terms of $\dir u(f)$ at $(i,j)$ and $(j,i)$ agree and the diagonal terms
vanish, so $\dir u(f)=\sum_{i<j}u_{ij}(f_i-f_j)^2$. The matrix $\rstp wA$ is symmetric, and its
entry at a pair $i<j$ is $w_{ij}$ if $(i,j)\in E$ and $0$ otherwise; hence
\[
\dir{\rstp wA}(f)=\sum_{e\in E}w_e(f_{e_1}-f_{e_2})^2 .
\tag{1}
\]

Whitening. The entries of $\rstp wA$ are nonnegative, so $\dir{\rstp wA}\ge0$ and $L\succeq0$
(\cref{sec:reduction-laplacian}). Write $L=U\diag(\lambda)U\T$ with $U$ orthogonal and
$\lambda\ge0$, and let $L^{-1/2}=U\diag(\lambda_k^{-1/2})_kU\T$ and
$L^{1/2}=U\diag(\lambda_k^{1/2})_kU\T$, with $0^{-1/2}=0$ (\cref{sec:conventions}). For $e\in E$ let
$b_e=\sqrt{w_e}\,(\mathbf e_{e_1}-\mathbf e_{e_2})\in\R^n$, where $\mathbf e_i$ is the $i$-th unit
vector, and let $a_e=U\T L^{-1/2}b_e$, so that $a_e(k)=\lambda_k^{-1/2}\sqrt{w_e}\,(U_{e_1k}-U_{e_2k})$.
For $y\in\R^n$, by (1) and $g\T Lg=\dir{\rstp wA}(g)$ (\cref{sec:reduction-laplacian}),
\[
\sum_{e\in E}(a_e\T y)^2=\sum_{e\in E}\bigl(b_e\T L^{-1/2}Uy\bigr)^2=(Uy)\T L^{-1/2}LL^{-1/2}(Uy)
=\sum_k\lambda_k\lambda_k^{-1}y_k^2\le y\T y,
\]
so $a$ is a frame.

Colouring. Since $\card E=m'\ge48$, \cref{thm:partial-colouring} gives $x\colon E\to\R$ with
$\abs{x_e}\le1$, $3m'\le4\card{\{e:\abs{x_e}=1\}}$ and
$\abs{\sum_ex_e(a_e\T y)^2}\le\delta\,y\T y$ for every $y$, where $\delta=1026\sqrt n/\sqrt{m'}$. The
set $\{e:\abs{x_e}=1\}$ is the union of $\{e:x_e=1\}$ and $\{e:x_e=-1\}$, so for one
$\sigma\in\{1,-1\}$ the set $\{e:\sigma x_e=-1\}$ has at least $3m'/8$ elements.

The perturbation. Let $h_{ij}=\sigma w_{ij}x_{(i,j)}$ if $(i,j)\in E$, $h_{ij}=\sigma w_{ij}x_{(j,i)}$
if $(j,i)\in E$, and $h_{ij}=0$ otherwise (at most one of the first two cases occurs). Then $h$ is
symmetric; (i) holds because $A$ is symmetric, (ii) because $\abs{x_e}\le1$, and (iv) because
$h_e=-w_e$ whenever $\sigma x_e=-1$. For (iii), (1) for the symmetric $h$ gives
$\dir h(f)=\sigma\sum_{e\in E}x_e(b_e\T f)^2$. A vector $u$ with $Lu=0$ has
$\dir{\rstp wA}(u)=u\T Lu=0$, so $u_{e_1}=u_{e_2}$ for $e\in E$ by (1); thus $b_e$ is orthogonal to
the kernel of $L$, and since $L^{-1/2}L^{1/2}$ is the orthogonal projection onto its complement,
$b_e\T f=b_e\T L^{-1/2}L^{1/2}f=a_e\T y$ for $y=\diag(\lambda_k^{1/2})_kU\T f$. Moreover
$y\T y=f\T Lf=\dir{\rstp wA}(f)$. Hence
$\abs{\dir h(f)}=\abs{\sum_ex_e(a_e\T y)^2}\le\delta\,\dir{\rstp wA}(f)$.
\end{proof}

\subsection{One sparsification step}\label{sec:sparsification-step}

For $w\in\R^{\nset n\times\nset n}$ and $i\in\nset n$ let
$\mathrm{Pos}_w(i)=\{j\in\nset n : w_{ij}\ne0\}$. For every $K\in\N$ there is
$N\subseteq\mathrm{Pos}_w(i)$ with $\card N\le K$ such that every $j\in\mathrm{Pos}_w(i)\setminus N$
satisfies $\card N=K$ and $w_{ij}\le w_{ik}$ for every $k\in N$: take $N=\mathrm{Pos}_w(i)$ if it
has at most $K$ elements, and otherwise a $K$-element subset with maximal $\sum_{k\in N}w_{ik}$,
since exchanging $k\in N$ for $j\notin N$ with $w_{ij}>w_{ik}$ would increase that sum. For a family
$(N_i)_{i\in\nset n}$ with $\card{N_i}\le K$, the pairs $(i,j)$ with $j\in N_i$, and likewise those
with $i\in N_j$, number at most $\sum_i\card{N_i}\le nK$.

\begin{proposition}\label{prop:step}
Let $n\ge2$ and let $w$ be a weight on $\nset n$ with $64n\le\supp(w)$. There are a matrix
$w'\in\R^{\nset n\times\nset n}$ and $\eta\in\R$ such that $w'$ is a weight on $\nset n$, $w'_{ij}=0$
whenever $w_{ij}=0$, $32\supp(w')\le23\supp(w)$, $\eta>0$, $\eta^2\supp(w)\le5760000\,n$, and for
every $p\in\N$ with $p\ge2$ and every state $\psi\colon\nset p^{\nset n}\to\C$,
\[
\bigl\lvert\Qe{w'}\psi-\Qe w\psi\bigr\rvert\le(2920p+1)\,\eta\,\Qe w\psi .
\]
\end{proposition}
% Lean: supportSize_eq, exists_sparsification_step (B0118/Sparsification/Step.lean), positiveNeighbours, exists_heaviest_neighbours, card_filter_mem_le, card_filter_mem_le' (B0118/Sparsification/HeaviestNeighbours.lean)

\begin{proof}
Let $m=\supp(w)$ and $S=\{(i,j):i<j,\ w_{ij}\ne0\}$, so $m=\card S$ (\cref{def:weight}). Let
$K=\fl{m/(8n)}$ (division of natural numbers, $n>0$). Since $m\ge64n$, $K\ge1$, and
$8nK\le m<8n(K+1)\le16nK$.

Step 1 (the relation). Choose for every $i$ a set $N_i\subseteq\mathrm{Pos}_w(i)$ as above. Let
$A(i,j)$ mean $w_{ij}\ne0$, $j\notin N_i$ and $i\notin N_j$. Since $w$ is symmetric, $A$ is
symmetric, and $A(i,j)$ implies $\card{N_i}=K$ and $w_{ij}\le w_{ik}$ for every $k\in N_i$.

Step 2 (counting). Every $e\in S$ lies in $\mathrm{Pairs}(A,w)$, or has $e_2\in N_{e_1}$, or has
$e_1\in N_{e_2}$, so $m\le m'+2nK$ with $m'=\card{\mathrm{Pairs}(A,w)}$. Since $2nK\le m/4$,
$3m\le4m'$, and $m'\ge3m/4\ge48n\ge48$.

Step 3 (the perturbation). \Cref{prop:spectral-colouring} gives a symmetric $h$ with
$h_{ij}\ne0\Rightarrow A(i,j)\wedge w_{ij}\ne0$, $\abs{h_{ij}}\le w_{ij}$,
$\abs{\dir h(f)}\le\delta\,\dir{\rstp wA}(f)$ for every $f$, where $\delta=1026\sqrt n/\sqrt{m'}$,
and $3m'\le8\card F$ with $F=\{e\in\mathrm{Pairs}(A,w):h_e=-w_e\}$. Let
\[
\eta=\sqrt{4(\delta^2+1/K)},\qquad w'=w+h .
\]
Then $\eta>0$, and $\delta^2=1052676\,n/m'$. If $w_{ij}=0$, then $h_{ij}=0$ and $w'_{ij}=0$; in
particular $w'_{ii}=0$. The matrix $w'$ is symmetric with $w'_{ij}\ge w_{ij}-\abs{h_{ij}}\ge0$, so
it is a weight.

Step 4 (the support). A pair of $S$ with $w'_e\ne0$ does not lie in $F\subseteq S$, and pairs
$i<j$ with $w_{ij}=0$ have $w'_{ij}=0$; so $\supp(w')\le m-\card F$. From $8\card F\ge3m'$ and
$4m'\ge3m$ we get $32\card F\ge9m$, so $32\supp(w')\le23m$.

Step 5 (the constant). By $m/m'\le4/3$ and $m/K\le16n$,
\[
\eta^2m=4\cdot1052676\,n\,\frac m{m'}+4\,\frac mK\le5614272\,n+64\,n\le5760000\,n .
\]

Step 6 (the energies). For $p\ge2$ and $\psi$,
$\Qe{w'}\psi-\Qe w\psi=\sum_{i,j}h_{ij}\swe_{ij}(\psi)$. The data $w$, $h$, $K$, $N$, $A$, $\delta$,
$\eta$ satisfy the hypotheses of \cref{prop:signed}, with $4(\delta^2+1/K)=\eta^2$, and
\cref{prop:signed}(ii) gives the bound.
\end{proof}

\subsection{Iteration and the proof of \texorpdfstring{\cref{thm:B}}{the sparsification theorem}}\label{sec:sparsification-iteration}

\begin{proposition}\label{prop:iteration}
Let $n\ge2$, let $M\in\R$ with $64n\le M$, and let $m\in\N$. For every weight $w$ on $\nset n$ with
$\supp(w)=m$ there are a matrix $w'\in\R^{\nset n\times\nset n}$ and $s\in\R$ such that $w'$ is a
weight on $\nset n$, $w'_{ij}=0$ whenever $w_{ij}=0$, $\supp(w')\le M$, $s\ge0$,
\[
M\le m\ \Longrightarrow\ s\le2400\sqrt n\Bigl(\frac9{\sqrt M}-\frac8{\sqrt m}\Bigr),
\qquad m<M\ \Longrightarrow\ s=0,
\]
and for every $p\in\N$ with $p\ge2$ and every state $\psi\colon\nset p^{\nset n}\to\C$ with
$(2920p+1)s\le1/2$,
\[
\bigl(1-(2920p+1)s\bigr)\Qe w\psi\le\Qe{w'}\psi\le\bigl(1+2(2920p+1)s\bigr)\Qe w\psi .
\]
\end{proposition}
% Lean: sum_mul_swapEnergy_nonneg, le_div_sqrt_of_sq_mul_le, div_sqrt_le_div_sqrt, exists_iterated_sparsification (B0118/Sparsification/Iteration.lean)

\begin{proof}
We use two elementary facts. First, if $\eta\ge0$, $\mu>0$, $c\ge0$ and $\eta^2\mu\le c^2$, then
$\eta\le c/\sqrt\mu$. Second, if $\mu'>0$ and $32\mu'\le23\mu$, then $9/\sqrt\mu\le8/\sqrt{\mu'}$,
since $81\mu'\le\frac{81\cdot23}{32}\mu\le64\mu$ by $81\cdot23=1863\le2048=64\cdot32$. We also use
$\Qe u\psi\ge0$ for every weight $u$ (\cref{lem:hamiltonian}(vii)).

The proof is by strong induction on $m$. Let $w$ be a weight with $\supp(w)=m$, and assume the
assertion for all smaller values. If $m<M$, take $w'=w$ and $s=0$.

Let $M\le m$. Then $64n\le m$, and \cref{prop:step} gives a weight $w_1$ and $\eta>0$ with
$w_{ij}=0\Rightarrow(w_1)_{ij}=0$, $32\supp(w_1)\le23m$, $\eta^2m\le5760000\,n$ and
$\abs{\Qe{w_1}\psi-\Qe w\psi}\le(2920p+1)\eta\,\Qe w\psi$ for all $p\ge2$ and $\psi$. Since
$m>0$, $m_1=\supp(w_1)<m$, and the induction hypothesis for $m_1$ and $w_1$ gives $w'$ and $s'$. We
take this $w'$ and $s=\eta+s'$; the conditions on $w'$ and $s\ge0$ are inherited. Since
$5760000\,n=(2400\sqrt n)^2$, the first fact gives $\eta\le2400\sqrt n/\sqrt m$.

The bound on $s$. If $m_1<M$, then $s'=0$, and $s=\eta\le2400\sqrt n(9/\sqrt M-8/\sqrt m)$ because
$9(1/\sqrt M-1/\sqrt m)\ge0$. If $M\le m_1$, the second fact with $\mu'=m_1$, $\mu=m$ gives
$9/\sqrt m\le8/\sqrt{m_1}$, hence
\[
s\le2400\sqrt n\Bigl(\frac9{\sqrt M}-\frac8{\sqrt{m_1}}\Bigr)+\frac{2400\sqrt n}{\sqrt m}
\le2400\sqrt n\Bigl(\frac9{\sqrt M}-\frac9{\sqrt m}\Bigr)+\frac{2400\sqrt n}{\sqrt m}
=2400\sqrt n\Bigl(\frac9{\sqrt M}-\frac8{\sqrt m}\Bigr).
\]

The energies. Let $p\ge2$ and $\psi$ with $(2920p+1)s\le1/2$. Write $a=(2920p+1)\eta\ge0$,
$S=(2920p+1)s'\ge0$, $Q=\Qe w\psi\ge0$, $Q_1=\Qe{w_1}\psi$ and $Q'=\Qe{w'}\psi$. Then $a+S\le1/2$,
the induction hypothesis gives $(1-S)Q_1\le Q'\le(1+2S)Q_1$, and the step gives
$(1-a)Q\le Q_1\le(1+a)Q$. Since $1-S\ge0$, $Q'\ge(1-S)(1-a)Q=(1-a-S)Q+aSQ\ge(1-(a+S))Q$; since
$1+2S\ge0$, $Q'\le(1+2S)(1+a)Q=(1+2(a+S))Q-a(1-2S)Q\le(1+2(a+S))Q$. As $a+S=(2920p+1)s$, these are
the two inequalities claimed.
\end{proof}

\begin{proof}[Proof of \cref{thm:B}]
Let $n\ge2$, $P\ge2$, $w$ a weight on $\nset n$ and $0<\varepsilon<1$, and put
\[
M=\frac{126187200^2P^2n}{\varepsilon^2},\qquad\text{so that}\qquad
\sqrt M=\frac{126187200\,P\sqrt n}{\varepsilon}.
\]
Then $64n\le M$, since $\varepsilon^2\le1$ and $P^2\ge4$. \Cref{prop:iteration} with this $M$ and
$m=\supp(w)$ gives a weight $w'$ and $s\ge0$, with $w'_{ij}=0$ whenever $w_{ij}=0$ and
$\supp(w')\le M$. Moreover $s\le21600\sqrt n/\sqrt M$: if $\supp(w)<M$, then $s=0$, and otherwise
$s\le2400\sqrt n(9/\sqrt M-8/\sqrt{\supp(w)})\le21600\sqrt n/\sqrt M$. Since
$126187200=5842\cdot21600$,
\[
\frac{21600\sqrt n}{\sqrt M}=\frac{21600\,\varepsilon}{126187200\,P}=\frac{\varepsilon}{5842\,P}.
\]
For $p\in\N$ with $2\le p\le P$, $2920p+1\le2921P$, so $(2920p+1)s\le\varepsilon/2\le1/2$, and
\cref{prop:iteration} gives, for every state $\psi\colon\nset p^{\nset n}\to\C$,
$(1-\varepsilon/2)\Qe w\psi\le\Qe{w'}\psi\le(1+\varepsilon)\Qe w\psi$, using $\Qe w\psi\ge0$.

It remains to pass to the Hamiltonians, by \cref{lem:hamiltonian}. Since $w$ and $w'$ are
symmetric, $\Qe w\psi=2\Ie pw\psi$ and $\Qe{w'}\psi=2\Ie p{w'}\psi$. Further
$\Hq p{w'}-(1-\varepsilon)\Hq pw=\Hq p{w'-(1-\varepsilon)w}$, whose interchange energy
$\Ie p{w'}\psi-(1-\varepsilon)\Ie pw\psi$ is nonnegative at every state by the lower bound. A
quantum cut Hamiltonian whose interchange energy is nonnegative at every state is positive
semidefinite, so $\Hq p{w'}-(1-\varepsilon)\Hq pw\succeq0$. In the same way the upper bound gives
$(1+\varepsilon)\Hq pw-\Hq p{w'}\succeq0$.
\end{proof}

\section{Powers of swap energies}\label{sec:cnd}

This section proves \cref{thm:C}. The state of the theorem is the two-particle vector
$\tpv{\ha m}$ of the half amplitude on $V_m=\nset2\times\nset m$, in local dimension $2$
(\cref{def:two-particle}). We compute the swap energies of an arbitrary two-particle vector of a
symmetric amplitude with zero diagonal (\cref{lem:two-particle}), and from them those of
$\tpv{\ha m}$ and the sum of $\hs m_x\hs m_y\swe_{xy}^{\alpha}$ in the proof of \cref{thm:C}.

\begin{definition}\label{def:two-particle}
Let $V$ be a finite set and $u\colon V\times V\to\R$. For $x,y\in V$ let $\mathbf 1_{x,y}\in\nset2^V$
be the configuration with $\mathbf 1_{x,y}(z)=1$ if $z=x$ or $z=y$, and $\mathbf 1_{x,y}(z)=0$
otherwise. The \emph{two-particle vector} of $u$ is the state $\tpv u\colon\nset2^V\to\C$,
\[
\tpv u(c)=\sum_{x\in V}\sum_{y\in V}\ind{x\ne y\text{ and }c=\mathbf 1_{x,y}}\,\frac{u(x,y)}2 .
\]
For $m\in\N$ let $V_m=\nset2\times\nset m$, and write $x=(s,b)$ for its elements. The
\emph{half amplitude} $\ha m\colon V_m\times V_m\to\R$ and the \emph{half sign}
$\hs m\colon V_m\to\R$ are
\[
\ha m((s,b),(r,e))=
\begin{cases}
0&\text{if }s=r\text{ and }b=e,\\
1/(m-1)&\text{if }s=r\text{ and }b\ne e,\\
1&\text{if }s\ne r\text{ and }b=e,\\
0&\text{if }s\ne r\text{ and }b\ne e,
\end{cases}
\qquad
\hs m(s,b)=
\begin{cases}
1&\text{if }s=0,\\
-1&\text{if }s=1.
\end{cases}
\]
\end{definition}
% Lean: twoParticleVector (B0118/Statements/Main.lean), pairIndicator (B0118/SwapEnergy/TwoParticle.lean), halfAmplitude, halfSign (B0118/SwapEnergy/ConditionallyNegativeDefinite.lean)

\begin{lemma}\label{lem:two-particle}
Let $V$ be a finite set and let $u\colon V\times V\to\R$ satisfy $u(x,y)=u(y,x)$ for all $x,y$.
\begin{enumerate}[label=(\roman*)]
\item $\tpv u(\mathbf 1_{a,b})=u(a,b)$ for all $a,b\in V$ with $a\ne b$.
\item If moreover $u(x,x)=0$ for every $x\in V$, then, with swap energies in local dimension $2$,
for all $i,j\in V$
\[
\swe_{ij}(\tpv u)=\frac14\sum_{x\in V}\sum_{y\in V}\bigl(u(x,y)-u(\tau_{ij}(x),\tau_{ij}(y))\bigr)^2,
\]
and for all $i,j\in V$ with $i\ne j$
\[
\swe_{ij}(\tpv u)=\sum_{y\in V}\bigl(u(i,y)-u(j,y)\bigr)^2-2u(i,j)^2.
\]
\end{enumerate}
\end{lemma}
% Lean: twoParticleVector_pairIndicator, swapEnergy_twoParticleVector, swapEnergy_twoParticleVector_eq, pairIndicator_eq_iff, pairIndicator_comp_swap, sum_star_twoParticleVector_mul, sum_eq_add_add_sum_erase, pairIndicator (B0118/SwapEnergy/TwoParticle.lean), twoParticleVector (B0118/Statements/Main.lean)

\begin{proof}
For $x\ne y$, $\mathbf 1_{x,y}=\mathbf 1_{x',y'}$ holds if and only if $(x',y')$ is $(x,y)$ or
$(y,x)$, as one sees by evaluating at $x$ and $y$; and
$\mathbf 1_{x,y}\circ\tau_{ij}=\mathbf 1_{\tau_{ij}(x),\tau_{ij}(y)}$, since $\tau_{ij}$ is an
involution.

(i) By the first fact, the only pairs contributing to $\tpv u(\mathbf 1_{a,b})$ are $(a,b)$ and
$(b,a)$, which give $u(a,b)/2+u(b,a)/2=u(a,b)$.

(ii) For every $F\colon\nset2^V\to\C$, inserting the definition of $\tpv u$, whose amplitudes are
real, and exchanging the sums,
$\sum_c\cj{\tpv u(c)}F(c)=\sum_{x,y}\ind{x\ne y}\frac{u(x,y)}2F(\mathbf 1_{x,y})$: for $x\ne y$, the
only potentially nonzero summand is the one indexed by $c=\mathbf 1_{x,y}$. Take
$F(c)=\tpv u(c)-\tpv u(c\circ\tau_{ij})$. For $x\ne y$, by the second fact and (i),
$F(\mathbf 1_{x,y})=u(x,y)-u(\sigma(x),\sigma(y))$ with $\sigma=\tau_{ij}$, and for $x=y$ the
corresponding term vanishes since $u(x,x)=0$. With $A=\sum_{x,y}u(x,y)^2$ and
$B=\sum_{x,y}u(x,y)u(\sigma(x),\sigma(y))$ this gives $\swe_{ij}(\tpv u)=\frac12(A-B)$, while
$\sum_{x,y}(u(x,y)-u(\sigma(x),\sigma(y)))^2=2A-2B$ by reindexing along the bijection $\sigma$.
This is the first formula.

For the second, let $i\ne j$ and $R=V\setminus\{i,j\}$, on which $\sigma$ is the identity. In the
first formula the terms with $x,y\in R$ vanish; by symmetry and $u(i,i)=u(j,j)=0$ the terms with
$x\in\{i,j\}$ give $2\sum_{y\in R}(u(i,y)-u(j,y))^2$, and those with $x\in R$, $y\in\{i,j\}$ give the
same. So $\swe_{ij}(\tpv u)=\sum_{y\in R}(u(i,y)-u(j,y))^2$, and the terms $y=i$ and $y=j$ of
$\sum_{y\in V}(u(i,y)-u(j,y))^2$ contribute $u(j,i)^2+u(i,j)^2=2u(i,j)^2$.
\end{proof}

\begin{proof}[Proof of \cref{thm:C}]
Let $\alpha>0$.

(i) As $m\to\infty$ in $\N$, $(m-1)^{-\alpha}\to0$ because $\alpha>0$. Since $\min(\alpha,1)>0$, the
inequality $(m-1)^{-\alpha}<\min(\alpha,1)$ holds for all sufficiently large $m$, and so does
$m\ge3$.

(ii) Let $m\ge3$ and $a=1/(m-1)$, so that $0<a<1$ and $(m-1)a=1$. The amplitude $u$ and the signs
$c$ of \cref{thm:C} are, by their definitions, the half amplitude $\ha m$ and the half sign
$\hs m$ of \cref{def:two-particle}; write $\psi=\tpv{\ha m}$ and $\swe_{xy}=\swe_{xy}(\psi)$. The
half $s=0$ of $V_m$ contributes $m$ to $\sum_xc_x$ and the half $s=1$ contributes $-m$, so
$\sum_xc_x=0$.

The energies. The half amplitude is symmetric with zero diagonal, and for fixed $s,b,r$ the
function $e\mapsto\ha m((s,b),(r,e))$ is $P\ind{b=e}+Q\ind{b\ne e}$ with $P=\ind{s\ne r}$ and
$Q=a\ind{s=r}$. For real $P,Q,P',Q'$ put $g(e)=P\ind{b=e}+Q\ind{b\ne e}$ and
$g'(e)=P'\ind{b'=e}+Q'\ind{b'\ne e}$; counting the terms $e=b$ and $e=b'$,
\[
\sum_{e\in\nset m}\bigl(g(e)-g'(e)\bigr)^2
=\begin{cases}
(P-P')^2+(m-1)(Q-Q')^2&\text{if }b=b',\\
(P-Q')^2+(Q-P')^2+(m-2)(Q-Q')^2&\text{if }b\ne b'.
\end{cases}
\]
Let $x=(s,b)\ne x'=(t,b')$. By \cref{lem:two-particle}(ii),
$\swe_{xx'}=\sum_{r\in\nset2}\sum_{e\in\nset m}(\ha m(x,(r,e))-\ha m(x',(r,e)))^2-2\ha m(x,x')^2$.
If $b=b'$, then $s\ne t$, $\ha m(x,x')=1$, and each $r$ gives $1+(m-1)a^2$, so
$\swe_{xx'}=2(m-1)a^2=2a$. If $b\ne b'$ and $s=t$, then $\ha m(x,x')=a$, the value $r=s$ gives
$2a^2$ and the other value gives $2$, so $\swe_{xx'}=2$. If $b\ne b'$ and $s\ne t$, then
$\ha m(x,x')=0$ and each $r$ gives $(1-a)^2+(m-2)a^2$, so $\swe_{xx'}=2-4a+2(m-1)a^2=2(1-a)$.
Finally $\swe_{xx}=0$ (\cref{sec:swap}).

The sum. Split both sums over $V_m$ into the halves $s=0,1$. Since $c_{(s,b)}c_{(t,b')}$ is $1$ if
$s=t$ and $-1$ if $s\ne t$, and $0^{\alpha}=0$, the two blocks with $s=t$ contribute
$2m(m-1)2^{\alpha}$ and the two with $s\ne t$ contribute
$-2m(2a)^{\alpha}-2m(m-1)(2(1-a))^{\alpha}$. Using $(2a)^{\alpha}=2^{\alpha}(m-1)^{-\alpha}$ and
$(2(1-a))^{\alpha}=2^{\alpha}(1-a)^{\alpha}$,
\[
S=2^{\alpha+1}m\Bigl((m-1)\bigl(1-(1-a)^{\alpha}\bigr)-(m-1)^{-\alpha}\Bigr).
\]

Positivity. We show $\min(\alpha,1)\le(m-1)(1-(1-a)^{\alpha})$. If $\alpha\le1$, Bernoulli's
inequality $(1-a)^{\alpha}\le1-\alpha a$ gives $(m-1)(1-(1-a)^{\alpha})\ge(m-1)\alpha a=\alpha$. If
$\alpha\ge1$, then $(1-a)^{\alpha}\le1-a$ since $0<1-a\le1$, and $(m-1)(1-(1-a)^{\alpha})\ge1$. Hence,
if $(m-1)^{-\alpha}<\min(\alpha,1)$, the bracket is at least $\min(\alpha,1)-(m-1)^{-\alpha}>0$, and
$2^{\alpha+1}m>0$, so $S>0$.
\end{proof}

\begin{corollary}\label{cor:power-criterion}
Let $\alpha\in\R$ with $\alpha>0$, let $m\in\N$ with $m\ge3$ and let
$S=\sum_{x\in V_m}\sum_{y\in V_m}\hs m_x\,\hs m_y\,\swe_{xy}(\tpv{\ha m})^{\alpha}$, the swap
energies being those in local dimension $2$. Then $S>0$ if and only if
$(m-1)^{-\alpha}<(m-1)\bigl(1-(1-1/(m-1))^{\alpha}\bigr)$. If $m=3$, then $S>0$ if and only if
$\alpha>\log_2(3/2)$.
\end{corollary}
% Lean: cor_power_criterion, inv_lt_two_mul_one_sub_inv_iff (P0039/SwapEnergy.lean), sum_rpow_swapEnergy (B0118/SwapEnergy/ConditionallyNegativeDefinite.lean)

\begin{proof}
By \cref{thm:C}(ii), $S$ is $2^{\alpha+1}m>0$ times the difference of the two sides, which gives
the first claim. For $m=3$ the condition reads $2^{-\alpha}<2(1-2^{-\alpha})$, that is,
$2^{\alpha}>3/2$, that is, $\alpha>\log_2(3/2)$.
\end{proof}

Dividing the state by its norm divides every swap energy by the squared norm, and therefore the
sum of \cref{thm:C} by a positive power of it.

\begin{corollary}\label{cor:normalised}
Let $\alpha\in\R$ with $\alpha>0$, let $m\in\N$ with $m\ge3$, let $N=m+m/(m-1)$, let
$\psi=\tpv{\ha m}$ and $\hat\psi=N^{-1/2}\psi$, both states on $\nset2^{V_m}$. Then
$\Re\ip\psi\psi=N$, $\Re\ip{\hat\psi}{\hat\psi}=1$,
\[
\sum_{x\in V_m}\sum_{y\in V_m}\hs m_x\,\hs m_y\,\swe_{xy}(\hat\psi)^{\alpha}
=\frac{2^{\alpha+1}m}{N^{\alpha}}\Bigl((m-1)\Bigl(1-\Bigl(1-\frac1{m-1}\Bigr)^{\alpha}\Bigr)-(m-1)^{-\alpha}\Bigr),
\]
and if $(m-1)^{-\alpha}<\min(\alpha,1)$, this sum is positive.
\end{corollary}
% Lean: cor_norm_sq, cor_normalised, normalisedVector, sum_sq_halfAmplitude, swapEnergy_real_mul, re_star_real_mul_self (P0039/SwapEnergy.lean), sum_rpow_swapEnergy, halfAmplitude_symm (B0118/SwapEnergy/ConditionallyNegativeDefinite.lean), twoParticleVector_pairIndicator, sum_star_twoParticleVector_mul (B0118/SwapEnergy/TwoParticle.lean), swapEnergy_nonneg (B0118/SwapEnergy/TriangleInequality.lean)

\begin{proof}
By the identity for $\sum_c\cj{\tpv u(c)}F(c)$ in the proof of \cref{lem:two-particle} and by
\cref{lem:two-particle}(i), $\Re\ip\psi\psi=\sum_{x\ne y}\ha m(x,y)^2/2$; the blocks $s=t$ contribute
$m(m-1)a^2$ and the blocks $s\ne t$ contribute $m$, with $a=1/(m-1)$, so the total is $N$. For real
$t$, $\swe_{xy}(t\psi)=t^2\swe_{xy}(\psi)$ and $\Re\ip{t\psi}{t\psi}=t^2\Re\ip\psi\psi$. Hence
$\swe_{xy}(\hat\psi)^{\alpha}=\swe_{xy}(\psi)^{\alpha}/N^{\alpha}$, since $\swe_{xy}(\psi)\ge0$, and
the value and the sign follow from \cref{thm:C}.
\end{proof}

\Cref{thm:C} and the identity of part~(i) below have the following consequences for maps into
real inner product spaces; part~(iii) is the case $\alpha=1$.

\begin{corollary}\label{cor:no-embedding}
\begin{enumerate}[label=(\roman*)]
\item Let $X$ be a finite set, $H$ a real inner product space, $\varphi\colon X\to H$ and
$c\colon X\to\R$ with $\sum_{x\in X}c_x=0$. Then
\[
\sum_{x\in X}\sum_{y\in X}c_xc_y\nrm{\varphi(x)-\varphi(y)}^2=-2\Bigl\lVert\sum_{x\in X}c_x\varphi(x)\Bigr\rVert^2 .
\]
\item Let $\alpha>0$. There is $m\in\N$ with $m\ge3$ such that for every real inner product space $H$
and every map $\varphi\colon V_m\to H$ it is not the case that
$\nrm{\varphi(x)-\varphi(y)}^2=\swe_{xy}(\tpv{\ha m})^{\alpha}$ for all $x,y\in V_m$, where the
swap energies are those in local dimension $2$.
\item Let $m\in\N$ with $m\ge3$. Then $\sum_{x\in V_m}\hs m_x=0$,
\[
\sum_{x\in V_m}\sum_{y\in V_m}\hs m_x\,\hs m_y\,\swe_{xy}\bigl(\tpv{\ha m}\bigr)=4m\Bigl(1-\frac1{m-1}\Bigr),
\]
and $4m\bigl(1-\frac1{m-1}\bigr)>0$.
\end{enumerate}
\end{corollary}
% Lean: sum_mul_norm_sub_sq, cor_not_embeddable, cor_swapEnergy_not_cnd (P0039/SwapEnergy.lean), exists_large_index, sum_rpow_swapEnergy, min_le_mul_one_sub_rpow, sum_halfSign (B0118/SwapEnergy/ConditionallyNegativeDefinite.lean)

\begin{proof}
(i) Expand
$\nrm{\varphi(x)-\varphi(y)}^2=\nrm{\varphi(x)}^2-2\ip{\varphi(x)}{\varphi(y)}+\nrm{\varphi(y)}^2$. Since
$\sum_xc_x=0$, the first and last terms contribute $0$ to the double sum, and the middle term
contributes $-2\sum_{x,y}c_xc_y\ip{\varphi(x)}{\varphi(y)}=-2\nrm{\sum_xc_x\varphi(x)}^2$.

(ii) Take $m$ from \cref{thm:C}(i). If $\varphi$ satisfied
$\nrm{\varphi(x)-\varphi(y)}^2=\swe_{xy}^{\alpha}$ for all $x,y$, then by (i) with $c=\hs m$, which
has sum $0$, the sum $S$ of \cref{thm:C}(ii) would be at most $0$, while \cref{thm:C}(ii) gives
$S>0$.

(iii) This is \cref{thm:C}(ii) with $\alpha=1$: the sum equals
$4m\bigl((m-1)(1-(1-a))-a\bigr)=4m(1-a)$ with $a=1/(m-1)$, and $4m(1-a)>0$ since $m-1\ge2$.
\end{proof}

\section{Open questions}\label{sec:open}

\begin{enumerate}[label=(\arabic*)]
\item What is the least constant $C$ such that
$\sum_{i<j}v_{ij}(\Id-\rho(\tau_{ij}))\preceq C\sum_{i<j}w_{ij}(\Id-\rho(\tau_{ij}))$ for all $n$,
all weights $v,w$ on $\nset n$ with $\lap v\preceq\lap w$ and every finite-dimensional unitary
representation $\rho$ of $\Sym(\nset n)$?
\item Is there an absolute constant $C$ such that for every $n\ge2$, every weight $w$ on $\nset n$
and every $0<\varepsilon<1$ there is a weight $w'$ on $\nset n$ with $w'_{ij}=0$ whenever
$w_{ij}=0$, with $\supp(w')\le Cn/\varepsilon^2$, and with
$(1-\varepsilon)\Hq p w\preceq\Hq p{w'}\preceq(1+\varepsilon)\Hq p w$ for every $p\ge2$?
By \cref{cor:all-representations}, these relations for $p=n$ hold if and only if they hold with
$\Hint\rho{w'}$ and $\Hint\rho w$ in every finite-dimensional unitary representation $\rho$ of
$\Sym(\nset n)$.
% Lean: cor_sparsifier_all_representations (P0039/Comparison.lean)
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. They are declarations of batch \texttt{B0118} of \cite{clarelab2026math} at commit
\texttt{\StrLeft{\rev}{8}} and of the Lake project \texttt{papers/P0039/lean} of
\cite{li2026math}, which requires Mathlib and batch \texttt{B0118}. For
\cref{thm:A,thm:B,thm:C} they are declarations of the batch and of that Lake project; for the
numbered statements whose row names a file \texttt{P0039/\dots.lean} they are declarations of that
Lake project, together with the declarations of the batch that the row names; for all other
numbered statements they are declarations of batch \texttt{B0118}.

A path such as \texttt{B0118/Statements/Main.lean} denotes the file
\path{batches/B0118/B0118/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the
tag \texttt{B0118}, and the names in it are relative to the namespace \texttt{B0118}; the three
propositions that state the main theorems are in the namespace \texttt{B0118.Statements}. A path
such as \texttt{P0039/Theorems.lean} denotes the file \path{papers/P0039/lean/P0039/Theorems.lean}
of \cite{li2026math}, and the names in it are relative to the namespace \texttt{P0039}.
The ordered energy (\cref{def:interchange}) is written inline in the declarations as a double sum,
and the degree (\cref{def:weight}) and the frame condition (\cref{def:frame}) are written inline as
sums, so the rows of these definitions name the declarations that use them.

\input{leanmap}

\end{document}